\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,mathrsfs,indentfirst}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{maintheorem}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\allowdisplaybreaks[2]
\title[Lusztig's conjectures in types B and C]{Lusztig's conjectures for \(B_n\), \(\widetilde B_n\), and \(\widetilde C_n\)}
\author{Qiyue Tang}
\date{November 8, 2026}

\begin{document}
\begin{abstract}
We prove Lusztig's conjectures \({\rm P1}\)--\({\rm P15}\) for every positive integer-valued weight function on the finite Coxeter group of type \(B_n\) and the nonextended affine Weyl groups of types \(\widetilde B_n\) and \(\widetilde C_n\).
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

Kazhdan and Lusztig introduced the canonical basis of the equal-parameter Hecke algebra in their study of Weyl group representations \cite{KazhdanLusztig}. The coefficients of multiplication in this basis define left, right, and two-sided preorders on the Coxeter group. Passing to an equivalence class for the left preorder gives a subquotient of the left regular module. In type \(A\), the Robinson--Schensted correspondence describes the cells, linking these subquotients to the representation theory of symmetric groups. In his work on left cells in Weyl groups, Lusztig allowed different parameters on the simple reflections and studied the resulting representations in connection with primitive ideals \cite{LusztigLeft}.

In the study of affine Weyl groups, Lusztig introduced the \(a\)-function, which records the highest exponent at which a fixed basis element can occur in a product \cite{LusztigAffine}. The coefficients at those exponents give the multiplication of the asymptotic algebra. Their relation to the Kazhdan--Lusztig preorders governs the decomposition of this algebra by two-sided cells. In the equal-parameter theory, Shi described the cells in affine type \(A\) \cite{ShiAffine}, and Lusztig identified the two-sided cells of affine Weyl groups with unipotent conjugacy classes in the associated complex groups \cite[Theorem~4.8]{LusztigAffineIV}. Lusztig organized the required degree bounds, symmetries, and compatibility statements as properties \({\rm P1}\)--\({\rm P15}\) in his monograph \cite[\S14.2]{Lusztig}. Among them, P4 orders the \(a\)-values along the two-sided preorder, P12 compares the \(a\)-function with that of a parabolic subgroup, and P15 compares left and right multiplication with independent parameters on a fixed degree layer.

In the split case, positivity and boundedness give the properties by \cite[\S15]{Lusztig}. The Hodge theory of Soergel bimodules gives the equal-parameter positivity theorem for Coxeter systems \cite{EliasWilliamson}. The quasisplit case in \cite[\S16]{Lusztig} obtains unequal weights from the restriction of the length function to a fixed-point Coxeter group. For general positive weights the multiplication coefficients can have both signs. In particular, arguments using positivity to rule out cancellation require a different justification. Chen and Hu proved boundedness for all positively weighted Coxeter systems with finitely many simple reflections \cite[Theorem~1.3]{ChenHu}. This gives a uniform upper bound on the degrees.

For finite type \(B_n\), Bonnaf\'e and Iancu described left cells in the asymptotic regime by a signed Robinson--Schensted correspondence \cite{BonnafeIancu}. Geck and Iancu computed the \(a\)-function in that regime \cite{GeckIancu}, and Geck proved the fifteen properties in the generic asymptotic case \cite[Theorem~5.3]{GeckFinite}. For general unequal weights, Bonnaf\'e, Geck, Iancu, and Lam related cells to domino insertion. They showed that, away from the ratios \(1,\ldots,n-1\) of the short weight to the long weight, the leading matrix coefficients lie in \(\{0,1,-1\}\), and the indices supporting each leading column lie in a single left cell \cite[Theorem~2.1 and Proposition~2.3]{BGIL}. They conjectured that the left cells in these parameter ranges are the recording fibres of domino insertion \cite[Conjectures~A(a) and~\(A^+\)]{BGIL}. The complete result for finite \(B_3\) appears in Bonnaf\'e's treatment of rank three and in Gao and Xie's theorem for Coxeter systems with three simple reflections \cite[\S25.1A]{BonnafeBook} and \cite[Theorem~9.1]{GaoXie}.

Unequal weights also arise in Lusztig's construction of weighted affine Weyl groups attached to unipotent blocks \cite[\S\S5, 7]{LusztigBlocks}. For affine Weyl groups with unequal weights, Xie established the properties needed for the based ring of the lowest two-sided cell and determined that ring \cite{XieLowest}. Guilhot and Parkinson proved all fifteen properties for all positive weights in types \(\widetilde G_2\) and \(\widetilde C_2\), using balanced representations and the affine Hecke Plancherel formula \cite{GuilhotParkinsonG,GuilhotParkinsonC}. Dawydiak used the Plancherel formula to bound the denominators of the coefficients of the inverse asymptotic map in the equal-parameter case \cite{Dawydiak}. The formula has also been used to determine the asymptotic algebra in equal-parameter extended affine type \(A\) \cite{CLGLP}. For equal-parameter extended type \(\widetilde B_n\), Parkinson gave a factorization of elements and computed the asymptotic algebra of the second lowest two-sided cell \cite{ParkinsonSecond}.

\begin{maintheorem}\label{thm:main}
Lusztig's properties \({\rm P1}\)--\({\rm P15}\) hold for every positive integer-valued weight function on the finite Coxeter system \(B_n\) and the nonextended affine Weyl systems \(\widetilde B_n\) and \(\widetilde C_n\), in the following ranks:
\[
 B_n\quad(n\geq 1),\qquad
 \widetilde B_n\quad(n\geq 3),\qquad
 \widetilde C_n\quad(n\geq 2).
\]
\end{maintheorem}

The Coxeter system \(\widetilde B_2\) is isomorphic to \(\widetilde C_2\). In rank one the affine system, also denoted \(\widetilde C_1\), is infinite dihedral. Its unequal-parameter case is \cite[\S17]{Lusztig}, and its equal-parameter case is split.

In finite type \(B_n\) the proof uses an induction that carries the off-wall cell lattices together with the fifteen properties. A comparison with standard modules for the rational Cherednik algebra gives a filtration of the original regular module. At integral parameter ratios the filtration is obtained by specialization and an integral projection argument.

In affine type the Plancherel formula assigns a degree to each tempered inducing family. We use finite parabolic subgroups to find a constituent of that degree in every irreducible component of the family. Integral projections onto spectral levels and relative canonical induction then identify the spectral filtration with ideals spanned by the original Kazhdan--Lusztig elements. An integral trace inequality in the resulting leading algebra gives the distinguished elements. For \(\widetilde B_n\) the finite-parabolic witnesses and the trace inequality come from an auxiliary \(\widetilde C_n\) algebra with one endpoint weight zero. The filtration is constructed in the \(\widetilde B_n\) algebra itself.

\section{Hecke algebras and the fifteen properties}\label{sec:prelim}

Let \((W,S)\) be a Coxeter system with length function \(\ell\) and Bruhat order \(<\). A weight function \(L:W\to\mathbb Z\) satisfies \(L(xy)=L(x)+L(y)\) whenever \(\ell(xy)=\ell(x)+\ell(y)\). We take \(L(s)>0\) for \(s\in S\), except in the auxiliary \(\widetilde C_n\) algebra with affine endpoint weight zero. Put \(\mathcal A=\mathbb Z[v,v^{-1}]\). The Hecke algebra \(H\) has normalized standard basis \((N_w)_{w\in W}\), with length-additive multiplication and quadratic relations
\[
 (N_s-v^{L(s)})(N_s+v^{-L(s)})=0.
\]
The bar involution is the semilinear algebra involution sending \(v\) to \(v^{-1}\) and \(N_w\) to \(N_{w^{-1}}^{-1}\). The positive Kazhdan--Lusztig basis consists of its fixed elements
\[
 C_w=N_w+\sum_{y<w}p_{y,w}N_y,\qquad
 p_{y,w}\in v^{-1}\mathbb Z[v^{-1}].
\]
The standard trace has \(\tau(N_1)=1\) and \(\tau(N_w)=0\) for \(w\ne1\), where \(1\) is the identity in \(W\). The \(\mathcal A\)-linear anti-involution \(N_w^*=N_{w^{-1}}\) also satisfies \(C_w^*=C_{w^{-1}}\). Upon specialization at a real \(v>1\) we extend \(*\) conjugate-linearly. The form \(\langle h,k\rangle=\tau(hk^*)\) then has orthonormal basis \((N_w)\).

Write \(h_{x,y,z}\) for the coefficient of \(C_z\) in \(C_xC_y\). The left preorder \(\leq_L\) is the reflexive transitive closure of the arrows from \(y\) to \(z\) for which \(h_{s,y,z}\ne 0\) for some \(s\in S\), with \(z\leq_L y\) for such an arrow. The right preorder \(\leq_R\) is defined by right multiplication. The two-sided preorder \(\leq_{LR}\) is generated by both. The equivalence classes for the symmetric parts of these preorders are the left, right, and two-sided cells, respectively.

For a Laurent polynomial \(f\), write \([v^j]f\) for its coefficient at the integer exponent \(j\) and \(\deg_v f\) for its largest exponent, with \(\deg_v0=-\infty\). Set
\[
 a(z)=\sup_{x,y\in W}\deg_v h_{x,y,z}.
\]
Whenever this number is finite the supremum is a maximum, since the degrees are integral and \(C_1 C_z=C_z\). For strictly positive weights, \(\tau(C_z)\ne0\) by \cite[Proposition~5.4(a)]{Lusztig}. In this case write \(\Delta(z)=-\deg_v\tau(C_z)\), \(n_z=[v^{-\Delta(z)}]\tau(C_z)\), and
\[
 \mathcal D=\{z\in W:a(z)=\Delta(z)\},
 \qquad \gamma_{x,y,z}=[v^{a(z^{-1})}]h_{x,y,z^{-1}}.
\]
Inversion preserves \(a\) by the anti-involution. The auxiliary algebra with a zero endpoint is used only for restrictions and trace calculations. The statements to prove, with the labels of \cite[\S14.2]{Lusztig}, are as follows.
\begin{enumerate}
\item[\({\rm P1}\)] \(a(z)\leq \Delta(z)\).
\item[\({\rm P2}\)] If \(d\in\mathcal D\) and \(\gamma_{x,y,d}\ne0\), then \(x=y^{-1}\).
\item[\({\rm P3}\)] For every \(y\) there is a unique \(d\in\mathcal D\) with \(\gamma_{y^{-1},y,d}\ne0\).
\item[\({\rm P4}\)] If \(z'\leq_{LR}z\), then \(a(z')\geq a(z)\).
\item[\({\rm P5}\)] The nonzero coefficient in P3 is \(n_d=\pm1\).
\item[\({\rm P6}\)] For every \(d\in\mathcal D\), \(d^2=1\).
\item[\({\rm P7}\)] \(\gamma_{x,y,z}=\gamma_{y,z,x}\).
\item[\({\rm P8}\)] If \(\gamma_{x,y,z}\ne0\), then \(x\sim_L y^{-1}\), \(y\sim_L z^{-1}\), and \(z\sim_L x^{-1}\).
\item[\({\rm P9}\)] If \(z'\leq_L z\) and \(a(z')=a(z)\), then \(z'\sim_L z\).
\item[\({\rm P10}\)] The right-hand version of P9 holds.
\item[\({\rm P11}\)] The two-sided version of P9 holds.
\item[\({\rm P12}\)] For \(y\) in a standard parabolic subgroup \(W_I=\langle I\rangle\), \(I\subseteq S\), its intrinsic \(a\)-value is its ambient \(a\)-value.
\item[\({\rm P13}\)] Each left cell contains a unique \(d\in\mathcal D\), and \(\gamma_{y^{-1},y,d}\ne0\) for every \(y\) in that cell.
\item[\({\rm P14}\)] \(z\sim_{LR}z^{-1}\) for every \(z\).
\item[\({\rm P15}\)] If \(a(w)=a(y)\), then for any \(x,x'\in W\),
\[
 \sum_{z\in W}h_{w,x',z}(u)h_{x,z,y}(v)
 =\sum_{z\in W}h_{x,w,z}(v)h_{z,x',y}(u)
\]
in \(\mathbb Z[u,u^{-1},v,v^{-1}]\). Here \(h(u)\) denotes the same Laurent polynomial with indeterminate \(u\). Both sums have finite support because each product of basis elements has finite support.
\end{enumerate}
When P4 holds, the spans of the \(C_z\) with \(a(z)\geq A\) and with \(a(z)>A\) are two-sided ideals for each integer \(A\). Indeed multiplication by \(C_s\), for \(s\in S\), respects the two thresholds by the definition of the preorders, and the \(C_s\) generate \(H\). On the quotient of the former ideal by the latter, apply the left action with indeterminate \(v\) and the right action with indeterminate \(u\) to the common coordinate basis indexed by \(a(z)=A\). The equality in P15 says that these actions commute. In either sum a nonzero term between endpoints of value \(A\) has intermediate index of value \(A\) by P4.

In type \(B_n\) the weight on the adjacent transpositions is \(a>0\) and the short endpoint has weight \(b>0\). In affine type \(\widetilde C_n\) the middle weights are \(a\), the finite endpoint has weight \(b\), and the affine endpoint has weight \(c\). In type \(\widetilde B_n\) the fork and the chain up to the short endpoint have weight \(a\), and the short endpoint has weight \(b\). The notation \(a(w)\) always denotes the function defined by multiplication, whereas \(a\) without an argument denotes the common middle weight.

\section{Relative canonical induction}\label{sec:double}

We use the following construction for both the finite induction and the affine filtration. The algebra of a two-sided cell is the quotient of its downward-closed span by the span of the strictly smaller cells. These are spans of the original \(C_w\). The finite cell algebra in the next lemma has an integral asymptotic algebra \(J_I\) on the same indices. Its product uses the coefficient of degree \(A\) in the cell multiplication, where \(A\) is the common intrinsic \(a\)-value. Its unit is denoted by \(e_I\).

\begin{lemma}\label{lem:double-induction}
Let \(Q\) be a quotient of \(H\) by a two-sided ideal spanned by original Kazhdan--Lusztig elements. Suppose every coefficient of the product of two surviving original basis vectors in \(Q\) has degree at most \(A\). Let \(W_I\) be a finite standard parabolic with \({\rm P1}\)--\({\rm P15}\), and let \(\mathfrak c_I\) be a two-sided cell of intrinsic degree \(A\). Suppose the strictly smaller source cells have zero image in \(Q\). Let \(V_I\) be the image of
\[
 H\otimes_{H_I}(\mathcal A\otimes_{\mathbb Z} J_I)
         \otimes_{H_I}H\longrightarrow Q,\qquad
 h\otimes t_p\otimes k\longmapsto h C_p k \quad(p\in\mathfrak c_I).
\]
Here the source bimodule in the tensor product is the ordinary cell subquotient, with \(t_p\) identified as a vector with its original basis element. Then \(V_I\) is spanned over \(\mathcal A\) by constant integral vectors in the surviving \(C\)-coordinates. Over \(\mathbb Q\) their constant span carries commuting left and right actions with independent parameters. It contains the image of the source cell, and is stable under the degree-\(A\) multiplication operators in \(Q\).
\end{lemma}

\begin{proof}
Write \(\star\) for the product of \(J_I\) and \(\mu_v\) for the ordinary product in the cell subquotient, both on its symbol space. The exact source degree layer is a direct sum of source cell subquotients by P4 and P11 in \(W_I\). On the summand for \(\mathfrak c_I\), take the coefficient of degree \(A\) in the right parameter of P15, with the right input in the source cell. This says that the left action of each \(C_w\) in \(H_I\) commutes with right \(\star\)-multiplication. The right version follows by inversion. A linear map commuting with right multiplication in a unital algebra is left multiplication by its value on the unit. In particular, the left action of \(h\in H_I\) is left \(\star\)-multiplication by \(h\cdot e_I\), and the right action is right \(\star\)-multiplication by \(e_I\cdot h\), where the dots denote the ordinary actions. For vectors \(p,r\in\mathcal A\otimes J_I\),
first apply this fact to \(\mu_v(p,-)\), then apply its right-handed
version to \(\mu_v(-,e_I)\). This gives
\[
 \mu_v(p,r)=p\star d(v)\star r,\qquad d(v)=\mu_v(e_I,e_I).
\]
The coefficients of \(d(v)\) are bar invariant. Its degree-\(A\) coefficient is \(e_I\). Consequently right multiplication by \(d(v)\) for \(\star\) has matrix \(M(v)\) with \([v^A]M(v)=\operatorname{Id}\) and no higher coefficients.

Let \(X\) and \(Y=X^{-1}\) be the minimal representatives of \(W/W_I\) and \(W_I\backslash W\), respectively. In left induction write the relative canonical lift of \(N_x\otimes t_p\) in the form
\[
 \sum_{x'\in X}N_{x'}\otimes(a_{x',x}(v)\star t_p).
\]
The coefficients \(a_{x',x}(v)\) belong to \(\mathcal A\otimes J_I\). To see this, the induced bar on the coset filtration has blocks obtained from the ordinary left \(H_I\) action. Each block commutes with constant right multiplication for \(\star\). The solution of the triangular bar equation with strictly negative off-diagonal coefficients commutes with those same constant maps. Indeed applying such a map to the bar equation preserves the diagonal prescription and the strict negativity. Their difference is zero by taking its maximal coset and comparing its negative coefficients with their bar transforms. This proves right \(J_I\)-linearity of each correction block, giving the displayed expression. The corresponding right correction blocks are right multiplications by elements \(b_{y,y'}(v)\) of \(\mathcal A\otimes J_I\). The sums are finite for each input because each relative Bruhat interval is finite. The same proof works for an infinite ambient Coxeter group.

Relative canonical induction identifies the multiplication images of these lifts with the images of the original \(C_{xp}\) and \(C_{py}\) \cite[Proposition~3.2, Corollary~3.5, Theorem~3.6]{GeckRelative}. The omitted source terms lie in the strictly smaller source cells, whose images in \(Q\) are zero. For a vector \(r\in\mathcal A\otimes J_I\), write \(C_r\)
for its linear expansion in the source \(C\)-coordinates. Use the
\(\mathcal A\)-linear extension of \(\star\) to multiply the correction
vectors and source basis vectors in \(\mathcal A\otimes J_I\).
For \(x\in X\), \(p\in\mathfrak c_I\), and \(y\in Y\), put
\[
 Z_{x,p,y}=\sum_{x',y'}N_{x'}\, C_{\,a_{x',x}(v)\star t_p\star b_{y,y'}(v)}\,N_{y'}
 \quad\text{in } Q .
\]
Write \(C_{e_I,y}\) for the
right relative canonical lift of \(e_I\) at \(y\) followed by
multiplication. It is the constant integral linear combination of
the \(C_{ry}\) given by the \(t_r\)-coefficients of \(e_I\).
The source multiplication formula and associativity of \(\star\) give
\[
 C_{xp}\,C_{e_I,y}=\sum_{r\in\mathfrak c_I}M_{r,p}(v)Z_{x,r,y}.
\]
All original coefficients on the left have degree at most \(A\). If a coefficient in the finite vector of \(Z_{x,r,y}\) at any fixed original coordinate had maximal degree \(j>0\), the leading identity of \(M(v)\) would give a nonzero coefficient of degree \(A+j\) on the right. Therefore all coordinates of all \(Z\) have degree at most zero. The left side and \(M(v)\) are bar invariant. The leading identity makes \(M(v)\) invertible over \(\mathbb Q(v)\), so the coordinates of the \(Z\) are bar invariant and hence constant integers.

Use the same bimodule construction over \(\mathbb Q[v^{\pm1},u^{\pm1}]\) with \(H(v)\) on the left and \(H(u)\) on the right. On the middle space the left action uses \(h\cdot e_I\) at parameter \(v\) and the right action uses \(e_I\cdot h\) at parameter \(u\). These commute by associativity of \(\star\). In the basis obtained by the two relative corrections, the left matrices still depend only on \(v\) and the right matrices only on \(u\), since the corrections on the opposite side commute with each action. At \(u=v\) the map to \(Q\) has the constant columns \(Z\). These columns give the image of the double-induced comparison, since the relative corrections on each side are triangular with identity diagonal. The kernel of a constant matrix over \(\mathbb Q\) extends by scalars to its Laurent kernel. Equivariance on the diagonal makes that kernel invariant coefficient by coefficient under each action, so it is invariant with the parameters independent as well. This proves the commutation on \(V_I\). The column \(Z_{1,p,1}\) is \(C_p\). Stability under the degree-\(A\) operators follows by taking coefficients in the left and right ordinary actions.
\end{proof}

\section{Finite type \texorpdfstring{$B$}{B}}\label{fin:section}

Write \(B_n\) as the group of signed permutations of \(1,\ldots,n\).
Use the simple reflection \(s_0\) that changes the sign of the first
position and the simple reflections \(s_i\) that interchange positions
\(i\) and \(i+1\), for \(1\leq i<n\). The weights are \(b=L(s_0)\)
and \(a=L(s_i)\) for \(i>0\). The trivial group is denoted by \(B_0\).

\begin{theorem}\label{thm:finite-b}
For every \(n\) and every pair of positive integers \(a,b\), the weighted
Coxeter system \(B_n\) satisfies \textup{P1--P15}.
\end{theorem}

For a finite Hecke algebra use its trace \(\tau(N_w)=\delta_{1,w}\).
The irreducible representations are taken over the fraction field of
\(\mathbb Z[v,v^{-1}]\), extended to a splitting field if necessary.
The Schur element \(s_E(v)\) of an irreducible representation \(E\) is
normalized by
\[
 \tau(h)=\sum_E s_E(v)^{-1}\operatorname{tr}_E(h).
\]
Here \(\operatorname{tr}_E\) is the ordinary matrix trace. Write
\(A(E)=\frac12\deg_v s_E(v)\). The automorphism \(\dagger\) is given by
\(N_s\mapsto -N_s^{-1}\) for simple \(s\). On generic labels it is the
sign twist, written \(E\otimes\operatorname{sgn}\). Write \(a_{\mathrm{Sch}}(E)=-\frac12\min\deg_v s_E(v)\)
for the ordinary Schur valuation, where \(\min\deg_v\) means the
least exponent with nonzero coefficient. The
semilinear automorphism \(v\mapsto v^{-1}\), \(N_s\mapsto -N_s\)
preserves the trace and acts on the labels by the sign twist.
Consequently the ordinary Schur valuation of
\(E\otimes\operatorname{sgn}\) is \(A(E)\).

We use three assertions in the induction on \(n\):
\begin{enumerate}
 \item \textup{P1--P15} for all positive integral \(a,b\).
 \item if \(r<b/a<r+1\) with \(r\geq0\) integral, the left and right cells
 are the recording and insertion fibres of rank-\(r\) domino insertion,
 respectively, with the irreducible characters given by their
 two-quotient labels. The two-sided cells are the common-shape sets.
 Left cells with the same character have signed based isomorphic
 cell modules, with the insertion labels preserved.
 \item in the same open ranges, the original left cell module of
 character \(E\), completed at any positive logarithmic lift of a
 root of unity, is the image under the sign-twisted KZ functor of the
 standard Cherednik module labelled by \(E\otimes\operatorname{sgn}\).
\end{enumerate}
Here a signed based isomorphism sends each given basis vector to a
signed basis vector. The notions in the last assertion are specified
in Section~\ref{fin:kzsection}. The first assertion for finite type
\(A\), and its irreducible cell theory, are classical
\cite[Chapter~15]{Lusztig}. We prove its local KZ comparison as well.

\subsection{Off-wall cells and their canonical lattices}\label{fin:cellssection}

Let \(b/a\) lie strictly between the integers \(r\) and \(r+1\).
The rank-\(r\) domino correspondence sends a signed permutation
\(w\) to \((P_r(w),Q_r(w))\), its insertion and recording tableaux.
These are standard domino tableaux of the same partition shape,
with fixed staircase \(2\)-core
\(\delta_r=(r,r-1,\ldots,1)\). The core is filled by zeroes, and
the remaining boxes are tiled by dominoes labelled \(1,\ldots,n\).
The labels weakly increase along rows and columns, and the two
boxes with a given positive label form one domino. We use the
insertion and inverse insertion conventions of
\cite[\S2]{TaskinDomino}. In particular inversion exchanges the
two tableaux, and replacing every letter by its negative
transposes both tableaux. For a shape \(\lambda=(\lambda_i)_{i\geq1}\)
with core \(\delta_r\), padded by zero row lengths,
we use the fixed-core two-quotient as its ordinary bipartition
label. One way to fix the runner convention is to take
\(\ell\) at least the number of rows with
\(\ell\equiv r+1\pmod 2\), form beta numbers
\(\lambda_i+\ell-i\), \(1\leq i\leq\ell\), and read the even
runner first. On each runner, divide the even numbers by two
and subtract one from the odd numbers before dividing by two.
Subtract the runner staircase from the decreasing list to
obtain its partition. Changing \(\ell\) by two preserves
the label. In these ordinary labels a shape \((\alpha,\beta)\)
corresponds to positive cell character
\((\beta^{\mathsf t},\alpha^{\mathsf t})\).
Removing a last domino removes one box of the two-quotient,
and the dimension of the labelled irreducible is the number
of standard tableaux of that shape. These facts follow from
the fixed-core correspondence with standard bitableaux, or
from the two-runner abacus: each domino addition moves a bead
up one step on one runner, hence adds one box to that runner's
partition. A labelled standard tableau is exactly a chain of
such additions. In the asymptotic range \(n\leq r+1\) the
usual type \(B\) insertion description and its character labels
are classical \cite{BonnafeIancu}\cite[\S26.1.B, p.~320]{BonnafeBook}.

\paragraph{Leading matrix units and parabolic transport.}
The unconditional balanced leading algebra for the present weights
is a sum of full matrix algebras with original basis elements
\(t_w\) represented by signed matrix units. A column lies in an
actual left cell and a row lies in an actual right cell.
These statements are \cite[Theorem~2.1 and Proposition~2.3]{BGIL},
in the convention at infinity from Section~\ref{fin:section}.
The leading coefficient of every finite Schur element is one
off the walls: in the cancellation-free formula
\cite[Theorem~3.2]{ChlouverakiJacon}, quantum hooks have leading
coefficient one and a cross factor can tie only if \(b/a\)
is integral. The same normalization holds for type \(A\).
The leading algebra here is defined by the leading
representation matrices before its identification with the
\(\gamma\)-product. We call its columns and rows leading
columns and leading rows. Its involution is \(t_w^*=t_{w^{-1}}\).

We give the parabolic calculation controlling the original indices.
For a finite group and for each parabolic define the central
element \(c=\sum_E v^{-A(E)}e_E\), where \(e_E\) is the primitive
central idempotent of the generic block \(E\).
Use subscripts \(W\) and \(I\) to distinguish the ambient and
parabolic elements, and equip each algebra with the rescaled
product \(h\star k=chk\). The map
\[
 h\longmapsto c_W^{-1}c_Ih
\]
is an injective unital homomorphism for the rescaled products,
compatible with the involutions. In a balanced model the
rescaled regular product on canonical coordinates is bounded
as \(v\to+\infty\), and its limit is the leading algebra.
Indeed the map from original coordinates to the tuple of
scaled representation matrices has an invertible limit by
the signed matrix-unit property. In these matrix coordinates
the rescaled product is ordinary matrix multiplication.

For \(h\) in the source, left rescaled multiplication by its
image is ordinary multiplication by \(c_Ih\). Let \(Y\) be
the minimal representatives of \(W_I\backslash W\) and
\(X=Y^{-1}\) those of \(W/W_I\). In the standard basis the
operator is the direct sum of copies of the source operator
on the cosets \(W_I y\) with \(y\in Y\).
The canonical and standard basis transitions tend to the
identity in both algebras. Therefore the limiting action has
exactly the intrinsic coset blocks in the original canonical
coordinates. The image of an element has a limit as well:
apply its operator to \(c_W^{-1}\), whose limit is the signed
sum of diagonal coordinates, since its scaled matrices are
identities. We obtain a unital integral map of leading
algebras, with left action on \(t_{u y}\), \(u\in W_I\),
given by the source action on \(t_u\) with \(y\) unchanged.
Its right counterpart is given by the cosets \(xW_I\) and
acts on \(t_{x u}\) with \(x\) unchanged. The maps are
transitive for nested parabolics, by the exact generic
formula. Ordinary branching multiplicities survive: the
image of \(v^{A(F)}e_F\) has regular action by \(e_F\),
whose orthogonal isotypic projector in an ambient balanced
block has constant trace
\(\dim(F)[\operatorname{Res}_I E:F]\). Taking the limit
preserves this trace and the idempotent equation.

In particular a move in a proper intrinsic column or row
preserves the ambient leading column or row, respectively.
For the parabolics \(B_j\), \(j<n\), the left source
subword is obtained by keeping the letters of absolute
value at most \(j\), and the right source subword by
standardizing the first \(j\) positions. In the first case
the insertion tableau is the part of \(P_r(w)\) on labels
\(\leq j\), by largest-label deletion
\cite[Lemma~2.18]{TaskinDomino}. The second case records the
part of \(Q_r(w)\) on these labels. Here standardization
replaces absolute values by their ranks while retaining
signs. Hence the source shape labels at \(B_{n-1}\) give
the two predecessor bipartitions of a coordinate.
If these predecessors differ, the ambient leading label
is their unique common upper cover. Indeed its restriction
contains both labels, and in the product of two Young
lattices their componentwise union is the only possible
common upper cover.

The complete tableau labels at all proper ranks are useful
as well. A source diagonal unit acts by a coordinate
projection, and the source unit labels a row or column of
the ambient block. The labels along the nested \(B_j\)
determine the full proper tableau by its successive
shapes. Thus a map along an ambient leading row preserves
the part of the insertion tableau on labels at most
\(n-1\), by commutation with all left source projections.
A map along a column preserves the corresponding recording
part by commutation with the right source projections.

\paragraph{A coordinate quotient criterion.}
The original trace form is Euclidean on the standard
basis. Its canonical Gram matrix tends to the identity at
infinity, so the induced form on a coordinate ideal
subquotient has the same limit, by the Schur complement.
In an original coordinate left-ideal subquotient, the
leading coordinates form a union of whole leading columns.
This follows by taking the limit of the bounded rescaled
ambient action, which preserves the original generic
subquotient. The number of columns of label \(E\) equals
its generic multiplicity. In fact the central projector
\(e_E\) is bounded for the original trace form, and its
limiting matrix is the coordinate projector onto that
block's basis indices: its \((x,y)\) entry in the standard
basis is the limit of
\(s_E^{-1}\operatorname{tr}_E(N_xN_{y^{-1}})\), the
orthonormal matrix pairing of the two leading units.
The limiting trace in the subquotient counts these
indices. Each column has \(\dim E\) indices.

Suppose an irreducible target \(E\) has an integral,
bar-fixed basis and a positive invariant Gram matrix
tending to the identity. Let an irreducible proper cell
module \(V_F\) of character \(F\) embed by signed coordinate
vectors, and suppose
\(\deg_v(s_E/s_F)=0\) with leading coefficient one.
Then the induction counit
\[
 H\otimes_{H_I}V_F\longrightarrow E,\qquad
 h\otimes f\longmapsto h\,i(f)
\]
sends each relative canonical vector to zero or one
signed target coordinate, with every target coordinate
occurring exactly once. Here \(i\) is the embedding.
To prove this, let \(P=ii^*\) for the restricted form,
and let \(x\) run over the minimal representatives of
\(W/W_I\). Schur orthogonality, factoring \(w=xu\) with
\(u\in W_I\), gives
\[
 \sum_x \rho_E(N_x)P\rho_E(N_x)^*=(s_E/s_F)1_E .
\]
Indeed the full Schur sum with \(P\) is
\(s_E\dim(F)1_E\), and the inner parabolic sum is
\(s_F\dim(F)P\). In the chosen bases the sum is
\(\sum_x M_xG_F^{-1}M_x^{\mathsf t}
=(s_E/s_F)G_E^{-1}\), where \(M_x\) is the matrix of
\(\rho_E(N_x)i\) and \(G_F,G_E\) are the two Gram
matrices. Positivity makes every entry of every \(M_x\)
bounded at infinity. Relative canonical correction
preserves this bound and gives bar-invariant integral
Laurent coordinates, hence constant integers. Their
column matrix \(M\) satisfies \(MM^{\mathsf t}=1\) by
taking the limit. Each row thus has one entry \(\pm1\),
in distinct columns. This proves the assertion.
By relative induction \cite[Theorem~3.6]{GeckRelative},
the induced canonical module is an original coordinate
left-ideal subquotient. The kernel is coordinate and the
irreducible quotient is one actual left cell: a union
of more than one strongly connected component of its
coefficient graph would have a proper nonempty initial
union, giving a nonzero proper submodule.

\paragraph{Pure cells.}
We use the preceding criterion to construct at least one
actual cell for each pure label. In the positive convention
let \(\lambda\) be a partition of \(n\), of height \(d\),
with bottom row of length \(l\). Remove that row to obtain
\(\mu\). Let the sign of the short eigenvalue be fixed,
so the pure module is the type \(A\) Specht module of
shape \(\lambda\), inflated with \(N_{s_0}=v^b\) or
\(-v^{-b}\). In the type \(A\) induction from shape
\(\mu\) and the trivial module of \(\mathfrak S_l\),
Pieri gives \(\lambda\) as the unique dominance-minimal
constituent, with multiplicity one. All other constituents
dominate \(\lambda\): a horizontal strip adds at most one
new row, and the partial row sums above row \(d\)
already dominate those of \(\mu\). The type \(A\)
two-sided preorder in the positive convention places
the more dominant shapes below this constituent.
Thus the quotient onto \(\lambda\) is a coordinate
quotient. The identity coset of the induction generates
it, so that proper irreducible coordinate copy embeds
in the quotient, with the original relative basis.
This gives the proper based embedding also for the
inflated module from \(B_{n-l}\times\mathfrak S_l\).
An actual pure \(B_{n-l}\) cell restricts to one
type \(A\) cell basis: its relative-cell filtration
has just one factor because its restriction is
irreducible. Therefore it can be used as the
proper source after the usual type \(A\) based
identification.

With the negative short eigenvalue the Schur ratio of
this induction is the type \(A\) Schur ratio times
\(\prod_{j=1}^l(1+v^{-2b+2a(j-d)})\).
The type \(A\) ratio has degree zero and leading
coefficient one because half the highest degree of a
partition Schur element is \(a\sum_i\binom{\lambda_i}{2}\).
The ratio therefore has the required leading term when
\(b/a>l-d\). For the positive short eigenvalue the
same calculation uses the product with \(2b\) in place
of \(-2b\) and works when \(b/a<d-l\).
These formulas follow by cancelling the unchanged rows
in the pure Schur product of
\cite[Theorem~3.2]{ChlouverakiJacon}. The cross factor
for a box \((i,j)\) in the pure shape is
\(1+v^{\pm2b+2a(j-i)}\) after reversing the box order
within the row. For a negative pure target, use the
first inequality, or apply the second to its sign
twist of transposed shape and use longest-element
duality. Indeed if the largest row has length \(h\)
and occurs \(t\) times, the latter inequality reads
\(b/a<h-t\). We have \(h-t\geq l-d\), with equality
only for a rectangle. The nonintegral ratio therefore
satisfies one of the two strict inequalities. Both
sources have smaller rank. The coordinate quotient
criterion proves by induction that every pure label
has an actual irreducible cell.

\subsubsection{The three-corner and hook coordinates}

We use the following elementary insertion rules in the anchor
calculations. In rank-\(r\) Garfinkle insertion a new largest
positive letter adds a horizontal domino at the end of row one,
and a new largest negative absolute letter adds a vertical
domino at the end of column one. In general one first inserts
into the tableau on smaller absolute labels and reinserts the
larger dominoes in increasing order. A fully covered horizontal
domino moves to the end of the next row. If only its northwest
square is covered, it turns into the vertical domino immediately
to the right of that square. The transposed rules apply to a
vertical domino, and a disjoint domino is unchanged.
These are the rules H1--H3 and V1--V3 in
\cite[\S2.1]{TaskinDomino}. A decreasing positive block of
\(j\) letters all larger than the old labels adds a horizontal
domino to each of the first \(j\) rows. A negative block with
decreasing absolute labels, all larger in absolute value than
the old labels, adds a vertical domino to each of the first
\(j\) columns. Indeed each next letter fully covers the first
block domino and moves the existing block dominoes one row or
column farther. The old smaller tableau is unchanged.

\begin{lemma}\label{fin:rectangleanchor}
The three-corner configurations in the off-wall reverse-insertion
argument, up to transposition, have ordinary bipartitions
\[
 \begin{aligned}
 &((d^{h-1},d-1),(1)),\quad h=d+r,\\
 &((1),(h^{d-1},h-1)),\quad h=d+r+1,
 \end{aligned}
 \qquad d\geq2.
\]
Here \((d^{h-1},d-1)\) has \(h-1\) rows of length \(d\)
and a final row of length \(d-1\). Each shape has a pair of
coordinates in the same leading column, with a common
recording tableau whose last domino is the overlapping
vertical corner, and with insertion last corners in the two
different proper-move components.
\end{lemma}

\begin{proof}
The staircase boundary in the three-corner configuration
is
\[
 (L,L-1,\ldots,t+2,t,t,t-2,t-3,\ldots,1),
 \qquad 2\leq t\leq L-2.
\]
Let \(j=L-t-1\). Its removable corners are the upper
horizontal corner \(\{(j,t+1),(j,t+2)\}\), the vertical
corner \(\{(j+1,t),(j+2,t)\}\), and the lower horizontal
corner \(\{(j+2,t-1),(j+2,t)\}\).
With beta-set length \(L-1\), the even runner divided
by two is \(\{t-1\}\cup\{t+1,\ldots,L-1\}\), while the
odd runner after subtracting one and dividing by two
is \(\{0,\ldots,t-3\}\cup\{t-1\}\).
Their difference in sizes is \(L-2t+1\).
A packed runner pair with size difference \(D\) has
core \(\delta_{D-1}\) for \(D\geq1\) and \(\delta_{-D}\)
for \(D\leq0\), as follows by merging the consecutive
packed beta sets. Thus the core condition gives
\((L,t)=(r+2d,d)\) or \((r+2d+1,d+r+1)\).
The runner partitions, ordered in the fixed-core
convention, are precisely the displayed labels.
Removing the vertical corner packs the runner with
the singleton and gives a pure rectangle with its
southeast box deleted. Removing either horizontal
corner leaves the singleton, and the two mixed
predecessors are different: the lower removal
decreases the even beta rank \(t-1\) by one and
the upper removal decreases the rank \(t+1\) by one.

We now construct an anchor for each configuration.
Write the pure rectangle as \(R=(W^H)\), \(n=WH\),
with \((W,H)=(d,d+r)\) in the first case and
\((d+r+1,d)\) in the second case. Its mixed companion
has one component \(R^-\), obtained by deleting the
southeast box from \(R\), and the other \((1)\).
Put
\[
 p=(W-2)(H-1),\qquad m=(W-1)H,\qquad c=p+H.
\]
Here \(c\) is a letter index in this calculation.
Use consecutive absolute intervals for the blocks below.
In the first case let \(P\) be the concatenation of
the first \(d-2\) blocks in which block \(i\) consists
of \(r+i\) decreasing positive letters followed by
\(i\) negative letters of decreasing absolute value.
In the second case let \(P\) be the concatenation
of the first \(d-1\) blocks in which block \(i\)
consists of \(i-1\) decreasing positive letters
followed by \(r+i\) negative letters of decreasing
absolute value. In both cases \(P\) uses the labels
\(1,\ldots,p\).
Set \(B=(-m,-(m-1),\ldots,-(c+1))\) and
\(C=(n-1,n-2,\ldots,m+1)\). In the first case
with \(d\geq3\) set
\(A=(c,c-1,\ldots,p+2)\) and \(z=-(p+1)\).
In the second case, and in the first case with \(d=2\),
set \(A=(c-1,c-2,\ldots,p+1)\) and \(z=-c\).
The two words are
\[
 w=P A\,(-n)\,B C z,\qquad
 w'=P\,n\,A B C z .
 \tag{1}
\]

Here is the insertion calculation. In the first case
the shape of the first \(i\) pure blocks is
\[
 (r+2i,r+2i-1,\ldots,i+1,i,i,i-1,\ldots,1).
\]
Indeed the positive block adds two boxes to each of
the first \(r+i\) rows, and the negative block then
adds two to each of the first \(i\) columns, whose
heights before this addition are \(r+2i-j\) for
\(1\leq j\leq i\). In the second case the first \(i\)
pure blocks have shape
\[
 (r+2i-1,r+2i-2,\ldots,r+i+1,r+i,r+i,r+i-1,\ldots,1).
\]
The additions are to the first \(i-1\) rows and
then the first \(r+i\) columns. Before the column
additions the latter heights are \(r+2i-1-j\).
These statements start with the core at \(i=0\).

For the first case set \(k=d-1\) and \(h=H-1\).
After \(PA\) the first \(k-1\) column heights are
\(h+k-j\) and column \(k\) has height \(h\).
The letters of \(B\) occupy pairs in column \(j\)
at rows \(h+k-j+1,h+k-j+2\), \(1\leq j<k\).
The largest domino of the first prefix in (1) is
vertical at rows \(h+1,h+2\) of column \(k\).
In the second prefix it is horizontal at columns
\(k,k+1\) of row \(h+1\), since the decreasing
\(A\)-block has carried it through its \(h\) rows.
The \(B\)-pairs are disjoint from this horizontal
pair, and the \(C\)-pairs are in the first \(h\)
rows. When \(z\) is inserted, its initial vertical
pair fully covers the first old \(B\)-pair. Full
covering continues from column to column, so the new
portion with \(n\) deleted is the vertical pair
in column \(k\) at rows \(h+1,h+2\).
This fully covers the old vertical largest domino
in \(w\), and covers only the northwest square
of the old horizontal largest domino in \(w'\).
The two rules give the same final largest domino
at rows \(h+1,h+2\) of column \(k+1\).
When \(d=2\) the \(B\)-block is empty and \(k=1\).
The final letter adds the vertical pair directly
at rows \(h+1,h+2\) in column one, giving the
same conclusion. In all cases the final recording
corner for \(w\) is the largest final vertical
pair. That for \(w'\) is the horizontal pair
in row \(h+2\) at columns \(k,k+1\).

For the second case put \(k=d-1\) and \(t=r+k\).
After \(PA\) the first \(t\) column heights are
\(k+t-j+1\), and column \(t+1\) has height \(k\).
The \(B\)-pairs are at rows \(k+t-j+2,k+t-j+3\)
of columns \(j=1,\ldots,t\).
The largest domino of the first prefix in (1)
is vertical at rows \(k+1,k+2\) of column \(t+1\).
The second is horizontal at columns \(t+1,t+2\)
of row \(k+1\). The \(C\)-block lies in the first
\(k\) rows. The final negative letter begins at
rows \(k+t+1,k+t+2\) of column one. The same
full-cover cascade leaves the vertical pair in
column \(t+1\) at rows \(k+1,k+2\) after erasing
\(n\). The largest domino is then in column
\(t+2\) at rows \(k+1,k+2\) in both tableaux.
It is the final recording corner for \(w\), while
for \(w'\) that corner is horizontal at columns
\(t+1,t+2\) of row \(k+2\). In both configurations
the smaller labels agree by largest-label
deletion, so \(P_r(w)=P_r(w')\) with the claimed
largest domino. The shape follows from the
displayed row and column additions.

It remains to place the inverse coordinates of (1)
in one leading column. They lie in one proper
induced module from \(B_m\times\mathfrak S_H\).
Indeed reversing the last \(H\) entries of the
two inverses to make them increasing gives
minimal coset representatives with respective
last strings
\[
 (-c,m+1,\ldots,n-1),\qquad
 (p+1,m+1,\ldots,n-1).
\]
Their first \(m\) entries are the remaining positive
absolute values in order. The common proper right
factor is the inverse of \(PABz\) in \(B_m\) and
the longest element of \(\mathfrak S_H\).
In the second case \(PABz\) is the next pure block
word. In the first case its tableau is obtained by
deleting the largest \(H\) insertion labels from
the full tableau. The positions just calculated
leave the pure prefix shape at \(i=d-1\).
The runner calculation gives proper ordinary
label \(((d-1)^H,\varnothing)\) in the first
case, and \((\varnothing,(W-1)^H)\) in the
second. For example the first pure prefix shape
at \(i\) has, with beta-set length \(r+2i+1\),
even ranks \(i,\ldots,r+2i\) and odd ranks
\(0,\ldots,i-1\). For the second pure prefix
use length \(r+2i\), giving even ranks
\(r+i,\ldots,r+2i-1\) and odd ranks
\(0,\ldots,r+i-1\). This yields the stated
proper labels with the fixed-core runner order.

The induced module has a coordinate counit
onto the pure rectangle, by the pure-cell
construction: in the positive convention
its type \(A\) rectangle is transposed, and
the proper source removes its last row of
length \(H\). In the first case the target
short eigenvalue is negative and the
criterion is \(b/a>H-W=r\). In the second
it is positive and the criterion is
\(b/a<W-H=r+1\). Both hold.
The part of the induced module with no
negative sign in the coset representative
is the type \(A\) canonical induction from
the corresponding proper \(A\) cell and the
symmetric factor. Indeed the no-sign
representatives lie in \(\mathfrak S_n\).
Their bar transition uses only the type \(A\)
parabolic action. Its image in the pure
target is a nonzero type \(A\) submodule,
because it contains the embedded proper copy.
It is therefore the whole pure target.
The coordinate counit has exactly one
preimage per target coordinate, so all
coset layers with a negative letter are in
its kernel. Thus \(w^{-1}\) is in the kernel.

For \((w')^{-1}\) it suffices to show that
its left \(\mathfrak S_n\) factor has ordinary
insertion shape different from \(R\).
Let \(\rho\) be the list of positions of \(P\) in increasing
signed-value order. If \(P\) has \(i\) blocks, the negative
positions occur in block order \(i,\ldots,1\) and increase
within each block. The positive positions follow in block
order \(1,\ldots,i\) and decrease within each block.
Every position of block \(j\) is smaller than every position
of block \(j+1\), and within a block the positive positions
are smaller than the negative positions.

An increasing subsequence using a negative position of block
\(j\) uses negatives from that block alone and at most one
positive from each later block. A decreasing subsequence whose
last negative position belongs to block \(j\) uses at most
\(i-j+1\) negative positions and can use positives from just one
block of index at most \(j\). For a subsequence using a single
sign, the same block orders apply: an increasing subsequence
uses at most one positive per block, and a decreasing one
uses at most one negative per block or positives from one block.

In the first case the negative and positive blocks of index \(j\)
have lengths \(j\) and \(r+j\). Thus the longest increasing and
decreasing subsequences have lengths at most \(i\) and \(r+i+1\).
There are \(i(r+i+1)\) positions, so Schensted's theorem forces
a rectangle of width \(i\) and height \(r+i+1\). In the second
case the lengths of the negative and positive blocks of index
\(j\) are \(r+j\) and \(j-1\). The same bounds give width at most
\(r+i\) and height at most \(i\), with \(i(r+i)\) positions.
Both rectangles are \(((W-2)^{H-1})\) for the indicated prefix
lengths, with the empty shape when \(P\) is empty.
The two left factors, obtained by listing
positions in signed-value order, are
\[
\begin{split}
 &(c,c+1,\ldots,m,n,\rho,c-1,\ldots,p+1,n-1,\ldots,m+1),\\
 &(c+1,\ldots,m,n,\rho,c,c-1,\ldots,p+2,n-1,\ldots,m+1,p+1).
\end{split}
\]
In the first list every increasing subsequence
has length at most \(W\). It either uses the
initial increasing block, with at most one
subsequent large letter if it omits \(n\),
or uses at most \(W-2\) from \(\rho\) and at
most one from each of the remaining two
decreasing blocks. A decreasing subsequence
uses at most one initial letter and at most
\(H-1\) from one of the three later bands,
which are ordered by increasing values.
Thus the first shape is \(R\), since there
are \(WH\) letters. The second list has the
decreasing subsequence
\(n,n-1,\ldots,m+1,p+1\) of length \(H+1\).
Thus the ordinary shape of the left factor
of \((w')^{-1}\) differs from \(R\). Its minimal
representative for \(B_m\times\mathfrak S_H\)
has only positive entries. In the type \(A\)
induction the corresponding coordinate belongs
to a cell of a different character from the pure
target, so the coordinate kernel contains it.

The two \(B_{n-1}\) predecessors of \(w^{-1}\)
are both the pure \(R^-\), by the recording
corner computation. Among pure children of
this label only \(R\) has \(\mathfrak S_n\)
type \(R\). The sole mixed child is the
claimed companion. Its leading label is
therefore that companion, since the pure
rectangle has multiplicity zero in the
kernel. The two predecessors of \((w')^{-1}\)
differ, forcing the same companion label.
It occurs with multiplicity one in the
proper induction by Pieri, hence once in
the kernel. The coordinate quotient
criterion now puts both inverse indices
in one leading column. Their recording
tableau ends vertically and their two
insertion last corners are the lower
horizontal and vertical corners.
Transposition follows from sign reversal
and the longest-element leading duality,
as explained below.
\end{proof}

We will also use longest-element duality at the
level of leading rows and columns. For completeness,
write \(D_w\) for the trace-dual element specified by
\(\tau(C_xD_w)=\delta_{x,w}\) for every \(x\).
The scaled coordinates of \(D_w\) are trace dual to those
of \(C_w\), since every scaled Schur trace weight tends
to one.
The limiting matrix coordinate map for the \(C_w\)
is invertible. Thus the scaled matrices of \(D_w\)
have limits, and the supported block is the transpose
of the corresponding signed matrix unit.
In the identity
\((D_w N_{w_0}^{-1})^\dagger
 =(-1)^{\ell(w^{-1}w_0)}C_{w^{-1}w_0}\),
the central factor \(N_{w_0}^{-1}\) is scalar in
each simple block. The determinant of \(N_{w_0}\)
on \(E\), computed along a reduced expression
using the two generator eigenvalues, shows that
this scalar has degree \(A(E\otimes\operatorname{sgn})-A(E)\).
Indeed \(w_0\) contains \(n\) short and \(n(n-1)\)
long reflections. In the determinant each
generator's exponent is its weighted character
value at that reflection divided by \(\dim E\)
when recovering the central scalar. This yields
the weighted reflection character scalar, equal
to \(A(E)-A(E\otimes\operatorname{sgn})\) by
the Schur degree-plus-valuation formula in
Lemma~\ref{fin:orientation}. Its leading scalar
is a sign, since its absolute value is determined
by the determinant, a signed monomial. Realize the
sign-twisted block by composing its matrices with
\(\dagger\). This is again a positive model, since
\(\dagger\) commutes with the adjoint involution.
The trace-dual identity sends the transposed unit
to the leading unit of \(C_{w^{-1}w_0}\) in the
sign-twisted block. Inversion transposes the two
matrix indices again. Thus right translation by
\(w_0\) takes rows to rows and columns to columns
with the sign-twisted label. In a signed permutation \(w\), right
translation by \(w_0\) reverses all letter signs
and therefore transposes the two domino tableaux.

\begin{lemma}\label{fin:hookanchor}
The two-corner configurations left by the
noncritical moves have \(n=r+2\) and ordinary
labels \(((1^p),(k))\), where \(p,k\geq1\) and
\(p+k=n\). For each such label there are two
full leading anchor columns and two actual
irreducible anchor cells, one with each
possible last corner.
\end{lemma}

\begin{proof}
In the overlapping \(2\times2\) configuration
without a larger rectangle or another corner,
the boundary is a staircase outside the plateau.
It has shape
\[
 (n,n-1,\ldots,k+2,k+1,k+1,k-1,\ldots,1),
 \qquad 1\leq k<n.
\]
It is the staircase \(\delta_n\) with one added
box. Its beta set with length \(n\) is
\(\{1,3,\ldots,2n-1\}\) with \(2k-1\) replaced
by \(2k\). The even runner is \(\{k\}\) after
division and the odd ranks are
\(\{0,\ldots,n-1\}\setminus\{k-1\}\).
The core is \(\delta_{n-2}\) and the fixed-core
label is \(((1^p),(k))\), with \(p=n-k\).

The two words
\[
 \begin{aligned}
 w&=(n,p-1,\ldots,1,-(n-1),\ldots,-p),\\
 w'&=(-n,p-1,\ldots,1,-(n-1),\ldots,-p)
 \end{aligned}
 \tag{2}
\]
have the same insertion tableau, with last
insertion domino vertical at
\(\{(p,k+1),(p+1,k+1)\}\).
After deleting \(n\), the \(p-1\) decreasing
positive letters extend the first \(p-1\) rows
of the core and the \(k\) negative letters
extend its first \(k\) columns. In \(w\) the
largest horizontal domino has first moved
through the \(p-1\) rows to
\(\{(p,k),(p,k+1)\}\). The last negative
letter covers its northwest square and
turns it vertically to the right. In \(w'\)
the initially vertical largest domino is
pushed successively into columns \(2,\ldots,k+1\)
by the negative letters. The positive
additions do not meet it. These are
respectively the H3 and full-cover V2
rules. The final recording corner of \(w\)
is the lower horizontal one and that of
\(w'\) is the vertical one, as follows by
comparing the shapes before and after the
last insertion. Deleting the absolute label
\(n\) gives the proper asymptotic label
\(((1^{p-1}),(k))\). Thus the common insertion
tableau ends in the first quotient component.

We show that the inverses of (2) have leading
matrices in one column of the positive label
\(E=((1^k),(p))\). Write \(q=v^a\), \(Q=v^b\).
Use the \(n\)-dimensional orthonormal model
with \(N_{s_0}=\operatorname{diag}(Q,-Q^{-1},
\ldots,-Q^{-1})\). For \(1\leq i<n\), let
\(x_i=Q^2q^{-2(i-1)}\) and on coordinates
\(i,i+1\) let \(N_{s_i}\) have block
\[
 \begin{gathered}
 \begin{pmatrix}
 (q-q^{-1})/(1+x_i)&\beta_i\\
 \beta_i&(q-q^{-1})x_i/(1+x_i)
 \end{pmatrix},\\
 \beta_i=\frac{\sqrt{(1+x_iq^2)(1+x_iq^{-2})}}{1+x_i},
 \end{gathered}
\]
acting by \(q\) elsewhere. Use the positive square
root for \(v>1\). The block has trace \(q-q^{-1}\)
and determinant \(-1\). The adjacent three-term
braid follows by multiplication of the \(3\)-by-\(3\)
blocks with \(x_{i+1}=x_i/q^2\). The only needed
off-diagonal squares are
\(1+(q-q^{-1})^2x_i/(1+x_i)^2\).
At the short edge the product of the two
\(2\)-by-\(2\) blocks has trace zero and determinant
one, so its square is \(-1\) in either order.
Disjoint blocks commute. These checks give a
representation. Take its \(k\)-th exterior
power, scaling the long generators by \(q^{1-k}\)
and the short generator by \((-Q^{-1})^{1-k}\).
The braid relations are preserved, and the two
eigenvalues on the exterior powers after scaling
are the original two Hecke eigenvalues. At \(v=1\)
the model has the sign-subgroup weights indexed by
\(k\)-subsets, with a column on the chosen positions
and a row on the complement. The wreath-product
classification gives the label \(E\).

Put \(m=n-1\), \(S=\{p,\ldots,n-1\}\), and let
\(e_S\) be the associated exterior basis vector.
The first inverse is \(xu\), length-additively,
where
\[
 x=s_1\cdots s_{n-1},\qquad
 u=(p-1,\ldots,1,-m,\ldots,-p)\in B_m .
\]
The other inverse is \(s_0xu\) with length one
larger. For the commuting elements
\(N_{s_{j-1}}\cdots N_{s_1}N_{s_0}
 N_{s_1}\cdots N_{s_{j-1}}\), the eigenvalue
on a subset with \(j\) chosen and \(c\) earlier
chosen positions is \(Qq^{-2c}\).
If \(j\) is unchosen it is
\(-Q^{-1}q^{2(j-1-c)}\).
This follows by induction using the displayed
two-coordinate matrices. The element \(u\)
is the product of the reversal on the first
\(p-1\) positions, the sign changes at
\(p,\ldots,m\), and the reversal of that
negative block. The sign changes are length
additive, whereas the last reversal shortens
length. Thus its standard-basis product uses
the inverse of the last reversal's standard
element. On \(e_S\) these factors give the
scalar
\[
 \xi=(-1)^{\binom{k}{2}}Q^k
 q^{\binom{p-1}{2}-\binom{k}{2}} .
\]
In applying the long generators in \(x\) from
right to left, there is a unique path from
\(S\) to \(\{p+1,\ldots,n\}\). It moves each
chosen position once to the right, and gives
the matrix entry
\(\xi q^{p-1}\prod_{i=p}^{n-1}\beta_i\).
There is also a unique path to
\(\{1,p+1,\ldots,n-1\}\). It keeps \(n-1\)
in the first step, passes the remaining
chosen-chosen pairs, and moves \(p\) to \(1\).
Including the short generator, this entry
in the other inverse is
\[
 \xi Q\frac{q-q^{-1}}{1+x_{n-1}}
   (-q^{-1})^{k-1}\prod_{i=1}^{p-1}\beta_i .
\]
Path uniqueness follows successively from
the required membership of \(n,n-1,\ldots,1\),
as each adjacent position is visited only once.

Put \(\kappa=(n-1)a-b\), so \(0<\kappa<a\).
For \(i\leq n-2\) the factors \(\beta_i\)
tend to one, while the last is asymptotic
to \(v^\kappa\). The last upper diagonal
entry has degree \(a-2(b-(n-2)a)\).
Both displayed entries therefore have
degree
\[
 kb+a\bigl(\tbinom{p}{2}-\tbinom{k}{2}\bigr)
       +\kappa=A(E)
\]
and absolute leading coefficient one.
For the last equality the cross hooks in
the column component are \(2-i\),
\(1\leq i\leq k\), and those in the row
component are \(n-1\) at its first box
and \(p-j\) at the later boxes. In
\cite[Theorem~3.2]{ChlouverakiJacon},
the column cross factors all have positive
degree, and only the first row cross factor
has positive degree. Together with the two
ordinary quantum hook products and the
monomial \(q^{-k(k+1)}\), they give the
displayed value and leading coefficient
one. Now the leading trace identity for
\(N_wN_w^*\) is the sum of squares of
all leading matrix entries in the
orthonormal models, with each block
weighted by its reciprocal leading
Schur coefficient. That sum is one.
The single entry of absolute leading
coefficient one therefore forces each
of these two inverse matrices to be a
signed unit, with the common input
column \(S\). This common-column assertion
is independent of the model: it is
equality of their leading products
\(t_{w^{-1}}^*t_{w^{-1}}\) and
\(t_{(w')^{-1}}^*t_{(w')^{-1}}\).
Together with the proper fixed-corner
moves, this identifies one full leading
column. Exchanging \(p,k\) and applying
longest-element duality supplies the
other last corner.

We give an actual cell anchor independently
of the preceding leading calculation.
On a basis \(f_1,\ldots,f_n\), use the
integral model in which \(N_{s_i}f_i=f_{i+1}\),
\(N_{s_i}f_{i+1}=f_i+(q-q^{-1})f_{i+1}\),
and the other coordinates have eigenvalue \(q\).
Let \(N_{s_0}f_1=Qf_1\) and
\[
 N_{s_0}f_j=-Q^{-1}f_j+Q^{-1}(q-q^{-1})q^{j-2}f_1
 \quad(j\geq2).
\]
These generators obey the quadratic and
braid relations: the long generators are
the type \(A\) permutation model, the upper
row commutes with \(N_{s_i}\) for \(i\geq2\)
because its consecutive coefficients have
ratio \(q\), and the short braid is obtained
on \(f_1,f_2\) by the trace-zero product
and on \(f_j\), \(j\geq3\), by substituting
the coefficient \(Q^{-1}(q-q^{-1})q^{j-2}\)
in both products. This model has the same
specialization at \(v=1\) as the orthogonal
model above. Put
\[
 c_j=f_j+q^{-1}f_{j-1}+\cdots+q^{-(j-1)}f_1,
 \qquad t_j=Qq^{-(j-1)}+Q^{-1}q^{j-1}.
\]
Use \(c_0=0\). Direct substitution gives
\[
 \begin{aligned}
 N_{s_i}c_i&=-q^{-1}c_i+c_{i-1}+c_{i+1},\\
 N_{s_i}c_j&=q c_j\quad(j\ne i),\\
 (N_{s_0}+Q^{-1})c_j&=t_jc_1 .
 \end{aligned}
\]
Since the coefficients of \(C_s\) in
this basis are fixed by bar, declaring the
basis fixed defines a compatible bar.
Replace \(c_n\) by \(c_n/t_n\), retaining
the other \(c_j\). The coefficient into
\(c_n/t_n\) for \(N_{s_{n-1}}\) becomes
\(t_n\), and the returning short coefficient
becomes one, so the new basis still spans
an integral invariant lattice.

To check its form, in the \(f\)-basis set
\(h=(1,q,\ldots,q^{n-1})^{\mathsf t}\) and
\(\eta=(q^2-1)/(q^2Q^2+1)\). The matrix
\(1+\eta hh^{\mathsf t}\) is positive and
makes every generator self-adjoint. The
long generators fix the line of \(h\), and
the short adjoint equation reduces to
\((1+\eta)(q-q^{-1})=\eta q(Q^2+1)\).
In the \(c_j\)-basis,
\(h^{\mathsf t}c_j=q^{j-1}+q^{j-3}+\cdots+q^{1-j}\).
For \(i,j<n\) the rank-one Gram contribution
has degree \((i+j-2)a-2b<0\).
After dividing the last column by \(t_n\)
the mixed contributions still have negative
degree. The final squared norm tends to one,
since its numerator and \(t_n^2\) have the
same leading monomial \(Q^{-2}q^{2(n-1)}\).
The Euclidean part tends to the identity
on the earlier coordinates. Hence the
new Gram tends to the identity.

Take the scaled \(k\)-th exterior power of
this lattice, as before. Its basis is integral,
bar fixed, and has limiting Gram identity.
In this basis the exterior vector on the
coordinates \(1,\ldots,k-1,n\) spans the
one-dimensional proper source of
\(B_{k-1}\times\mathfrak S_{p+1}\).
Its long eigenvalues on the first factor
are \(-q^{-1}\) and its short eigenvalue
is \(Q\), while the symmetric factor is
trivial. Indeed in the displayed formulas
all neighbouring replacements on the first
block duplicate an exterior factor, and
every factor is a \(q\)-eigenvector on the
symmetric block. This is an actual
proper singleton by the asymptotic
classification. Its degree is
\[
 (k-1)b-a\binom{k-1}{2}+a\binom{p+1}{2}
 = A(E),
\]
using \(p+k=n\). The Schur ratio has
leading coefficient one. The coordinate
counit therefore constructs an actual
irreducible cell containing the identity
coset source index
\[
 (-(k-1),\ldots,-1,n,n-1,\ldots,k).
\]
This index is an involution. Deleting
the absolute letter \(n\) gives the
proper asymptotic label
\(((1^p),(k-1))\), so the last domino
is in the second quotient component.
The sign-dual construction after
exchanging \(p,k\) gives an actual
anchor in the first component.
\end{proof}

\begin{lemma}\label{fin:domino}
Under the proper-rank induction assumptions, every rank-\(r\)
recording fibre is one original left cell with its labelled
irreducible character. Insertion fibres are the right cells.
\end{lemma}

\begin{proof}
We first identify the leading fibres. Fix an insertion
tableau. In its fibre, classify words by the corner occupied
by the last recording domino. For a fixed corner, reverse
insertion fixes the last signed letter and the prefix
insertion tableau. Thus the words in that corner class
are related by proper \(B_{n-1}\) moves. The noncritical
cases of the reverse-insertion proof of
\cite[Theorem~3.5]{TaskinDomino} join different corner
classes by these moves and ordinary signed-alphabet
Knuth moves. We specify the use of its case analysis.
When the northeast region of a lower corner and the
southwest region of an upper corner contain an
intermediate removable domino, reverse insertion at
the three corners gives a triple \(c,b,a\), with \(b\)
greater than \(c,a\) by its Lemma~2.28. The appropriate
Knuth switch is \(cba\leftrightarrow bca\) if \(c<a\)
and \(cba\leftrightarrow cab\) if \(a<c\).
The recording corner switches by its Corollary~2.32.
For overlapping corners in a rectangle larger than
\(2\times2\), the two corners exposed by the first
removal give the same triple and switch
(Case~3.1.1). Cases~3.2.1, 3.2.2 before its final
subcase, and 4.1 reduce to these switches through a
third or fourth corner. Case~4.2 has \(n\leq r+1\)
and is asymptotic. The two configurations left by this
reduction are the overlapping pair with no larger
rectangle in Case~3.1.2, and the final three-corner
configuration of Case~3.2.2. In the former the shape
and the rank are those in Lemma~\ref{fin:hookanchor}.
In the latter, tracing the staircase boundary gives
the shape in Lemma~\ref{fin:rectangleanchor}, up to
transposition. The lower and upper horizontal corner
classes are already joined by the intermediate-corner
switch, since their region contains the plateau square.
Every Knuth move just used is a type \(A\) move in the
proper subgroup on the permutation generators. The
parabolic formulas therefore preserve the ambient
leading row on all of these moves.

For a nonexceptional shape with at least two removable
corners, choose a recording tableau whose last corner
differs from that of the fixed insertion tableau.
Their proper predecessors differ, so the unique-cover
argument above identifies the ambient leading label.
The full fixed-insertion fibre is in its one leading
row, and its size is the dimension of that label.
The row and the fibre therefore coincide.

For a three-corner shape,
Lemma~\ref{fin:rectangleanchor} gives a full leading
column, with its recording tableau ending in the
overlapping vertical corner. Indeed its anchor pair
joins the two remaining corner components within that
recording fibre, and the dimension gives equality.
Label the rows by the insertion tableaux on this
column, and the columns by the recording tableaux
on the inverse row. Their common diagonal element
is an involution, since the involution fixes a
signed diagonal unit. The two labels agree there.
At a matrix position with distinct last corners, the
proper tableau labels from parabolic transport give
both predecessors. The known block label is their unique
common upper cover. A predecessor tableau has only one
extension to that shape, so both complete tableaux are forced.
For any row ending at a horizontal corner, take a
recording tableau ending at the other horizontal
corner and one ending at the vertical corner.
The two forced coordinates connect the two corner
components in that row. For a row ending vertically,
use its known coordinate in the anchor column and a
coordinate ending horizontally. The proper moves through
these coordinates put the whole insertion fibre in the row.
Its size equals the row dimension. For a two-corner hook,
Lemma~\ref{fin:hookanchor} supplies two full anchor
columns, one for each last corner. Label using the
first column and its inverse row. The second column
is placed by its intersection with a row having the
opposite last corner, which is already forced by
the two predecessors. Each row has an entry from each
last-corner class, one by its known entry in a full anchor
column and the other by the distinct-corner argument.
Proper moves fill the row and the dimension gives equality.
This proves the required
row and column statements for the exceptional shapes.

After these blocks are exhausted, the remaining
labels and shapes have just one corner. They are
pure rectangles. A predecessor of positive size
has at most one one-corner parent in ranks \(n\geq3\):
deleting the southeast box from a rectangle with
both side lengths greater than one determines the
rectangle from its two row lengths, while a single
row or column determines its extension unless
the predecessor is a single box. The remaining
coordinate therefore has its labelled block by
restriction to \(B_{n-1}\). The fixed-corner move
and dimension give its entire row. Inversion
gives every corresponding column.

It remains to exclude mergers of leading columns into
actual left cells. Relative induction fixes one proper
\(B_{n-1}\) left cell for all indices in an actual
ambient cell, by \cite[Theorem~3.6]{GeckRelative}.
If its known leading column has predecessor \(F\),
its character is a multiplicity-free sum of parents
of \(F\), since \(B_{n-1}\) branching is
multiplicity-free. A proper based isomorphism between
source cell lattices induces an isomorphism preserving
the relative canonical basis up to the same signs.
It sends \(N_x\otimes C_u\) to
\(N_x\otimes(\pm C_{u'})\) and commutes with bar, so
canonical uniqueness gives the claim. Consequently
it transports actual cells and their characters along
proper right moves, using the induction hypothesis
that the isomorphism preserves the insertion label.
This also applies to the proper type \(A\) moves,
by ordinary same-shape based equivalence.

If a proper-move component of recording tableaux
has two distinct predecessors, all the actual
characters there coincide and each is a sum of
common parents. The only common parent is the
given shape. This proves actual irreducibility in
all nonexceptional multiple-corner cases.
The single-corner pure rectangles already have
one actual irreducible cell by the pure-cell
construction. Within a fixed last-corner class,
the proper \(B_{n-1}\) based isomorphisms change
the recording prefix arbitrarily while keeping
the insertion prefix and final letter fixed.
Thus that irreducibility propagates to every
recording tableau in the class.
For a three-corner shape the two horizontal
classes have distinct predecessors and are already
irreducible. The vertical class has a pure
predecessor, with just one mixed parent. Since
all the pure columns are already their own
actual cells, no such column can merge with
the mixed column. Multiplicity one proves
irreducibility there. For a hook,
Lemma~\ref{fin:hookanchor} supplies an actual
irreducible anchor for each last corner. The same
proper transport reaches every filling in either
class. This completes the proof.
\end{proof}

\begin{lemma}\label{fin:based}
Under the same assumptions, all actual left cells of a
given character \(E\) have signed based isomorphic
lattices, preserving the insertion labels. When the
proper source of Lemma~\ref{fin:orientation} has
\(E\) as its unique minimum-degree constituent, its
induced canonical lattice surjects onto the original
lattice of every actual left cell with character \(E\).
\end{lemma}

\begin{proof}
The chosen proper irreducible \(F\) occurs with
multiplicity one in \(\operatorname{Res}_I E\) and
\(A(F)=A(E)\). Restrict an actual left cell of
character \(E\). For a minimal representative \(y\) of a right
coset \(W_Iy\), the \(H_I\)-generator edges within the coset
are the intrinsic edges, by \cite[Lemma~4.3]{GeckRelative}.
Thus if the ambient left cell meets \(D y\) for an intrinsic
left cell \(D\), it contains \(D y\). Filtering the restricted
module by cosets and by intrinsic left cells gives factors
of the characters of these \(D\), by the same coefficient
formula and \cite[Proposition~4.4]{GeckRelative}.
There is exactly one such relative cell of character \(F\).
Any edge out of it for a source generator has intrinsic
two-sided label below that of \(F\), by the same proposition.
By proper P4 its spectral degree is at least
\(A(F)\). On the other hand a restriction
constituent has degree at most \(A(E)\):
the restriction of the trace gives
\(s_F^{-1}=\sum_G [\operatorname{Res}_I G:F]s_G^{-1}\)
with positive leading terms, and hence the
inequality. Proper P11 and the proper two-sided
classification now force the same label \(F\).
Multiplicity one prevents an edge to another
relative cell of that label. Thus the chosen relative
cell spans an actual source coordinate submodule.

The target lattice has Gram tending to the identity
as an original cell quotient. The Schur ratio is
a degree-zero unit at infinity by off-wall
normalization. Apply the coordinate quotient
criterion above, using the proper signed based
identification of the source. For any two target
cells the resulting kernels have the same generic
span, since the target constituent has multiplicity
one in induction. Both kernels are coordinate
submodules, so they are identical, yielding the
signed based isomorphism. If the proper source
is obtained for \(E\otimes\operatorname{sgn}\),
exact longest-element cell duality
\cite[Proposition~11.6 and Corollary~11.7]{Lusztig}
transfers the based isomorphism to \(E\) by the signed
transpose of the cell matrices. Finally a constant
based \(H\)-isomorphism intertwines the action of every
\(v^{-A(E)}C_x\) and hence of every limiting leading matrix.
It takes a leading column to the same-row
coordinates of the other column. By
Lemma~\ref{fin:domino} these are exactly the
corresponding insertion labels.
\end{proof}

\subsection{Category \texorpdfstring{$\mathcal O$}{O} and the spectral filtration}\label{fin:kzsection}

Let \(V_\Gamma\) be the original cell lattice of a finite left cell
\(\Gamma\), with its canonical basis. For a root of unity \(\zeta\),
choose a positive real \(\lambda\) with
\(\exp(2\pi\mathrm i\lambda)=\zeta\), and use the complete local ring
\(R=\mathbb C[[u]]\) with \(v=\exp(2\pi\mathrm i(\lambda+u))\).
This identifies \(R\) with the completion at \(v=\zeta\), since the
linear term of \(v-\zeta\) is nonzero. Use the corresponding
Cherednik category \(\mathcal O_R\), with standard module
\(\Delta_R(U)\) for an ordinary group label \(U\). This category has
the finite split highest-weight realization of
\cite[Theorem~5.2]{RouquierSchur}. Its KZ functor is exact,
represented by the projective \(P_{\mathrm{KZ}}\), and sends that
projective to the regular Hecke module. These statements follow
from \cite[Theorems~5.13, 5.15 and 5.16]{GGOR} and
\cite[Proposition~4.36 and \S5.2]{RouquierSchur}, with the KZ
normalization in \cite[\S15]{RouquierErrata}. Set
\[
 F_R(M)=\bigl(\mathrm{KZ}_R(M)\bigr)^\dagger,
\]
where the superscript denotes twisting the Hecke action by \(\dagger\).
For type \(B\) the Dunkl--Griffeth parameters on this line are
\[
 c_0=-2a(\lambda+u),\qquad
 d_0-d_1=-4b(\lambda+u),\qquad d_0+d_1=0.
\]
In the monodromy normalization of \cite[(1.18)]{DunklGriffeth},
the generators \(T_i\) attached to \(s_i\) have roots
\(v^b,-v^{-b}\) for \(i=0\) and \(v^{2a},-1\) for \(i>0\).
Thus \(N_{s_0}=T_0\) and \(N_{s_i}=v^{-a}T_i\) for \(i>0\).

For a finite multiset \(Z\) with decreasing list \(z_1,\ldots,z_m\),
write \(n(Z)=\sum_{i=1}^{m}(i-1)z_i\). For a partition \(U\),
\(n(U)\) applies this definition to its list of row lengths.

\begin{lemma}\label{fin:strict}
In the residue category at each positive logarithmic lift, write
\(\Delta(U)\) for the residue standard and \(L(U)\) for its simple
head. If \(L(U')\) occurs in \(\Delta(U)\) and \(U'\ne U\), then
\(a_{\mathrm{Sch}}(U')<a_{\mathrm{Sch}}(U)\).
The generic fibre of \(\mathcal O_R\) is split semisimple.
The corresponding assertions hold in type \(A\) and for products.
\end{lemma}

\begin{proof}
For a box \((i,j)\) in colour \(k\in\{0,1\}\), its charged content
is \(j-i+b/a\) when \(k=0\) and \(j-i\) when \(k=1\).
The triangular generalized weights in
\cite[Theorem~1.3(a) and (4.3)--(4.4)]{DunklGriffeth}
match the boxes of \(U\) with the boxes of \(U'\), if \(L(U')\)
occurs. For a matched pair at positions \((i,j)\), \((i',j')\)
with colours \(k,k'\) and charged contents \(\eta,\eta'\), the
necessary equations are
\[
 m=d_k-d_{k'}+2c_0\bigl((j-i)-(j'-i')\bigr),\qquad
 m\in\mathbb Z_{\geq0},\qquad m\equiv k-k'\pmod2 .
\]
The comparison uses the lowest joint weight of \(L(U')\)
and the triangular diagonal weights in \(\Delta(U)\).
Substitution of the residue parameters gives
\(m=4a\lambda(\eta'-\eta)\). Thus the contents weakly increase,
and equality preserves the colour.

Cancel common boxes by following the matching through any common
vertex, using the row, column and colour to identify that vertex.
This leaves a matching between the two set differences. On every
remaining path the contents strictly increase. Otherwise every
edge would preserve both colour and content, whereas boxes on one
diagonal of a given partition form an initial interval of that
diagonal. Both set differences cannot contain boxes on the same
coloured diagonal. Sort the two remaining lists of contents in
increasing order. The sorted contents satisfy strict entrywise
inequalities, since the first \(i\) target entries have \(i\)
distinct strictly smaller sources.

Starting with the common diagram, add the unmatched boxes in this
sorted order in both diagrams. Within a row they are added from
left to right. Each matched pair raises two symbol entries,
one in each diagram, by one. The old entry is the charged
content of the added box plus \(N-1\), where \(N\) is the
common padding length in the symbol of Lemma~\ref{fin:orientation}.
The target old entry is therefore larger. The intermediate
row lengths give multisets of entries, which suffice for
the comparison. For a real threshold \(t\), raising
\(x\) to \(x+1\) increases the sum of the positive parts
\(\sum_z\max(z-t,0)\) by
\(\max(x+1-t,0)-\max(x-t,0)\), a nondecreasing function of \(x\).
The increase is strictly larger for some \(t\) when the old
entries differ. The target symbol therefore strictly majorizes
the source symbol when the diagrams differ. Indeed the two
multisets have the same sum, and comparison of the positive-part
sums is the majorization criterion. For a decreasing list
\(z_1,\ldots,z_m\),
\[
 n(Z)=(m-1)\sum_i z_i-\sum_{j=1}^{m-1}\sum_{i=1}^j z_i .
\]
Strict majorization strictly decreases this statistic. The
Schur symbol formula from Lemma~\ref{fin:orientation} gives the
strict inequality.

In the fraction field the same necessary equations use
\(\lambda+u\) in place of \(\lambda\). Since \(m\) is constant,
they force equality of charged contents and then equality
of colours. The two partitions in each colour are determined
by their diagonal lengths, so \(U'=U\).
Every standard is then simple and BGG reciprocity makes every
projective cover simple. This proves generic semisimplicity.
For the symmetric group the weight comparison is the single-colour
case of the same formula, with \(2a\lambda\) instead of
\(4a\lambda\) and ordinary contents. Its Schur statistic is
\(a\,n(U)\) for the ordinary partition \(U\). The same argument
applies. Standards and spectral degrees factor on products.
\end{proof}

By BGG reciprocity and equality of the standard and costandard
classes \cite[Theorem~2.19 and Proposition~3.3]{GGOR},
the projective kernel over a standard has a filtration by
standards with strictly larger Schur valuation. Thus the same
standards give a highest-weight structure ordered by that
valuation, with unequal labels of equal valuation incomparable.
The residue-field criterion
\cite[Theorem~4.15]{RouquierSchur} gives the same order over \(R\).
In particular,
\[
 \operatorname{Ext}^1_{\mathcal O_R}
    (\Delta_R(U),\Delta_R(U'))=0
 \quad\text{if}\quad
 a_{\mathrm{Sch}}(U)\geq a_{\mathrm{Sch}}(U') .
\]
This includes self extensions. Projective standard filtrations
can be ordered with the greater valuations at the bottom, and
sections of equal valuation are direct sums. These are the
standard filtration properties in
\cite[Proposition~4.13]{RouquierSchur}.

We record two compatibility facts needed for the use of KZ.
Its generic labels are the ordinary Tits labels on every such
logarithmic line. To see this, use the holomorphic
standard-module connection on the complex logarithmic line
\cite[\S3.4]{ShanKZ}. On the complement of the discrete nonsemisimplicity set the
primitive central idempotents of the split seminormal representations
vary holomorphically
\cite[(2.4), Corollary~3.12 and Theorem~3.14]{MathasMatrix}.
Each acts on the holomorphic KZ standard by an idempotent of
locally constant rank. At logarithm zero the KZ standard is
the ordinary irreducible \(U\), so its idempotent acts with full
rank and all others with rank zero. The complement is connected.
The same ranks and the seminormal dimension formula therefore
identify the KZ standard with the irreducible of label \(U\)
throughout the complement.
The same comparison over the completion follows by specializing
the holomorphic family and comparing its character germs.

Also, relative parabolic induction and restriction are exact,
biadjoint and compatible with KZ over \(R\)
\cite[\S2.8]{LosevDerived}. They preserve filtrations by standards.
Here is the integral argument for the filtration claim.
In the finite \(R\)-algebra realizations, restriction is tensor
with a finite bimodule, projective on the input side by exactness
and on the output side by preservation of projectives. Its
adjoint is Hom from that bimodule, so both functors preserve
\(R\)-freeness and commute with reduction of the defining bimodule.
To identify the reduced restriction, use the completion description
in \cite[\S2.8]{LosevDerived}. Completion at the parabolic point
commutes with reduction modulo \(u\) on the finite polynomial
modules. The centralizer isomorphism specializes by its formula
\cite[Theorem~3.2]{BezrukavnikovEtingof}, as its denominators are units
in the point completion. The restricted object is characterized by
its completion under the equivalence with the completed category.
Its reduction is therefore the field restriction, and biadjunction
identifies the reduced induction. At the residue field induction and
restriction preserve standard filtrations, with ordinary
branching multiplicities \cite[Lemma~2.24]{LosevSurvey}.
To lift a standard filtration of a free \(R\)-module, take a
maximal standard, which is a projective summand \(P\) of the
finite algebra, with \(\operatorname{End}(P)=R\). Its evaluation
map \(P\otimes_R\operatorname{Hom}(P,M)\to M\) reduces to the
inclusion of the maximal-standard trace: the copies of that
projective standard can be placed at the bottom of the residue
filtration. The projective copies move to the bottom because any extension
with the maximal standard as quotient splits. Hom from this
projective to each remaining standard is zero, since the simple
head of the projective does not occur in any remaining standard.
Thus evaluation identifies its source modulo the uniformizer
with the sum of the bottom copies. The source is free, and a
unit minor gives an injective map with free cokernel. This cokernel is a module for the split quasi-hereditary
quotient by the corresponding heredity ideal. Induction on
the labels lifts the whole filtration. Exactness then gives
preservation for all standard-filtered modules.

\begin{lemma}\label{fin:recognition}
Under the proper-rank induction assumptions and the off-wall
actual-cell statement of Lemma~\ref{fin:domino}, every original
left cell of character \(E\) satisfies
\[
 V_\Gamma\otimes R \simeq
 F_R\Delta_R(E\otimes\operatorname{sgn}).
\]
The analogous assertion holds in equal-parameter finite type \(A\).
\end{lemma}

\begin{proof}
First suppose \(E\) is the unique constituent of minimum spectral
degree in the proper induction of Lemma~\ref{fin:orientation}.
By Lemma~\ref{fin:based} its original lattice is a quotient
of the corresponding proper canonical induction by an integral
surjection. The proper lattice is already recognized by induction.
In category \(\mathcal O_R\), the induced standard has exactly
one standard factor labelled \(E\otimes\operatorname{sgn}\) at
the smallest valuation. The Ext vanishing above moves it to a
quotient: an adjacent factor of larger valuation above it
splits off from it, so the two positions can be swapped.
Applying \(F_R\) gives a surjection from the same induced
Hecke lattice to \(F_R\Delta_R(E\otimes\operatorname{sgn})\).
Both quotients are \(R\)-free. Over the fraction field both
kernels are the sum of all isotypic summands except the single
copy of \(E\). Saturated submodules of a free lattice are
intersections with their generic spans. Thus the two kernels
coincide.

For a label for which this induction is obtained only after
the sign twist, use exact longest-element duality on the
original lattices and homological duality on the standards.
More precisely, write \({}^\vee\) for the linear contragredient
with respect to \(N_w\mapsto N_{w^{-1}}\), with the dual basis.
The lattice of \(\Gamma w_0\) is
\((V_\Gamma^\vee)^\dagger\) up to signs, by
\cite[Proposition~11.6 and Corollary~11.7]{Lusztig}.
This formula uses right translation by \(w_0\) and applies
also to type \(A\). It follows from the trace-dual identity
used in Proposition~\ref{fin:close}. If one uses left translation,
the additional diagram automorphism is conjugation by the
integral unit \(N_{w_0}\).
Homological duality takes \(\Delta_R(U)\) to
\(\Delta_R(U^\vee\otimes\operatorname{sgn})\). The target
has the same parameter, since the reflections have order two
\cite[Remark~4.5 and Proposition~4.10]{GGOR}. Over \(R\)
the standard computation uses the polynomial Koszul resolution
over \(R\) and the PBW decomposition, and after localization
the KZ identity is duality of the free flat connection
\cite[\S5.4.2]{GGOR}. For a monodromy generator the
anti-map takes its inverse times the product of its two
eigenvalues. In normalized generators that product is \(-1\),
so the anti-map is \(N_s\mapsto -N_s^{-1}\). The ordinary
labels in these finite Weyl groups
are self-dual. Applying these dualities to the already recognized
paired cell proves the assertion for \(E\).

For type \(A\) induct on the size \(m\) of the symmetric group,
with the two one-dimensional initial cases. For a partition
\(\mu\) of \(m\), let \(W_J\) be the row Young parabolic and
\(w_J\) its longest element. The left ideal generated by
\(C_{w_J}\) is the coordinate span of all \(C_{xw_J}\) for
minimal coset representatives \(x\). In fact the simultaneous
right positive-eigenvalue equations select exactly the
coordinates having all the descents of \(J\), and the
\(N_xC_{w_J}\) are unitriangular in those coordinates.
The left cell of \(w_J\) affords the ordinary Specht character
\(\mu\), by the usual Robinson--Schensted description. Its
coordinate quotient in this ideal is a quotient of induction
from the trivial positive representation of \(W_J\). Type
\(A\) based equivalence supplies the quotient for any cell
of the same label. Young's rule makes \(\mu\) the unique
dominance-minimal constituent, with multiplicity one. In
positive coordinates its spectral degree is
\(a\sum_i\binom{\mu_i}{2}\), strictly increasing under strict
dominance. Hence the preceding direct argument applies when
\(\mu\ne(m)\) and \(W_J\) is proper. The sign label
\((1^m)\) can also be obtained from the empty parabolic as
the unique minimum of the regular character. Longest-element
duality gives \((m)\). This completes the type \(A\)
initialization and the required product statements.
\end{proof}

\begin{lemma}\label{fin:e1}
Off the walls, the recognition of Lemma~\ref{fin:recognition}
and the irreducibility of the actual left cells imply that for
each \(d\) the spectral ideal with generic labels \(A(E)\geq d\)
is spanned by a subset of the original \(C\)-basis.
\end{lemma}

\begin{proof}
Work over the completed ring \(R\). For a simple reflection
\(s\), let \(S_s^+\) be its one-dimensional positive Hecke
module, on which \(N_s\) acts by \(v^{L(s)}\). Put
\[
 T_R=H_R\oplus\bigoplus_s H_R\otimes_{H_{R,s}}S_s^+ .
\]
The rank-one induced summand is \(H_RC_s\), by the
standard coset basis. The functor
\(G_T=\operatorname{Hom}_{H_R}(T_R,-)\) is exact on every
coordinate left-ideal filtration and its subquotients.
Indeed the positive rank-one eigenvectors in a coordinate
subquotient have only left-descent coordinates for \(s\).
The ascent coordinate of \((N_s-v^{L(s)})x\) is its
coefficient in \(x\) times
\(-v^{L(s)}-v^{-L(s)}\), a nonzero element of the domain
\(R\). This follows from the generator formula, whose
off-diagonal outputs are left descents. Each surviving
descent coordinate lifts as a positive eigenvector, proving
the required exactness.

The highest spectral degree standard of rank one has
\(F_R\)-image \(S_s^+\) and is projective by the order in
Lemma~\ref{fin:strict}. Denote it by \(\Delta_s^+\). The
projective
\[
 Q_R=P_{\mathrm{KZ}}\oplus
       \bigoplus_s\operatorname{Ind}_s\Delta_s^+
\]
maps to \(T_R\) under \(F_R\), with the same endomorphism
algebra by full faithfulness on projectives.
Its additive closure is generated by the projective covers
of residue simples whose support has codimension at most one,
lifted to \(R\).
For rank one \(P_{\mathrm{KZ},s}\) together with
\(\Delta_s^+\) generates the projectives. If the two Hecke
roots are different then KZ already detects both simple
heads. If they coincide, exactly the high standard has
the finite-support simple head and the other head survives
KZ. This follows directly from the two rank-one standard
modules, or the rank-one calculation in
\cite[proof of Lemma~4.4]{LosevDerived}.
In higher rank, restriction to the rank-one stabilizer
of a generic point on a reflection hyperplane detects
the simple heads with support of codimension one, by
parabolic support detection in
\cite[\S2.8 and proof of Lemma~4.4]{LosevDerived}.
Induction and adjunction give the corresponding
projective summands. Inducing \(P_{\mathrm{KZ},s}\)
gives the regular-image projective already represented by
\(P_{\mathrm{KZ}}\). This verifies the assertion over the
residue field, and projective summands lift over \(R\).

Let \(\widetilde F_R=\operatorname{Hom}_{\mathcal O_R}(Q_R,-)\). The enlarged functor is still fully faithful on projectives.
A homomorphism between its images of two projectives restricts,
via the idempotent for \(P_{\mathrm{KZ}}\), to a homomorphism
between their KZ images. Lift it by KZ full faithfulness.
After subtracting that lift, the homomorphism vanishes after
precomposition with every map \(P_{\mathrm{KZ}}\to Q_R\).
KZ faithfulness on projectives then makes it zero.
Its residue quotient is fully faithful on standard-filtered
objects by \cite[Lemma~4.3]{LosevDerived}, which uses precisely
the projective covers for support of codimension at most one.
Indeed a standard-filtered object is free over the polynomial
ring, since standards are free over the polynomial ring and extensions
split over that ring. Objects in the kernel have support of
codimension at least two. They admit no map to an object free over the polynomial ring. An extension of one by an object free over the polynomial ring splits:
off the support the extension is identified with that free
object, and taking sections there extends it back by Hartogs
across codimension at least two. The restriction and extension
map respects the Cherednik action, which sheafifies over
the quotient of the reflection space by the finite group.
These Hom and Ext vanishings identify the morphisms between
standard-filtered objects with their morphisms in the Serre
quotient.
Since \(R\) is a discrete valuation ring and the generic
category is split semisimple, \cite[Propositions~4.41--4.42]{RouquierSchur}
then identify \(\widetilde F_R\) as an exact equivalence
from standard-filtered objects onto modules filtered by its
standard images.

For a standard-filtered object \(M\) the natural map
\(\widetilde F_R M\to G_T(F_R M)\) is an isomorphism.
On the \(P_{\mathrm{KZ}}\)-summand this is the defining
comparison. On the rank-one summands use relative adjunction
and compatibility with restriction. In rank one the
comparison
\(\operatorname{Hom}(\Delta_s^+,M)\to
 \operatorname{Hom}(S_s^+,F_R M)\)
is an isomorphism on both standards, since their generic
labels are different, the Hom modules are torsion-free,
and the identity maps to the identity. Induct on the
standard filtration. A last factor \(\Delta_s^+\) splits
by projectivity. For the other last factor both Hom spaces
into that factor vanish, so both functors have the same
value as on the preceding subobject. This proves the
natural comparison, including compatibility with the
endomorphism actions.

Choose a left-cell filtration of the regular \(H_R\)
given by a linear extension of its left-cell order.
Apply \(G_T\), which is exact on that filtration. Its
factors are \(\widetilde F_R\)-images of standards by
Lemma~\ref{fin:recognition}. The preceding equivalence
lifts the entire flag to a standard-filtered object
whose total image is \(\widetilde F_R(P_{\mathrm{KZ}})\).
Full faithfulness identifies the total object with
\(P_{\mathrm{KZ}}\), and the idempotent selecting its
summand in \(Q_R\) recovers the original Hecke flag.
The same argument lifts each two-cell subquotient.

Suppose two adjacent cells of different spectral values
are ordered with the smaller value below the larger.
Their lifted extension splits by the displayed Ext
vanishing. The generic projector onto the lower cell
is unique because the generic labels are distinct.
Thus this projector is regular at every root of unity,
by completing at each of them as above. The factors of the
Schur elements vanish at finite nonzero values only at
roots of unity. At any other such value the Hecke algebra
is split semisimple and its generic block projectors are regular
by \cite[(2.4) and Corollary~3.12]{MathasMatrix}.
The projector matrix is therefore Laurent polynomial.
It is fixed by bar, by uniqueness of the projection
onto the coordinate submodule. For positive real \(v\)
the original trace gives the Euclidean form in the
standard basis. The canonical Gram matrix tends to the
identity at infinity, as does the Schur complement
on the two-cell subquotient. The generic projector is
orthogonal for this form and hence bounded at infinity.
A bar-fixed Laurent polynomial bounded there is constant.
The limiting Gram identity makes this constant projector
the ordinary coordinate projection. Its coordinate
complement can now be placed below the other cell.
Repeating these adjacent swaps sorts the original
coordinate flag by decreasing spectral value. Its
initial segments are precisely the spectral threshold
ideals.
\end{proof}

\begin{lemma}\label{fin:e2}
If every spectral threshold of \(B_n\) is a \(C\)-coordinate
ideal, no generator edge at a fixed spectral degree joins
distinct actual two-sided cells.
\end{lemma}

\begin{proof}
The threshold property identifies the spectral value of
each cell and is Geck's E1
\cite[Lemma~3.2 and Proposition~3.6]{GeckFinite}.
In the generic regular representation the threshold
spans exactly the simple blocks of the indicated degrees.
On \(P_{\mathrm{KZ}}\), order a standard filtration by
Schur valuation using Lemma~\ref{fin:strict}. The section
at each valuation is a direct sum of standards by the
Ext vanishing. Its KZ image is therefore a filtration
of \(H_R\) with each exact section a direct sum of KZ
standards. Twisting by \(\dagger\) converts the labels
to the positive convention. Both this filtration and
the original coordinate spectral filtration are
saturated, since their successive quotients are
\(R\)-free. Their generic spans agree, so the filtrations
coincide.

Inside an exact degree layer, filter by actual two-sided
cells in a linear extension of their preorder. The
generic constituents of distinct two-sided cells are
disjoint by \cite[Remark~3.3]{GeckFinite}.
Each initial segment is saturated and its generic
span consists of complete distinct simple matrix blocks.
In the direct sum of KZ standards just obtained, its
intersection is exactly the sum of the standard lattices
belonging to those labels. Hence every such initial
segment splits integrally at every root of unity.
The unique spectral projection onto it is Laurent,
bar fixed and bounded at infinity, by the same
semisimplicity and trace argument as in
Lemma~\ref{fin:e1}. It is therefore the coordinate
projection. Differences of successive projections give
the individual two-sided-cell projections, which commute
with both Hecke actions. This proves the claim.
\end{proof}

\begin{lemma}\label{fin:wall}
Suppose the off-wall spectral thresholds of rank \(n\) are
\(C\)-coordinate ideals. The same holds on each positive
integral ratio \(b/a\) in that rank.
\end{lemma}

\begin{proof}
Fix \(r=b/a\in\mathbb Z_{>0}\). Form the two-variable Hecke
algebra over \(\mathbb Z[v^{\pm1},t^{\pm1}]\) with
lexicographic exponent order, primary variable \(v\),
and weights \((a,0)\), \((ra,1)\). Specializing \(v=z^N\)
and \(t=z\) for sufficiently large integral \(N\)
preserves all required strict signs in the finite canonical
basis and the orders of the Schur degrees. For a fixed
primary spectral threshold the selected simple labels thus
form a spectral threshold at \((Na,Nra+1)\), which is
off the wall. The corresponding coordinate span lifts to
a two-variable coordinate ideal. Indeed one chooses \(N\)
so that the specialization is injective on each finite
exponent support of the relevant structure coefficients
and the matrix coefficients in integral generic Specht
models. Vanishing into excluded coordinates and vanishing
in excluded irreducibles lift. Its dimension is the sum
of the squares of dimensions of the selected labels, as
at the one-variable specialization, so the lifted ideal
has precisely their generic support.

At \(t=1\) the specialized basis changes to the wall
canonical basis by a constant integral unitriangular
matrix. Every lexicographically negative term has
nonpositive primary exponent, so the transition and its
inverse have coefficients in \(\mathbb Z[v^{-1}]\).
The transition is bar invariant and hence constant.
The primary Schur degrees are the wall degrees. In the
cancellation-free Schur product
\cite[Theorem~3.2]{ChlouverakiJacon}, use the Ariki--Koike
parameters \(q=v^{2a}\), \(Q_0=v^{2ra}t^2\), \(Q_1=-1\).
Each cross factor
with zero primary exponent is \(1+t^2\) or \(1+t^{-2}\),
which becomes \(2\), and the highest primary coefficient
of every other factor survives. Over \(\mathbb Q(v)\)
the wall Hecke algebra is split semisimple. Its generic
primitive idempotents are regular at \(t=1\), since the
finite Schur elements are units in that local ring and
the trace-dual basis is integral. The lifted coordinate
ideal is saturated, so it is the image of the sum of
the selected idempotents over that local ring: this
equality holds generically and both submodules are
saturated. It follows that its specialized constant
rational coordinate subspace is exactly the required
spectral ideal.

It remains to show that this subspace is coordinate
in the wall basis. The Schur maximum degree is constant
on Rouquier blocks of the two-colour integral-charge
cyclotomic algebra by \cite[Proposition~3.18]{BroueKim}.
Apply this to the Ariki--Koike generators \(v^bN_{s_0}\)
and \(v^aN_{s_i}\) for \(i>0\), with parameters
\(x,x^r,-1\), where \(x=v^{2a}\). The change from
normalized generators uses only Laurent units.
Substituting \(x=v^{2a}\)
sends each allowed denominator \(x^m-1\) to
\(v^{2am}-1\), so the aggregate block idempotent
specializes in the same integral localization.
Thus the spectral projector
belongs to the Hecke algebra over
\(\mathbb Z[v^{\pm1},(v^m-1)^{-1}:m\geq1]\).
This ring expands in integer Laurent series in
\(v^{-1}\), since every inverted denominator is monic
at infinity. The projector is orthogonal for the
positive original trace form, whose wall canonical
Gram matrix tends to the identity. Its range is the
constant subspace just obtained. Therefore its limit
is the Euclidean orthogonal projector onto that
subspace. Each diagonal entry of the limit is the
limit of the trace of \(C_wC_w^*\) multiplied by the
central idempotent. This trace is in the displayed
integral ring and lies between zero and
\(\tau(C_wC_w^*)\to1\). Its limit is an integer,
hence zero or one. An orthogonal projector with such
diagonal entries is coordinate, since the squared
norm of its image of a unit coordinate vector equals
the corresponding diagonal entry. The wall spectral
ideal is therefore a \(C\)-coordinate span.
\end{proof}

\subsection{Proper parabolic sources and the finite induction step}\label{fin:propagation}

We use ordinary bipartition labels \((\alpha,\beta)\),
where the first component corresponds to the positive short
eigenvalue. Tensoring with the full sign character sends this label
to \((\beta^{\mathsf t},\alpha^{\mathsf t})\), with \({}^{\mathsf t}\)
denoting partition transposition.

\begin{lemma}\label{fin:orientation}
Let \(n\geq1\). If \(A(E)\leq A(E\otimes\operatorname{sgn})\), there are a proper
standard parabolic subgroup and a generic irreducible \(F\) of that
subgroup such that \(E\) occurs in \(\operatorname{Ind}F\) and
\(A(F)=A(E)\). If \(b/a\) is nonintegral, \(F\) can be chosen so that
\(E\) has multiplicity one and every other constituent has strictly
greater spectral degree.
\end{lemma}

\begin{proof}
Write \(U=E\otimes\operatorname{sgn}\), with ordinary label
\((\alpha,\beta)\). The hypothesis is
\(a_{\mathrm{Sch}}(U)\leq a_{\mathrm{Sch}}(U\otimes\operatorname{sgn})\).
Set \(b/a=r+\delta\) with \(r\) a nonnegative
integer and \(0\leq\delta<1\). For \(N\) at least the lengths of
\(\alpha,\beta\), the charged symbol has upper entries
\(\alpha_i+N+r-i+\delta\) for \(1\leq i\leq N+r\), and lower entries
\(\beta_j+N-j\) for \(1\leq j\leq N\). Partitions are padded by
zeroes. Let \(Z\) be the multiset of these entries, \(Z_\varnothing\)
the corresponding multiset for two empty partitions, and
\(m=2N+r\). The statistic \(n(Z)\) is the sum of the pairwise
minima over unordered pairs of occurrences, since the \(i\)-th
entry in decreasing order is the minimum in exactly \(i-1\)
pairs with an earlier entry. The cancellation-free Schur formula gives
\[
 a_{\mathrm{Sch}}(U)=a\bigl(n(Z)-n(Z_\varnothing)\bigr);
\]
see \cite[Theorem~3.2 and \S4.3]{ChlouverakiJacon}. The same formula,
applied to the minimum and maximum degrees of the Schur element,
gives
\[
 \frac{a_{\mathrm{Sch}}(U)-a_{\mathrm{Sch}}(U\otimes\operatorname{sgn})}{a}
 =
 \sum_{z\in Z} z(m-1+\delta-z)
 -
 \frac{m(m-1)(m-2+3\delta)}{6}.                         \tag{*}
\]
For this identity the degree-plus-valuation of the Schur product,
divided by \(2\), is
\(b(|\alpha|-|\beta|)
 +2a(n(\alpha^{\mathsf t})-n(\alpha)+n(\beta^{\mathsf t})-n(\beta))\).
For the cross factors one uses
\[
 \begin{aligned}
 &\sum_{(i,j)\in\alpha}(\alpha_i-i+\beta_j^{\mathsf t}-j+1)\\
 &\quad+\sum_{(i,j)\in\beta}(\beta_i-i+\alpha_j^{\mathsf t}-j+1)\\
 &=n(\alpha^{\mathsf t})+n(\beta^{\mathsf t})-n(\alpha)-n(\beta)
   +2\sum_j\alpha_j^{\mathsf t}\beta_j^{\mathsf t}.
 \end{aligned}
\]
The cross term cancels against the contribution of the sorted union
of the two partitions in the Schur monomial. In the symbol sum on
the right of \((*)\), adjoining a box \((i,j)\) changes the sum by
\(-2(j-i)-(r+\delta)\) in the upper row and
\(-2(j-i)+(r+\delta)\) in the lower row. The box sums
\(\sum_{(i,j)\in\alpha}(j-i)=n(\alpha^{\mathsf t})-n(\alpha)\) and the
corresponding sum for \(\beta\) give the negative of the
degree-plus-valuation divided by \(2a\). The empty-symbol entries
are \(\delta,\ldots,N+r-1+\delta\) and \(0,\ldots,N-1\).
Summing the quadratic over these two lists gives the subtracted
constant in \((*)\).

The ordinary Pieri rule for \(B_{n-k}\times\mathfrak S_k\)
with sign on \(\mathfrak S_k\) raises \(k\) selected entries of the
source symbol by one, with the condition that each row is a
strictly increasing admissible beta set. This is the two-colour
Pieri rule \cite[Lemma~7.6]{GeckIancuFamilies}.
Raising the \(k\) largest entries increases \(n(Z)\) by
\(\binom{k}{2}\), the sign degree on \(\mathfrak S_k\) divided by
\(a\). For any selection the increase is at least this much,
because a pair of raised entries contributes one and a mixed
pair contributes a nonnegative amount. When all entries are
distinct, equality occurs only for the \(k\) largest: if a raised
entry is below an unraised entry, the mixed pair contributes
strictly positively. The Pieri multiplicities are one, since each
resulting bipartition specifies the vertical strips in both rows.
We will find the source by lowering a nonempty top set of target
entries. Its rank is \(n-k\), so \(B_{n-k}\times\mathfrak S_k\)
is proper, with the trivial-group convention for \(B_0\).

Remove initial pairs \((\delta,0)\) from the two rows and subtract
one from the remaining entries for each removal. These operations
amount to reducing \(N\) without changing the bipartition. If the
minimum of the normalized symbol is at least one, lower all entries
by one. If a successive gap is greater than one, lower all entries
above it by one. Both operations give admissible rows and the
required top set. For integral ratios, the remaining case has
consecutive levels \(0,\ldots,t\), for some \(t\geq0\), with zero
single. If every level is single, both rows occur at positive
rank. Choose adjacent levels in different rows and lower the
suffix above their cut. The only new tie is across rows, so this
again gives an admissible source.

If there are \(k>0\) double levels in the integral case, let \(D\)
be their set, a subset of \(\{1,\ldots,t\}\). Substitution in \((*)\)
gives
\[
 \sum_{i\in D}i(t+k-i)-\sum_{j=0}^{k-1}j(t+k-j)\ \geq\ kt>0.
\]
Indeed the \(k\) smallest values of \(i(t+k-i)\) on
\(\{1,\ldots,t\}\) occur at \(1,\ldots,k\): the expression is
increasing up to \(k\) and is at least \(kt\) from \(k\) to \(t\),
by concavity and the endpoint values. Thus this case cannot
satisfy the inequality in the lemma.

For \(0<\delta<1\), suppose the minimum is less than one and all
successive gaps are at most one. In \((*)\) the difference is affine
as a function of \(\delta\) while the integer indices in the rows
are held fixed. At \(\delta=0\) the integer levels are consecutive
and zero is single. A missing level would give a gap at least
\(2-\delta>1\). Hence the difference at zero is nonnegative, and
is positive if there is a double level. At \(\delta=1\), shift
the upper indices up by one and adjoin an upper zero to obtain
the symbol at ratio \(r+1\). The expression in \((*)\) at
\(\delta=1\) is exactly the expression for this enlarged symbol
at integral ratio. Its levels are consecutive, since a missing
level would give a gap at least \(1+\delta\) in the original
symbol. If zero is double, normalize it once: the original
lower zero must have been followed by a lower one, since the
upper \(\delta\) was absent. The new zero is therefore single.
The difference at one is again nonnegative. If the difference
at zero vanishes, each original index occurs once. The sequence
of rows, from the smallest index upwards, is then an upper
prefix followed by a lower suffix, since a lower-to-upper
transition would give a gap \(1+\delta\). Positive rank forces
both rows to occur. The upper-to-lower transition becomes a
positive double level at the endpoint one, making that endpoint
strictly positive. Affine interpolation now makes the difference
strictly positive throughout the remaining nonintegral case.
This excludes it under the hypothesis of the lemma. At each
cut used in the construction the gap is at least one, so
lowering by one leaves the selected entries a top set in the
source. This gives the asserted equality. Off the walls all
source entries are distinct, giving the strict-minimum and
multiplicity claims. Twisting back proves the statement for
\(A(E)\).
\end{proof}

\begin{lemma}\label{fin:unit}
Let a finite split rational algebra have an integral basis
\(t_w\), an involution permuting it, and a positive symmetric trace
for which \(\langle x,y\rangle=\tau(xy^*)\) makes this basis
orthonormal. Suppose that the algebra over \(\mathbb Z\) contains
its unit, that its irreducible matrix representations can be
chosen rational with positive adjoint forms, and that the trace is
a positive linear combination of their matrix traces. The
nonzero coefficients of the unit in the given basis are signs,
and the corresponding signed basis elements are orthogonal
self-adjoint idempotents. Their left and right multiplications
are coordinate projections.
\end{lemma}

\begin{proof}
For an integral basis element \(t_w\), its matrix in a rational
simple block has integral characteristic polynomial. Its
eigenvalues satisfy the monic integer characteristic polynomial
of left multiplication on the integral algebra. Hence they are
algebraic integers and the block characteristic coefficients,
being rational, are integers. For any such matrix \(M\), computed
with its positive adjoint form, Schur triangularization gives
\(\operatorname{tr}(MM^*)\geq\sum_\lambda|\lambda|^2\), summing
over its eigenvalues with multiplicity. For the roots of a
nonzero irreducible factor of degree \(k\) of its characteristic
polynomial, the product has absolute value at least one.
Their squared moduli therefore sum to at least \(k\), and
Cauchy--Schwarz bounds the modulus of their sum by this sum of
squared moduli. Adding the factors gives
\(\operatorname{tr}(MM^*)\geq|\operatorname{tr}M|\).
Equality forces normality and equality in the root inequalities.
Each nonzero factor then has identical roots of modulus one,
hence its roots are \(1\) or \(-1\) by rationality and
irreducibility. The triangle inequality forces a common sign.

The coefficient of \(t_w\) in the unit is \(\tau(t_w)\), since
\(\tau(t_w^*)=\tau(t_w)\). The weighted trace inequalities give
\[
 1=\tau(t_wt_w^*)\geq|\tau(t_w)|.
\]
An integral nonzero coefficient is therefore a sign, and its
signed basis element is a self-adjoint projection in all blocks.
These projections sum to the identity. For a vector in the range
of one projection, the sum of its squared projection norms is its
squared norm, so all other projections annihilate it.
Multiplication by each signed basis projection is an integral
orthogonal projection in the regular orthonormal basis. Its
diagonal entries lie in \(\{0,1\}\), and each equals the sum of
squares of the entries in its row. This forces all off-diagonal
entries to vanish, on either side.
\end{proof}

\begin{proposition}\label{fin:close}
For finite \(B_n\), suppose the spectral thresholds are
\(C\)-coordinate ideals as in Lemma~\ref{fin:e1}, and no generator
edge at a fixed spectral degree joins different actual two-sided
cells, as in Lemma~\ref{fin:e2}. If the proper standard parabolic
subgroups satisfy \textup{P1--P15}, then so does \(B_n\).
\end{proposition}

\begin{proof}
The threshold assertion is Geck's E1. By
\cite[Proposition~3.6, Lemma~3.7 and Corollary~3.8]{GeckFinite},
it gives P1, P4, P7 and P8, identifies the spectral label with
\(a\), and identifies the leading algebra with the
\(\gamma\)-product. The leading trace \(\tau_J\) takes the value \(n_d\) on
a distinguished element \(d\) and zero elsewhere. The leading
matrix construction \cite[Propositions~2.3 and~3.4--3.6]{GeckLeading}
gives split rational blocks with positive adjoint forms and
positive trace weights. The unit is integral, since its coordinates
are the values of that trace. Apply Lemma~\ref{fin:unit}. The unit
is a sum of signed basis projections \(n_dt_d\) indexed by
distinguished elements. Self-adjointness gives \(d=d^{-1}\).
The coefficient of \(t_d\) in \(t_xt_y\) is
\[
 \gamma_{x,y,d}
 =\tau_J(t_xt_yt_d)
 =n_d\,\delta_{x,y^{-1}}\,
       \mathbf 1_{\{t_y n_dt_d=t_y\}},
\]
where the indicator is one when its condition holds and zero
otherwise. The unique right unit of \(t_y\) gives P2, P3 and P5.
Thus P1--P8 hold. Lusztig's parabolic argument
\cite[\S14.12]{Lusztig} gives P12 from P3, P4 and P8 for the ambient
and source groups.

Fix an exact \(a\)-layer of value \(A\). In its generic
Hecke algebra, the simple blocks have \(A(E)=A\). If a proper
parabolic two-sided cell has value \(A\), its lower boundary has
larger intrinsic \(a\) by P4 and P11 in that subgroup.
By P12 the source has ambient degree \(A\) and its boundary
has ambient degree greater than \(A\). In the ambient quotient
by degrees strictly greater than \(A\), the source cell quotient
therefore embeds on its original coordinates.
The ambient threshold ideal of degrees at least \(A\) therefore
contains every \(hC_pk\) from the source. Its image in the
quotient is the exact \(A\)-layer. The defining bound for the
\(a\)-function gives degree at most \(A\) at all surviving output
coordinates. Apply Lemma~\ref{lem:double-induction} to the quotient
and source. The constant comparison image is
stable under both actions, which commute on it with independent
parameters.

We verify the generic block support of the comparison image and
of the leading ideal generated by the source. The generic image
is the two-sided ideal generated by the source cell quotient:
the two canonical comparison matrices are invertible and
multiplication in the middle source is identified with the
original source action. Thus the generic blocks in the image
are exactly those irreducibles whose restrictions contain a
constituent of that source cell. The leading ideal has the same
block support. To see this, complete at \(v^{-1}=0\) and scale
the source and ambient products by \(v^{-A}\). The resulting
finite free algebras reduce to their leading algebras. A lift of
a unit of the special fibre has invertible left and right
multiplication matrices over the complete ring. If \(u\) is
this lift, solve \(ue=u\) and \(e'u=u\). Associativity and
invertibility imply \(e\) is a left unit and \(e'\) a right
unit, so they agree. On the ambient layer the map in each block
is \(h\mapsto v^{-A}\rho_E(h)\), which is multiplicative for the
scaled product. It is integral by balancedness, and its reduction
is the leading representation. The direct sum of the reduced maps
is an isomorphism by the leading matrix construction, so the direct
sum over the complete ring is an isomorphism as well. The lifted
source unit is therefore an idempotent matrix in each such block,
and its generic and special ranks agree. Its generic rank is
positive exactly when that block sees the source quotient, and
its special rank is positive exactly when the corresponding
leading block sees the source leading unit. Hence the block
supports, and therefore dimensions, agree. The constant image
contains the ordinary leading ideal by stability and inclusion
of the source basis. Equality of dimensions identifies them.

For each actual two-sided cell, the spectral degrees of all
constituents have one common value \(A\). The longest-element
dual cell has constituents obtained by the sign twist, with
common value \(A'\). Suppose \(A\leq A'\).
Lemma~\ref{fin:orientation} gives, for each constituent, a
proper source constituent of the same spectral degree. The
source support just proved puts every corresponding leading
block in a constant image. These images give commuting
independent actions on the whole cell quotient.

For the other inequality use the dual cell. Here are the
duality conventions for the transfer. Identify the coefficient
functional \(D_w(C_x)=\delta_{w,x}\) with a trace-dual element of
the finite Hecke algebra. For the longest element \(w_0\),
\cite[Proposition~11.5]{Lusztig} gives
\[
 (D_wN_{w_0}^{-1})^\dagger
   =(-1)^{\ell(w^{-1}w_0)}C_{w^{-1}w_0}.
\]
The map \(D\mapsto(DN_{w_0}^{-1})^\dagger\) sends \(hDk\) to
\(h^\dagger(DN_{w_0}^{-1})^\dagger k^\dagger\), since \(w_0\)
is central in type \(B\). It gives a signed identification of the
dual cell quotient with the longest-element dual cell quotient,
by the order reversal in \cite[Corollary~11.7]{Lusztig}.
Dualizing interchanges the transpose of a left action with the
right action, and
\(C_s^\dagger=(v^{L(s)}+v^{-L(s)})1-C_s\).
The scalar terms disappear from commutators, so the independent
generator commutators vanish on one cell quotient exactly when
they vanish on its dual. This proves the cell-quotient assertion
in both orientations.

Taking the coefficient of \(u^A\) in the right action at an
independent parameter \(u\) shows that the full left action in
a cell quotient commutes with every right multiplication in its
leading algebra. In particular it preserves the coordinate
projections onto right-unit blocks. P3 and P8 place a basis index
in the same left cell as its right unit, and any left edge inside
that two-sided cell preserves the right unit. This proves P13 and
also proves that a left preorder relation inside a single
two-sided cell is a left cell equivalence. P6 and P13 give P14
by \cite[\S14.14]{Lusztig}. The assumed separation of two-sided
cells at equal degree, combined with the left equivalence just
proved and its inverse, gives P9 and P10. P4 and reversal of
each edge of an equal-degree path give P11. Finally the exact
\(a\)-layer is the direct sum of its cell quotients,
because an equal-degree edge cannot join different cells.
The commuting independent actions on these quotients give P15
on the entire layer.
\end{proof}

\subsection{Induction on the rank}

\begin{proof}[Proof of Theorem~\ref{thm:finite-b}]
In rank zero the algebra is \(\mathcal A\). In rank one the
cell lattices and the KZ standards are the two one-dimensional
modules, with labels exchanged by \(\dagger\). In rank two the
finite dihedral calculation gives \textup{P1--P15}
\cite[Proposition~5.1]{GeckFinite}. For the off-wall rank-two cell
classification, in addition to the singleton cells
\(\{1\},\{w_0\},\{s\},\{w_0s\}\), where \(s\) is the lighter of
the two simple reflections and \(w_0\) is the longest element, the left
cells are the two sets
\(\{t,st\}\) and \(\{ts,sts\}\), where \(t\) is the heavier reflection.
This follows from the generator multiplication formula in the
dihedral calculation. Each two-element set affords the unique
two-dimensional representation. Rank-\(r\) domino insertion on the
eight signed permutations gives these recording fibres: if
\(b<a\) their two-element sets are
\(\{(-2,1),(-2,-1)\}\) and \(\{(2,1),(2,-1)\}\).
If \(a<b\) they are \(\{(-1,2),(-2,1)\}\) and
\(\{(2,-1),(1,-2)\}\).
The singleton characters are determined by their left descent
sets, since \(N_s\) acts by \(v^{L(s)}\) for a descent \(s\) and
by \(-v^{-L(s)}\) otherwise. Inversion gives the right cells.
The based isomorphisms and the local
recognition in rank two follow from the proper rank-one sources as in
Lemmas~\ref{fin:based} and~\ref{fin:recognition}.
For higher ranks, assume all three assertions in smaller ranks.
Lemma~\ref{fin:domino} first identifies the off-wall actual cells
and Lemma~\ref{fin:based} gives their based isomorphisms. The third
assertion follows from Lemma~\ref{fin:recognition}.
Lemma~\ref{fin:e1} gives the spectral threshold ideals and
Lemma~\ref{fin:e2} separates the two-sided cells in each exact layer.
Proposition~\ref{fin:close} now gives \textup{P1--P15} off the walls.
By P4, P9 and P10, a two-sided path between elements of one two-sided
cell stays at a common value of \(a\), and each edge preserves
the shape. Conversely the recording and insertion fibres of a fixed
shape connect all its pairs of tableaux. This proves the two-sided
claim in the second induction assertion.

For an integral ratio \(b/a\), use the off-wall result just proved in
the same rank in Lemma~\ref{fin:wall}. This supplies the spectral
threshold ideals on the wall. Lemma~\ref{fin:e2} and
Proposition~\ref{fin:close} complete \textup{P1--P15} there, using
the wall statements in proper ranks. This proves the induction
for all positive weights.
\end{proof}

Every proper standard parabolic of either affine group in the paper
is a product of finite groups of type \(B\) and equal-parameter
finite Weyl groups. The latter include the finite factors of type
\(D\) at the affine \(B\) fork. The following observation gives the
finite results for all those products.

\begin{lemma}\label{fin:products}
A finite direct product of weighted Coxeter systems satisfying
\textup{P1--P15} also satisfies \textup{P1--P15}.
\end{lemma}

\begin{proof}
The canonical basis is the tensor product basis, by bar invariance
and triangularity. Its structure coefficients are products and its
\(a\)- and \(\Delta\)-values are sums of the factor values.
The \(a\)-formula follows by independently choosing a
maximizing product in each factor. P1 therefore identifies
distinguished tuples with tuples of distinguished elements, and the
signs and leading coefficients are products. Left, right and
two-sided preorders are product preorders, since a generator acts in
one tensor factor. This proves P1--P8 and P12--P14 componentwise.
For P9--P11 use P4 to see that equal sums along a preorder relation
give equality of every factor value. On an exact
\(a\)-layer a projected generator changes at most one factor
and preserves its value. The layer thus splits by the tuple of factor
values. On each summand the independent left and right actions
commute by the factor P15 when they act in the same position, and by
tensor factorization otherwise.
\end{proof}

\begin{lemma}\label{lem:finite-spectral}
Let \(W_I\) be a finite standard parabolic subgroup of either affine
group. For every irreducible \(E\) choose a finite balanced model
\(\rho_E\) for the convention at infinity, and put
\[
 b_E(w)=\lim_{v\to+\infty}v^{-A(E)}\rho_E(N_w)
 \qquad(w\in W_I).
\]
The limit is the same with \(C_w\) in place of \(N_w\), and
\(b_E(w)\ne0\) implies \(a_I(w)=A(E)\). For each \(d\) the
span of the \(C_w\) with \(a_I(w)\geq d\), over the fraction
field, is the sum of the generic simple matrix blocks with
\(A(E)\geq d\). On the exact \(d\)-layer the matrices \(b_E(w)\)
realize the finite asymptotic algebra, with its unit acting as the
identity on each block with \(A(E)=d\).
If \(W_J\subseteq W_I\) and \(F\) is a constituent of the restriction
of \(E\) to the smaller Hecke algebra, then \(A(F)\leq A(E)\).
\end{lemma}

\begin{proof}
Use the finite balanced models of
\cite[Proposition~2.3]{GeckLeading}, with the semilinear sign change
described above. The lower coefficients of \(C_w\) have strictly
negative degree, so the two matrix limits agree. From
\cite[Lemma~3.2 and Remark~4.2]{GeckFinite}, P1--P15 imply that the
constituents of a left cell have spectral degree equal to its
\(a_I\)-value, and that \(b_E(w)\ne0\) implies
\(a_I(w)=A(E)\).
P4 makes each threshold span a two-sided ideal. Its left-cell
filtration, and that of its quotient, therefore identify its generic
blocks. The identification of the leading matrix algebra with the
\(\gamma\)-product is \cite[Proposition~3.6]{GeckFinite}.
The unit is sent to the identity by the block realizations of
\cite[Propositions~3.4--3.6]{GeckLeading}.

For the restriction statement let \(m_{F,E'}\) be the multiplicity of
\(F\) in the restriction of \(E'\). The standard traces of the
two parabolic algebras satisfy \(\tau_I|_{H_J}=\tau_J\), so
\[
 s_F(v)^{-1}=\sum_{E'} m_{F,E'}s_{E'}(v)^{-1}.
\]
At a large positive real \(v\), the central primitive idempotents
are self-adjoint for the positive standard trace form. Indeed the
adjoint of left multiplication by such an idempotent is left
multiplication by its conjugate under \(*\), and positivity forbids
two different central idempotents from being adjoints.
The trace identity at each idempotent gives \(s_{E'}(v)>0\).
Thus the terms of highest degree on the right have positive
leading coefficients, and
\(A(F)=\min_{m_{F,E'}>0}A(E')\).
\end{proof}

\section{The affine spectral filtration}\label{sec:spectral}

Write \(e_i\) for the \(i\)th standard coordinate vector in \(\mathbb R^n\) and \(W_0\) for the finite group of signed permutations of these coordinates. For the affine Coxeter systems here the translation lattice \(X\) is \(\mathbb Z^n\) in type \(\widetilde C_n\), with finite root system \(B_n\) in the Bernstein presentation, and is \(\{x\in\mathbb Z^n:\sum_i x_i\in 2\mathbb Z\}\) in type \(\widetilde B_n\), with finite root system \(C_n\) in that presentation. In both cases \(W=X\rtimes W_0\). The Bernstein lattice elements \(\theta_x\) for \(x\in X\) generate a Laurent group algebra, with \(\theta_x\theta_y=\theta_{x+y}\). The \(W_0\)-invariants are central. The group ring in these elements and the finite Hecke algebra give the integral Bernstein presentation \cite[Theorem~2.1 and \S2.0.4]{DelormeOpdam}.

\subsection{Tempered families and their exponents}

Specialize \(v\) to a real number greater than one. We use the Plancherel decomposition of the trace \cite[Theorem~4.43 and Corollary~4.45]{Opdam}. Its data are parabolically induced representations \(\pi_{\alpha,v,z}\) indexed by finitely many association classes \(\alpha\), with \(z\) in a compact torus \(T_{\alpha,u}\). More precisely, choose one finite Levi and one of its discrete-series representations for each class and vary its twist by unitary unramified characters. The torus is the compact part of a complex algebraic torus \(T_\alpha\). The finite group \(G_\alpha\) of association maps of this family acts by affine monomial automorphisms of \(T_\alpha\), using conjugation by normalized intertwiners on its compact-model matrices. The Plancherel measure on the chosen torus includes the reciprocal finite-group factors. Write \(d\mu_{\alpha,v}\) for that measure and \({\rm Tr}\) for the unnormalized matrix trace. Thus
\[
 \tau(h)=\sum_\alpha\int_{T_{\alpha,u}}
              {\rm Tr}\bigl(\pi_{\alpha,v,z}(h)\bigr)\,d\mu_{\alpha,v}(z).
\]
The associated Fourier isometry on the Hilbert completion in the standard basis has image the square-integrable equivariant matrix sections. At each unitary point the commutant of the intertwiner action of its stabilizer is the algebra of blocks corresponding to the irreducible tempered constituents \cite[Theorem~5.5]{DelormeOpdam}.

The central character on a family is the \(W_0\)-orbit of a character of \(X\) with values \(\zeta(x)v^{2\langle x,R\rangle}\), where \(\zeta\) is unitary, \(X^\vee=\operatorname{Hom}(X,\mathbb Z)\), \(R\in X^\vee\otimes_{\mathbb Z}\mathbb Q\), and \(\langle x,R\rangle=R(x)\). The coordinates \(R_i\) are those of \(R\) in the dual of the standard coordinate basis of \(X\otimes_{\mathbb Z}\mathbb R\). Its real exponent \(R\) is constant on the torus up to \(W_0\). On a fixed integral parameter ray there are finitely many such orbits. Indeed the discrete-series residual equations are root-character equations with signed monomial right sides and the semisimple Levi residual points are isolated. Choosing a linearly independent set of equations expresses their coordinates as roots of unity times fixed rational powers of \(v\). Unramified twists only change the unitary part. We take \(v\) sufficiently large in what follows.

For a real number \(r\geq0\) put \(K_r(t)=\max(0,r-|t|)\). The Plancherel exponent of a family is the following \(W_0\)-invariant function of its real exponent:
\begin{equation}\label{eq:root-degree}
 A_R=\sum_{i<j}\bigl(K_a(R_i-R_j)+K_a(R_i+R_j)\bigr)
       +\sum_i\bigl(K_{(b+c)/2}(R_i)+K_{|b-c|/2}(R_i)\bigr).
\end{equation}
In the \(\widetilde B_n\) case put \(c=0\) in this expression. Specifically, with Haar probability measure \(dz\) on the compact torus,
\begin{equation}\label{eq:measure-limit}
 d\mu_{\alpha,v}(z)=v^{-2A_R}m_{\alpha,v}(z)\,dz,\qquad
 m_{\alpha,v}\longrightarrow m_{\alpha,0}
\end{equation}
uniformly, where \(m_{\alpha,0}\) is Laurent polynomial, nonnegative on the compact torus, and positive on a nonempty open set.

For the degree calculation use the product of reciprocal \(c\)-functions with the inverse finite longest-element parameter as prefactor, as in \cite[(3.57)]{Opdam}. The prime product at a residual torus omits identically zero numerator and denominator factors \cite[Theorem~3.25]{Opdam}. Inverting the monomial inside any such factor to change conventions has no effect on the degree of the prime product, since that monomial is identically one on the residual torus. The labels in \cite[Convention~2.1]{Opdam} allow exponent zero. A factor \(1-\epsilon v^j z^\nu\) with \(|\epsilon|=1\), a torus character \(z^\nu\), and \(j\ne0\) has degree \(\max(j,0)\). The same degree rule applies generically on the torus for \(j=0\), and deleted factors have exponent zero. For a root \(e_i\pm e_j\) let \(t=R_i\pm R_j\). The numerator for the root and its negative contributes \(2|t|\). The denominator contributes \(2\max(|t|-a,0)\), and the prefactor contributes \(-2a\). This gives \(-2K_a(t)\). For an endpoint root in the \(\widetilde C_n\) datum the numerator contributes \(4|R_i|\). The denominator contains the two pairs with parameter exponents \(-(b+c)\) and \(-(b-c)\), respectively. If \(b\geq c\) their degree is \(2\max(|R_i|-(b+c)/2,0)+2\max(|R_i|-(b-c)/2,0)\). If \(b<c\), replace \(b-c\) by \(c-b\) and add \(2(c-b)\) to that degree. Combining with the prefactor \(-2b\) gives the endpoint term in \(-2A_R\). In the reduced \(\widetilde B_n\) datum the endpoint root \(2e_i\) gives \(-2K_b(2R_i)\), which is \(-4K_{b/2}(R_i)\). These computations include the formal-degree factors of the inducing discrete series, using the same prime product on the Levi roots. The residual-degree constants are positive and independent of both \(v\) on the fixed ray and the torus variable \cite[Corollary~3.32 and Theorem~5.6]{Opdam}. Each nonstationary factor, after its leading monomial is removed, has uniform limit \(1\) in absolute square. Stationary binomial denominators cancel on the unitary torus, by real analyticity of the exact density. Each irreducible component of a stationary binomial divisor has a Zariski-dense unitary locus, so cancellation is algebraic. This proves \eqref{eq:measure-limit}.

\subsection{Leading compact matrices}

The compact induction model is the tensor product of the inducing space and the span of the finite minimal coset representatives, with positive form the tensor product of the inducing form and the standard orthonormal coset form \cite[Proposition~4.19]{Opdam}. In particular its Gram matrix is independent of \(z\). For each fixed algebra element with Laurent coefficients, its compact matrix is Laurent polynomial in \(z\), with finite support independent of \(v\). This follows by expressing multiplication in the right \(H^P\)-coset basis for the finite Levi with full Bernstein lattice. The quotient and twist to its semisimple inducing algebra send a Bernstein element to the product of its projected Bernstein element and a torus character \cite[Proposition~4.16]{Opdam}.

The coefficients of the inducing matrices can be taken algebraic over \(\mathbb C(v)\). For completeness, the algebra at a prescribed algebraic residual central character is finite dimensional over the function field since the affine algebra is finite over its Bernstein center. Over a finite extension of the function field its semisimple quotient is a direct sum of split matrix algebras. After localizing the finite algebra on the parameter curve, its radical and its split quotient specialize as such: the former is nilpotent and the latter a sum of matrix algebras. Thus for all sufficiently large \(v\) each branch of simple modules is given by an algebraic matrix representation. The strict weight inequalities for a discrete series distinguish its branches and are constant on the ray. The invariant Hermitian form on a unitary simple branch can also be chosen algebraic on the real ray, by solving the linear equations for the adjoint relations and choosing the eventual positive sign. Applying Hermitian elimination and rescaling the positive diagonal pivots gives a torus-independent algebraic basis change with orthonormal form. The matrices have convergent Puiseux expansions at infinity. These arguments can be carried out after choosing a single finite extension for the finitely many branches and taking its real positive determinations where needed.

Write
\[
 c_{\alpha,w}(z)=\lim_{v\longrightarrow\infty}v^{-A_R}\pi_{\alpha,v,z}(N_w).
\]
To justify this limit, an entry of degree \(d\) in its Puiseux expansion is bounded from below in absolute value by a positive constant times \(v^d\) on a compact patch with nonempty interior where its leading coefficient is nonzero and \(m_{\alpha,0}\) is positive. The Plancherel squared norm of \(N_w\) is \(1\), so \eqref{eq:measure-limit} forces \(d\leq A_R\). The limit is uniform since the torus support is finite. It is unchanged for \(C_w\), by its finite strictly negative triangular transition from \(N_w\).

The finite torus twisting groups depend only on the root datum. To test association of two branches, use the twisting and Weyl isomorphisms of the Levi algebras \cite[\S3.2]{DelormeOpdam} and solve the equations for an intertwiner on a finite generating set. The coefficient matrix of this linear system is algebraic in \(v\), so its rank is constant for all sufficiently large \(v\). For two simple branches a nonzero solution is an isomorphism. Thus the families and their finite association groups can be fixed on that interval. A nonzero algebraic solution can be chosen by elimination, and in the orthonormal Levi models its adjoint times itself is a positive scalar by Schur's lemma. Dividing by the positive square root of this scalar gives a unitary identification. These identifications are independent of the induction variable.

The normalized intertwiners and their inverses have uniform limits \(U_g(z)\) in the orthonormal compact model, including at stabilizer points. Indeed the formula \cite[Theorem~4.33, (4.74)]{Opdam} uses the inverse of a product of Bernstein factors on the indicated Levi subspace. Its torus denominators are products of binomials \(1-\epsilon v^j z^\nu\) on that subspace. Nilpotent parts can increase powers of these denominators, since the inverse on a generalized weight is a finite geometric expression. Each stationary divisor has a Zariski-dense unitary locus. Unitarity at every sufficiently large \(v\) therefore cancels the corresponding pole at each such \(v\). This cancellation holds over the parameter field as well: division by a power of a fixed primitive binomial leaves a remainder with algebraic coefficients in \(v\), which vanish identically if they vanish at all sufficiently large \(v\). The remaining denominators, with their leading monomials removed, have uniform nonzero limits. Boundedness removes the positive powers of \(v\) in the resulting expansion. The same argument for the inverse shows that \(U_g\) is an invertible Laurent matrix. These limiting operators are projective intertwiners, so conjugation gives an ordinary group action. Its invariant polynomial sections form
\[
 \mathcal B_\alpha=\bigl(\operatorname{Mat}_{d_\alpha}(\mathbb C[T_\alpha])\bigr)^{G_\alpha},
\]
where \(d_\alpha\) is the compact model dimension and \(\mathbb C[T_\alpha]\) its Laurent coordinate ring.

\subsection{The polynomial Fourier image}\label{sec:polynomial-image}

The Plancherel identity for fixed pairs of standard basis vectors, after taking the uniform limits above, gives an isometry
\begin{equation}\label{eq:f0}
 F_0:\ell^2(W)\longrightarrow
 \bigoplus_\alpha L^2(T_{\alpha,u},m_{\alpha,0}dz;\operatorname{Mat}_{d_\alpha})^{G_\alpha},
 \qquad N_w\longmapsto (c_{\alpha,w})_\alpha .
\end{equation}
Here \(\ell^2(W)\) is the Hilbert space with orthonormal basis \((N_w)_{w\in W}\), and a matrix \(M\) in a fiber has squared norm \({\rm Tr}(MM^*)\). We prove that \(F_0\) identifies the finite-support complex vector space on \(W\) with \(\bigoplus_\alpha\mathcal B_\alpha\).

Write an element of \(W\) as \(u t_x u'\), where \(u,u'\in W_0\), \(x\in X\) is dominant, and \(t_x\) is translation by \(x\). Opdam's formula \cite[(2.25)]{Opdam} expresses \(N_{u t_x u'}\) as a finite sum of fixed finite factors on both sides of \(\theta_x\), with coefficients constant as \(x\) varies in the relative interior of one face of the dominant cone. Subdivide the faces into relative interiors of rational simplicial cones. Choose lattice generators on the rays of each cone. These generate a finite-index sublattice of the lattice in its span. Subtracting integral multiples of the ray generators leaves finitely many lattice offsets in a bounded parallelepiped. For a relative interior, choose the fractional coefficients of the offsets in \((0,1]\), so that the remaining integral coefficients are nonnegative. In the resulting parametrization the coordinates \(m_i\) are nonnegative integers, \(x\) is a fixed offset plus the sum of \(m_i\) times fixed generators, and each entry is a finite sum of terms of the form
\begin{equation}\label{eq:affine-exponential}
 R_j(v,z)P_j(m)\epsilon_j(m)v^{\kappa_j(m)}z^{\nu_j(m)}.
\end{equation}
In this formula \(P_j\) is polynomial, \(\epsilon_j\) is a unitary lattice character, \(\kappa_j\) is a real linear form nonpositive on the cone, and \(\nu_j\) is a linear map to the torus character lattice. The finite factors and the offsets are absorbed into \(R_j\). To obtain the formula, use the simultaneous generalized translation weights. On one generalized weight space the unipotent parts of the commuting translations have commuting nilpotent logarithms. Their powers give a polynomial in \(m\) of bounded degree. The projection onto a generalized weight space is a product of univariate Hermite spectral projectors for the members of a lattice basis. Its denominators are powers of differences of distinct monomial eigenvalues. After taking Puiseux coefficients, all possible torus poles of \(R_j\) are therefore stationary unitary binomial divisors.

For each term the only point of the nonnegative real cone with \(\kappa_j(m)=0\) and \(\nu_j(m)=0\) is \(m=0\). In the induced model, the Bernstein relations give a triangular action of \(\theta_x\) on the finite coset basis ordered by Bruhat order. Indeed commuting \(\theta_x\) past a reduced word for a representative \(u\) gives the top term \(N_u\theta_{u^{-1}x}\), and each correction omits a simple factor and has lower Bruhat order. Replacing the lower terms by their minimal right coset representatives preserves the triangular order. Thus every joint weight comes from evaluating \(\theta_{u^{-1}x}\) on a Levi weight times the unramified character. Since \(u\) is minimal in its right coset, it sends positive Levi roots to positive roots, so \(u^{-1}x\) is Levi-dominant for dominant \(x\). Its projection to the unramified quotient is measured by \(\nu_j\). If that projection vanishes, the pullback lies in the Levi span, where the strict discrete-series Casselman inequality is negative on every nonzero dominant translation. The criterion applies first to lattice points \cite[Lemmas~2.20 and~2.22]{Opdam}. The equations \(\kappa_j=\nu_j=0\) and the cone are rational, so a nonzero real solution would give a nonzero rational solution and hence a lattice solution after scaling. Consequently, for \(\nu_j(m)\) in a fixed finite set, there are constants \(C,c>0\) with
\begin{equation}\label{eq:frequency-decay}
 \kappa_j(m)\leq C-c\sum_i m_i .
\end{equation}
Indeed a sequence with bounded frequencies, unbounded \(\sum_i m_i\), and \(\kappa_j(m)/\sum_i m_i\to0\) would yield a common zero on the compact simplex \(\sum_i m_i=1\). Choose \(c\) smaller than the resulting uniform lower bound for \(-\kappa_j(m)/\sum_i m_i\) at large \(\sum_i m_i\), and enlarge \(C\) for the bounded part.

First consider a polynomial matrix \(B(z)\) on one family. Let \(B_v(z)\) be its average under the exact conjugation action of \(G_\alpha\) and \(B_0(z)\) its limiting average. These are equivariant sections. Their convergence is uniform on the compact torus. Choose a scalar invariant Laurent polynomial \(f(v,z)\) of degree zero in \(v\), with nonzero limit \(f_0(z)\), clearing the torus denominators of all products used in the Fourier coefficients of \(B_v\). Concretely take the product of the finitely many denominators of \(B_v\), the exact density, and the \(R_j^*\), and their \(G_\alpha\)-translates, then divide by the leading power of \(v\). The \(R_j^*\) here are adjoints for real \(v\) and unitary \(z\), which extend rationally to the torus variables. An additional invariant Laurent factor does not affect the argument. The exact packet \(v^{A_R} f B_v\) on this family, zero on the other families, has inverse Fourier coefficients given by integrating its matrix pairings with \(\pi_{\alpha,v,z}(N_w)\) against \(d\mu_{\alpha,v}\). They are finite constant terms in \(z\). In \eqref{eq:affine-exponential} only a fixed finite set of \(\nu_j(m)\) can contribute. By \eqref{eq:frequency-decay} their degrees tend linearly to \(-\infty\) with \(\sum m_i\). Moreover all their coefficient functions in \(v\) come from a fixed finite list, up to polynomial factors in \(m\) and \(v^{\kappa_j(m)}\). Hence each coefficient is bounded by \(C'(1+\sum_i m_i)^k v^{D-c\sum_i m_i}\) for some constants \(C',D,k\) independent of \(m\) and sufficiently large \(v\). Once \(c\sum_i m_i>D\), the bound tends to zero and is dominated by its value at any fixed sufficiently large \(v\). The number of nonnegative integer tuples with fixed sum grows at most polynomially in that sum. The squared bounds are therefore summable. The fixed-coordinate limits, which exist by uniform convergence in the Plancherel pairing, give a finite vector \(x\), and dominated convergence gives convergence of the inverse vectors in \(\ell^2(W)\).

The norms of the exact packets tend to the norm of \(f_0B_0\) in \eqref{eq:f0}. Also the limiting coordinates are exactly the pairings of \(f_0B_0\) with \(F_0(N_w)\), by the fixed-vector limit. Since \(F_0\) is isometric, the equality of norms shows that \(f_0B_0=F_0(x)\). The same holds for \(g f_0B_0\) for any invariant Laurent polynomial \(g\). The continuous invariant functions \(\overline{f_0}/(|f_0|^2+\varepsilon)\) can be uniformly approximated on the compact torus by invariant Laurent polynomials, by trigonometric approximation followed by averaging. Multiplying by \(f_0 B_0\) and taking \(\varepsilon\downarrow0\) shows \(B_0\) is in the closed range of \(F_0\). Here the zero set of the nonzero Laurent polynomial \(f_0\) has Haar measure zero. Laurent matrices are dense, and averaging for the limiting unitary conjugation action is a bounded projection. Thus \(F_0\) is surjective on the Hilbert spaces.

We next check that the inverse image of a Laurent matrix in the invariant range has finite support. On each lattice parametrization, the top Puiseux degree of each \(R_j\) is fixed. If \(\kappa_j\) is strictly negative on a coordinate direction, choose a cutoff so that the top degree plus \(\kappa_j(m)\) is less than \(A_R\) once that coordinate is above the cutoff. The nonpositivity of \(\kappa_j\) on the other directions makes the cutoff independent of their values. Subdivide into finitely many strata where each coordinate is either fixed below the cutoff or free above it. After shifting the free coordinates, on a stratum with \(r\) free coordinates the leading matrix has the expression
\[
 c_m(z)=\sum_j Q_j(m,z)\chi_j(m,z),\qquad m\in\mathbb N^r.
\]
Here \(\chi_j\) are distinct unitary lattice characters with torus frequencies \(\nu_j(m)\), and the \(Q_j\) are polynomials in \(m\) with rational torus coefficients. Terms with identical characters have been combined. For every surviving term \(\kappa_j\) vanishes in the free directions, so \(\|\nu_j(m)\|\geq c_j\sum_i m_i\) for some \(c_j>0\). Distinct characters have distinct phase vectors for almost all \(z\). If the maximum degree in \(m\) of the \(Q_j\) is \(d\), the average of \(\|c_m(z)\|^2\) over \(0\leq m_i<M\), divided by \(M^{2d}\), tends pointwise almost everywhere to
\[
 \sum_j\int_{[0,1]^r}\|Q_{j,d}(x,z)\|^2\,dx .
\]
The diagonal terms are Riemann sums. For a fixed phase \(\omega\ne1\), the partial sums of \(\omega^\ell\) are bounded, so summation by parts gives \(\sum_{\ell=0}^{M-1}\ell^h\omega^\ell=O_\omega(M^h)\) for every integer \(h\geq0\). Applying this in a coordinate with distinct phases makes each off-diagonal term \(O(M^{-1})\) after normalization. Since each \(c_m\) has squared \(L^2\)-norm at most one, Fatou's lemma forces the degree-\(d\) terms to vanish if \(d>0\). Thus each amplitude is independent of \(m\), say \(Q_j(z)\). Taking the same average with \(d=0\) shows that each \(Q_j\) is square-integrable for \(m_{\alpha,0}dz\).

A pole of order \(k\) of an entry of \(Q_j\) along a primitive stationary binomial divisor is detected near a generic unitary point of that divisor. With \(u\) a real transverse coordinate, a squared entry times the density is bounded below by a positive multiple of \(|u|^{s-2k}\) near a generic point, where \(s\) is the vanishing order of the density. Integrability gives \(s-2k>-1\), hence \(s\geq2k\). As these are the only possible poles and the Laurent ring is factorial, \(m_{\alpha,0}Q_j^*\) is Laurent polynomial. Pairing \(c_m\) with a fixed Laurent matrix therefore gives only a finite set of possible frequencies \(\nu_j(m)\). The lower bound for \(\|\nu_j(m)\|\) restricts \(m\) to a finite set. Strata with no free coordinate are already finite. This proves finite support and the asserted polynomial Fourier identification.

\subsection{Integral level projections and multiplication}

The following construction identifies the original index sets of the spectral levels. For a remaining real exponent orbit choose a representative \(R\) of largest norm for a rational \(W_0\)-invariant inner product, and take a positive integral multiple \(\lambda\in X\) of its metric dual. Write \(D=2\langle\lambda,R\rangle\). The central element
\[
 z_\lambda=\sum_{\mu\in W_0\lambda}\theta_\mu
\]
sums over distinct orbit elements. On the chosen orbit \(v^{-D}z_\lambda\) has one leading monomial of modulus one. On the other remaining orbits its value tends uniformly to zero. Indeed Cauchy--Schwarz gives \(2\langle\mu,R'\rangle\leq D\), with equality only for \(R'\) in the orbit of \(R\) and \(\mu\) its chosen multiple of the metric dual. If the last remaining orbit is zero, use \(z_\lambda=1\).

Identify the regular Hilbert spaces at different \(v\) by the orthonormal standard basis, and choose \(t=v^{-1/e}\) for a positive integer \(e\) clearing the finitely many exponents. The left regular operator of a fixed Laurent Hecke element is a Laurent polynomial in \(t\) with bounded operator coefficients, integer entries, and finite row and column supports. This follows from the quadratic multiplication formula for the finitely many simple factors in each term. If such a family, or an operator-meromorphic family with a finite-order pole, is bounded as \(t\downarrow0\), its negative coefficients vanish, as can be checked in each matrix entry.

Suppose the projections already constructed sum to \(P(t)\) and commute with the regular actions. Begin with \(P=0\). Apply the preceding observation to
\[
 B(t)=v^{-D}(1-P(t))L_{z_\lambda},
\]
where \(L_h\) denotes ordinary left multiplication by \(h\). Its norm is bounded by the supremum of its central spectral values. Put \(Y=B^\sharp B\), where \(\sharp\) is adjunction of Taylor coefficients, agreeing with Hilbert adjunction for real \(t\). The constant coefficient \(Y(0)\) is an orthogonal projection because on the positive real axis \(\|Y^2-Y\|\to0\). It has integer matrix entries. An integral orthogonal projection is coordinate in an orthonormal basis: its diagonal entries are in \(\{0,1\}\), and the squared column norm equals that diagonal entry.

Set \(f(Y)=3Y^2-2Y^3\). The identities
\[
 f(Y)-Y=-(2Y-1)(Y^2-Y),\qquad
 f(Y)^2-f(Y)=(Y^2-Y)^2(4Y^2-4Y-3)
\]
give uniform convergence on a small closed disk about \(t=0\). In fact shrink the disk so that the initial norm is at most \(5/4\) and the initial defect norm at most \(1/100\). While the norm is at most \(2\), a defect of norm \(\delta\) gives an increment of norm at most \(5\delta\) and a new defect of norm at most \(27\delta^2\). The sum of all increment bounds is at most \(5/(100-27)<3/4\), so the iterates stay in that norm bound. On the real axis the spectrum of \(Y\) is uniformly close to \(0\) or \(1\). The scalar iterations stay in the respective neighborhoods and converge to \(0\) or \(1\), by the same bounds. Functional calculus therefore identifies the limit with the exact projection \(E_R(t)\) onto the cluster near \(1\). The order of vanishing of the defect at \(t=0\) at least doubles at each step. Each Taylor coefficient therefore stabilizes and has integral entries and finite row and column supports. The projection is zero on \(P(t)\), and recursion gives mutually orthogonal projections summing to the identity. By the fixed-pair Plancherel limit their constant coefficients correspond under \(F_0\) to the real-exponent-orbit cutoffs. Summing over equal values of \(A_R\) therefore gives a partition of \(W\) into coordinate sets \(S_A\), where \(A\) runs over the finitely many spectral degrees. The involution \(w\mapsto w^{-1}\) preserves these sets, since the corresponding matrix cutoffs commute with the adjoint on sections.

\begin{proposition}\label{prop:leading}
The leading matrices give a unital associative \(\mathbb Z\)-algebra \(J\) on the basis \((t_w)_{w\in W}\), with an involution \(t_w^*=t_{w^{-1}}\). Its complexification is \(\bigoplus_\alpha\mathcal B_\alpha\). The real-exponent cutoffs decompose \(J\) into its spectral levels. The symmetric trace on \(J\), given by integrating matrix traces against the measures \(m_{\alpha,0}dz\), makes the original basis orthonormal for \(\langle x,y\rangle=\tau_J(xy^*)\).
\end{proposition}

\begin{proof}
On the regular Hilbert space define the central operators, summing over real exponent orbits
\[
 P_-(v)=\sum_R v^{-A_R}E_R,\qquad P_+(v)=\sum_R v^{A_R}E_R .
\]
Their series at \(t=0\) are meromorphic with finite-order poles, with integral coefficient matrices of finite row and column support. For fixed \(x\), the operator \(P_-(v)L_{N_x}\) is bounded because its Fourier matrix is \(v^{-A_R}\pi_{\alpha,v,z}(N_x)\). Its constant column at \(N_y\) is therefore a finite integral vector. Its coefficient at \(N_w\) is the limit of
\[
 \begin{aligned}
 \sum_\alpha\int_{T_{\alpha,u}} {\rm Tr}\bigl(
    &v^{-A_R}\pi_{\alpha,v,z}(N_x)\,
     v^{-A_R}\pi_{\alpha,v,z}(N_y)\\
    &\qquad\cdot(v^{-A_R}\pi_{\alpha,v,z}(N_w))^*\bigr)
     m_{\alpha,v}(z)\,dz .
 \end{aligned}
\]
Uniform convergence identifies these limits with the pairings of the pointwise product \((c_{\alpha,x}c_{\alpha,y})_\alpha\) against \(F_0(N_w)\). The polynomial image result shows that this pointwise product lies in the image. Thus the constant columns give the stated multiplication, and associativity and the involution follow in the Fourier model.

Likewise \(\|P_+(v)N_1\|^2=\sum_\alpha\int d_\alpha m_{\alpha,v}\,dz\) is bounded. The constant coefficient is a finite integral vector. Pairing with each \(N_w\) and taking the limit identifies its Fourier image with the identity sections. This gives the unit. The trace and orthonormality follow from \eqref{eq:f0}. The direct sum by spectral levels is a decomposition into ideals because it is pointwise on the families.
\end{proof}

\section{Finite parabolic constituents in type \texorpdfstring{\(\widetilde C_n\)}{C-tilde}}
\label{fac:attainment}

Fix \(n\geq 2\). Use the \(\widetilde C_n\) realization \(W=\mathbb Z^n\rtimes W_0\), with \(W_0\) the group of signed permutations. The middle weight is \(a>0\), the finite endpoint weight is \(b>0\), and the affine endpoint weight is \(c\geq0\). For \(0\leq k\leq n\), the finite standard subgroup \(W_k\) obtained by deleting node \(k\), with nodes numbered \(0,\ldots,n\) from the affine endpoint, has factors of types \(B_k\) and \(B_{n-k}\) with endpoint weights \(c,b\), respectively. A factor of rank zero is trivial.

For a simple representation \(\sigma\) of a finite parabolic Hecke algebra, its Schur element \(s_\sigma\) is defined by the trace expansion
\[
 \tau(h)=\sum_\sigma s_\sigma^{-1}\operatorname{Tr}(\sigma(h)),
\]
where \(\tau\) is the coefficient-of-identity trace of that algebra and \(\operatorname{Tr}\) is the ordinary matrix trace. Its finite spectral degree is half the largest exponent of \(v\) in \(s_\sigma\). For real weights we use the same definition with real exponents in the finite Schur formula.

\begin{proposition}\label{prop:facets}
Let \(R\) be a real central exponent vector of an irreducible tempered representation of the \(\widetilde C_n\) Hecke algebra with weights \(a,b,c\) as above. Its restriction to the finite parabolic Hecke algebra of some \(W_k\) contains a simple type of finite spectral degree \(A_R\), the spectral level in \eqref{eq:root-degree}.
\end{proposition}

For the rest of this section use \(v^a\) as the base of exponents, so that the middle weight is one. Divide \(b,c\) and the coordinates of \(R\) by \(a\) and retain their notation. To recover degrees in \(v\), multiply both sides of the degree equality by \(a\).

\subsection{Root sums and Schur degrees}
\label{fac:degree}

Define the two signed short centers by
\begin{equation}\label{fac:centers}
 m=\frac{b+c}{2},\qquad d=\frac{b-c}{2}.
\end{equation}
For \(r\geq0\) and \(t\in\mathbb R\), write \(K_r(t)=\max(0,r-|t|)\), as in Section~\ref{sec:spectral}, and use \(u_+=\max(u,0)\) for \(u\in\mathbb R\). For a list \(R=(R_1,\ldots,R_N)\) of real exponents, let
\begin{equation}\label{fac:root-degree}
 A_R=\sum_{i<j}\bigl(K_1(R_i-R_j)+K_1(R_i+R_j)\bigr)
       +\sum_i\bigl(K_{|m|}(R_i)+K_{|d|}(R_i)\bigr).
\end{equation}
Here \(1\leq i<j\leq N\) and \(1\leq i\leq N\) in the respective sums. This is \eqref{eq:root-degree} with middle weight one. In the recursions the list may be empty, in which case the sum is zero.

Use the bipartition labels for the simple finite type \(B\) modules, with the upper partition \(\alpha\) associated with the trivial coordinate character and the lower partition \(\beta\) with the nontrivial one. For endpoint weight \(t\geq0\), let \(a_t(\alpha,\beta)\) be minus half the smallest Schur exponent. The finite spectral degree is \(a_t\) at the label twisted by the full sign, the one-dimensional character taking every simple reflection to \(-1\). Indeed \(v\mapsto v^{-1}\), \(N_s\mapsto -N_s\) is semilinear, preserves the symmetrizing trace in the sense of that parameter change, and specializes to the sign twist. We calculate with these twisted labels. A partition \(\alpha=(\alpha_i)_{i\geq1}\) has weakly decreasing nonnegative integer parts and a zero tail. Put \(|\alpha|=\sum_i\alpha_i\) and \(n(\alpha)=\sum_i(i-1)\alpha_i\). The charged-symbol formula is
\begin{equation}\label{fac:symbol}
 a_t(\alpha,\beta)=n(\alpha)+n(\beta)+
 \sum_{i,j\geq 1}
 \left(\min(\alpha_i-i+t,\beta_j-j)-\min(-i+t,-j)\right).
\end{equation}
For \(t\geq0\), specialize \cite[Section~4.3]{ChlouverakiJacon} with ordinary parameter \(q=v^{2a}\) and eigenvalues \(q^t,-1\) for the unnormalized endpoint generator. In the shifted symbol, subtract the empty-symbol pair contributions and use common padding in the two rows. Any extra entries from the longer row lie below all nonzero parts of the opposite row for sufficiently large padding and cancel against the empty symbol. Within either row the minimum for indices \(i<j\) is the entry at \(j\), giving \(n(\alpha)\) and \(n(\beta)\). The cross terms then give the displayed sum, in which only finitely many summands are nonzero. For real \(t\geq0\), the valuation is given by the same continuous piecewise-linear formula, since each cross factor of the Schur product is a sum of two positive monomials. For signed \(t\) extend \(a_t\) by \eqref{fac:symbol}. Interchanging the two rows gives \(a_{-t}(\beta,\alpha)=a_t(\alpha,\beta)\). For example, the rank-one trivial type has Schur element \(1+q^t\), so its normalized spectral degree is \(t=a_t(\varnothing,(1))\).

\paragraph{Deletion of one row.}
Suppose a row of length \(g\geq1\) has exponents \(m,m+1,\ldots,m+g-1\), and \(m+g-1\) is their largest absolute exponent and dominates the absolute values of all remaining exponents. Remove this row and replace \(b,c\) by \(b-1,c-1\). The remaining exponents stay fixed. For any remaining exponent \(t\), the sum of the difference and sum root contributions from the deleted row is
\[
 H(m-t)+H(m+t),\qquad H(u)=(1-u)_+-(-u)_+ .
\]
Indeed the consecutive functions \(K_1(t-m-j)\), \(0\leq j<g\), sum to one between the first and last centers and rise linearly from zero to one on \([m-1,m]\). For \(t\leq m+g-1\) this sum is \(H(m-t)\). The same calculation at \(-t\) gives the sum-root contribution. The identity
\[
 H(m-t)+H(m+t)+K_{|m|}(t)-K_{|m-1|}(t)=1
\]
follows from \((x+t)_++(x-t)_+=x+\max(|x|,|t|)\). Thus the root degree of the full list is the new root degree of the remaining list plus the number of remaining exponents and the root degree of the removed row.

The root degree of the removed row is
\begin{equation}\label{fac:strip-degree}
 \sum_{j=0}^{g-1}\bigl((-b-j)_++(-c-j)_+\bigr).
\end{equation}
To check this, write \(r_j=m+j\). The difference-root terms vanish, and
\[
 (-r_j-d)_++(-r_j+d)_+=K_{|d|}(r_j)+2(-r_j)_+.
\]
It suffices to show that the sum-root terms and the \(|m|\)-potential add to \(2\sum_j(-r_j)_+\). For \(m\geq0\) both are zero. Define \(F(u)=\sum_{j\geq0}(u-j)_+\) for any real \(u\). For \(m<0\), put \(t=-m\). Since \(g-1\geq 2t\), the \(|m|\)-potential is \(F(2t)-2F(t)\). Write \(t=h+\theta\) for \(h=\lfloor t\rfloor\), \(0\leq\theta<1\). For \(j<\ell\), only the pairs with \(j+\ell=\lfloor 2t\rfloor\) or \(\lfloor 2t\rfloor+1\) can contribute to \(K_1(j+\ell-2t)\). There are \(\lfloor (u+1)/2\rfloor\) such pairs with \(j+\ell=u\), and every pair of positive contribution has \(\ell<g\). Hence their sum is \(h+2\theta\) if \(\theta\leq1/2\), and \(h+1\) otherwise. By the finite progression formula for \(F\) this is \(4F(t)-F(2t)\), as required.

For \eqref{fac:symbol}, prepend an upper row of integer length \(x\geq0\) to \(\alpha\), writing \((x,\alpha)\) for the resulting partition. Suppose \(x\geq \alpha_1\) and \(x+t-1\geq\beta_j-j\) whenever \(\beta_j>0\). Its effect is
\begin{equation}\label{fac:single-schur}
 a_t((x,\alpha),\beta)=a_{t-1}(\alpha,\beta)+|\alpha|+|\beta|
                       +\sum_{j=0}^{x-1}(-t-j)_+ .
\end{equation}
The surviving upper entries have charge \(t-1\). The new row adds \(|\alpha|\) to the within-color term, and its cross term is \(|\beta|\) plus the difference of its empty-opposite-row contributions. Increasing \(x\) by one changes the latter difference by \((-t-x)_+\), by telescoping the minima against the entries \(-j\), \(j\geq1\). This also proves \eqref{fac:single-schur} for \(x=0\) when the stated inequalities hold, by using a leading zero in the padded symbol.

A split into upper rows \(x,g-x\) at the left and right endpoints realizes \eqref{fac:strip-degree} provided
\begin{equation}\label{fac:strip-box}
 \min(g,\max(0,\lceil-c\rceil))\leq x,\qquad
 \min(g,\max(0,\lceil-b\rceil))\leq g-x .
\end{equation}
These bounds keep all positive summands in the two finite progression sums truncated at \(x\) and \(g-x\), respectively. They apply to the row of positive phase. For a column of positive phase, change both endpoint signs and interchange both colors. For a row of negative phase, change the left endpoint sign and interchange its two colors. For a column of negative phase, change the right endpoint sign and interchange its two colors. These changes leave \eqref{fac:root-degree} and \eqref{fac:symbol} invariant after the corresponding relabeling.

\paragraph{Deletion of a balanced string.}
For an integer \(k\geq1\), a balanced string is the list \(R_k=((k-1)/2-j)_{0\leq j<k}\). Let
\[
 \begin{gathered}
 C(k,u)=\max(0,\min(k,\lfloor(k+1)/2-u\rfloor)),\\
 e=C(k,m),\quad f=k-e,\quad E=C(k,d),\quad F_0=k-E .
 \end{gathered}
\]
In the generic region \(b,c,b+c,b-c\notin\mathbb Z\), \(C(k,u)\) is the clipped nearest integer to \(k/2-u\) at each of the signed centers \(u=\pm m,\pm d\), and \(C(k,-u)=k-C(k,u)\). We choose four rows, with left upper and lower lengths \(x,y\), and right upper and lower lengths \(e-x,f-y\), subject to
\begin{equation}\label{fac:packet-box}
 0\leq x\leq e,\quad 0\leq y\leq f,\qquad x-y=e-E .
\end{equation}
Their upper-upper, lower-lower, lower-upper and upper-lower sums across the two endpoints are \(e,f,E,F_0\). In particular the same four constraints accommodate a negative-phase string by exchanging the two left colors.

Every solution to \eqref{fac:packet-box} has
\begin{equation}\label{fac:packet-energy}
 a_c((x),(y))+a_b((e-x),(f-y))
  =\lfloor k/2\rfloor+\sum_{r\in R_k}\bigl(K_{|m|}(r)+K_{|d|}(r)\bigr).
\end{equation}
Here and below a single part of size zero gives the empty partition. Both sides are invariant under exchanging the endpoints, or negating an endpoint weight and exchanging its colors. These operations permute the four row-sum constraints. Thus assume \(b\geq c\geq0\), so \(m\geq d\geq0\) and \(e\leq E\leq\lfloor k/2\rfloor\). For \(t\geq0\) and \(0\leq z\leq w\), the cancellation-free hook formula \cite[Proposition 4.5]{ChlouverakiJacon} gives
\begin{equation}\label{fac:two-rows}
 a_t((z),(w))=z+F(t)-F(t-w-1)-(t-w+z)_+.
\end{equation}
In fact the merged row partition contributes \(z\) and the upper hooks contribute zero to the negative valuation. The lower generalized hook in column \(j\) is \(w-j+\mathbf 1_{j\leq z}\), \(1\leq j\leq w\). Its contribution is \((t-w+j-\mathbf 1_{j\leq z})_+\), which sums to the last three terms of \eqref{fac:two-rows}.

For a real \(u\), put \(P(u)=(u-\lfloor u\rfloor)(1-u+\lfloor u\rfloor)\). Direct summation gives \(2F(u)=u^2+u+P(u)\) for \(u\geq-1\). Also, for \(|U|,|V|\leq1/2\),
\begin{equation}\label{fac:period}
 \frac{P(U+V)+P(U-V)}2=\max(|U|,|V|)-U^2-V^2.
\end{equation}
The left side is even in each variable and symmetric in the two variables. For \(0\leq V\leq U\leq1/2\), both arguments are in \([0,1]\), so the displayed identity is the quadratic formula for \(P\) on that interval.

Let \(M=m+e-k/2\) and \(D=d+E-k/2\). If \(e>0\), then both \(|M|,|D|<1/2\). In \eqref{fac:two-rows}, the first endpoint has \(z=x,\ w=x+E-e\) and the second has \(z=e-x,\ w=k-E-x\). The two terms \(F(t-w-1)\) vanish because their arguments are \(M-D-x-1\) and \(M+D-(e-x)-1\). The sum is
\[
 e+F(b)+F(c)-(M+D)_+-(M-D)_+
 =\frac{k}{2}+m^2-M^2+d^2-D^2,
\]
Indeed \(b\equiv M+D\) and \(c\equiv M-D\) modulo \(\mathbb Z\). Substituting the quadratic expression for \(F\) and using \(b^2+c^2=2(m^2+d^2)\) gives
\[
 F(b)+F(c)=m^2+d^2+m+\max(|M|,|D|)-M^2-D^2.
\]
Now \((M+D)_++(M-D)_+=M+\max(|M|,|D|)\) and \(e+m-M=k/2\).
If \(e=0<E\), then \(x=0,y=E\), \(M>-1/2\), and \(|D|<1/2\). The two lower rows contribute
\[
 F(c)+F(b)-F(M-D)-F(M+D)
  =\frac{k}{2}+m^2-M^2+d^2-D^2,
\]
since \(c=M-D+E\), \(b=M+D+k-E\), and \(M\pm D>-1\). Subtracting the quadratic expressions for the two pairs eliminates \(P\) by periodicity and gives \(kM+(k-2E)D+\bigl(E(E+1)+(k-E)(k-E+1)\bigr)/2\), which is the right side. Finally, if \(e=E=0\) the contribution is \(F(b)-F(b-k)=kb-k(k-1)/2\), since \(b=m+d>k-1\).

For \(u\geq(k-1)/2\), every string entry satisfies \(|r|\leq u\), so \(\sum_{r\in R_k}K_u(r)=ku-(k^2-\epsilon)/4\), where \(\epsilon\) is the parity of \(k\). For \(0\leq u\leq(k+1)/2\), when \(k\) is odd put \(j=\lfloor u\rfloor\). The sum is \((2j+1)u-j(j+1)\), by pairing the terms at the positive and negative integers around zero. When \(k\) is even put \(j=\lfloor u+1/2\rfloor\). The sum is \(2ju-j^2\), by pairing the terms at the positive and negative half-integers. Any missing term at the upper endpoint \(u=(k+1)/2\) has coefficient zero. In either parity this is \(u^2-\operatorname{dist}(u-k/2,\mathbb Z)^2+\epsilon/4\), where the distance is the minimum absolute difference from an integer. Substitution in the three cases gives \eqref{fac:packet-energy}. The difference-root contributions within \(R_k\) vanish, and each unordered pair of distinct opposite entries contributes one sum-root term. There are \(\lfloor k/2\rfloor\) such pairs, proving the standalone root degree formula.

When a balanced string has largest radius among the remaining absolute exponents, both \(t\) and \(-t\) lie between its extreme centers for each exponent \(t\) left after deletion. Hence both sums \(\sum_{r\in R_k} K_1(r\pm t)\) are one, giving twice the length of the remaining list. The endpoint weights are unchanged. For \eqref{fac:symbol}, prepend an upper and a lower row at one endpoint with remaining partitions \(\alpha,\beta\). If the new rows give partitions and each new symbol entry is at least every positive-part symbol entry in the opposite tail, each new cross term against a positive opposite part increases by that part over the term against zero. The two new cross sums thus contribute \(|\alpha|+|\beta|\) beyond the standalone two-row degree. The within-color terms increase by \(|\alpha|+|\beta|\) and the cross terms among the old rows are unchanged because both rows and their empty counterparts shift by one. The increments from the two endpoints add to twice the length of the remaining list, as required.

\subsection{Splitting the rows between the endpoints}
\label{fac:splitting}

Take two partitions \(\lambda,\mu\), whose box exponents are \(m+j-i\) and \(d+j-i\), respectively, for a box in row \(i\) and column \(j\). Also take a list of balanced strings. At each step delete the object containing an exponent of largest absolute value. For a partition compare its upper-right box exponent with the negative of its lower-left box exponent. Delete the first row for the former extremum and the first column for the latter. For a balanced string delete the entire string. The signs of a strip, in left-right order, are \((+,+)\) for a row of \(\lambda\), \((-,-)\) for a column of \(\lambda\), \((-,+)\) for a row of \(\mu\), and \((+,-)\) for a column of \(\mu\). On deleting a strip with signs \((s,t)\), replace \(c,b\) by \(c-s,b-t\), respectively. The exponent of each undeleted box stays fixed under this reindexing. Deleting a string leaves the parameters fixed. Throughout the generic region the strip extrema have distinct absolute values across the two partitions and cannot tie a string radius. Strings of equal length can be ordered arbitrarily.

The two endpoint bipartitions are constructed by reversing the deletion order. Number the deletions, called events below, in the order they occur. At each endpoint a strip contributes one entry in its assigned color, and a string contributes an entry in each color. Count entries of each color in event order starting at one, including entries of length zero. Write \(r(i,s)\) for the resulting index of an entry of color \(s\in\{+,-\}\) at event \(i\). For entries of colors \(s,t\) at events \(i<j\) and initial endpoint weight \(u\), define
\[
 \delta((i,s),(j,t))=
 \begin{cases}
  0,&s=t,\\
  \lceil r(i,s)-r(j,t)-u(\mathbf 1_{s=+}-\mathbf 1_{t=+})\rceil,&s\ne t.
 \end{cases}
\]
Let \(z(i,s)\) be the length of the entry. We impose
\begin{equation}\label{fac:ordering}
 z(i,s)\geq z(j,t)+\delta((i,s),(j,t))
 \quad\text{when }i<j\text{ and }z(j,t)>0.
\end{equation}
These conditions give partition order in each color and the dominance of each newly prepended entry over the later positive entries of the opposite color. They give exactly the hypotheses of the degree recursions in Section~\ref{fac:degree}. For a strip of length \(g\) with signs \((s,t)\), the two lengths sum to \(g\), and the standalone lower bounds are \(\min(g,\max(0,\lceil-sc\rceil))\) and \(\min(g,\max(0,\lceil-tb\rceil))\), at its current parameters. For a string use \eqref{fac:packet-box} at its current parameters.

\begin{lemma}\label{fac:extension}
Under \(b,c,b+c,b-c\notin\mathbb Z\), every choice of lengths on a suffix of the deletion list satisfying the standalone bounds and \eqref{fac:ordering} extends through the preceding event.
\end{lemma}

\begin{proof}
A positive row of either color in the suffix forces its first row of that color to be positive. Only that first row can give the strongest constraint on a prepended row, since subsequent lengths decrease and the opposite-color shifts in \eqref{fac:ordering} also decrease. Each relevant first row lies at or before the first string event in the suffix, since a string has both colors. In particular, if two such rows come from distinct events, the earlier event is a strip.

At current endpoint weight \(u\), the new row of sign \(s\) is bounded below by the maximum of zero, the first same-color length, and the first opposite-color length plus \(\lceil-su\rceil\) for a strip. For a string the last shift is \(\lceil-su-1\rceil\), because the string also adds a row of the opposite color. Terms from empty colors are omitted. These formulas follow by counting earlier upper and lower entries in \eqref{fac:ordering}. Equivalently, after removing any initial sequence of events and updating the endpoint weight by their signs, the index differences give the same shifts on the remaining events.

We use the inequality
\begin{equation}\label{fac:triangle}
 \delta(i,k)\leq\delta(i,j)+\delta(j,k)
\end{equation}
at one endpoint when \(i<j<k\) and \(k\) is the first entry of its color after \(i\). The entry signs are implicit in this notation. If the signs of \(i,j\) agree, the index at \(i\) is at most that at \(j\), and if the signs of \(j,k\) agree, the index at \(k\) is at least that at \(j\). These observations give \eqref{fac:triangle} in both cases. In the alternating case, the two opposite-color shifts sum to \(r(i,s)-r(k,s)+1=0\), since the endpoint weight is nonintegral and \(k\) is first of its color. This proves \eqref{fac:triangle}, including when \(i\) is one of the entries of a string.

Independent sign changes of the two endpoint weights with the corresponding color exchanges preserve the inequalities. More explicitly, multiplying the left and right signs and weights by \(l,r\in\{1,-1\}\) relabels the phases by multiplication by \(lr\) and transposes both residual partitions if \(r=-1\). All box exponents are multiplied by \(r\). The signed center \((tb+sc)/2\) associated with a pair of endpoint signs \((s,t)\) is unchanged under the transformed pair. The four string capacities are \(C(k,(tb+sc)/2)\), so they are permuted by this operation. Exchanging the endpoints and transposing \(\mu\) is another symmetry. We may therefore take a current strip to have signs \((+,+)\). For the current string it suffices to bound the sum of the requirements for the two upper rows.

\paragraph{Prepending a strip.}
Let the current strip be the first row of \(\lambda\), of length \(g\). Let \(h\) be the height of \(\lambda\), and put \(K=\lceil-c\rceil\), \(J=\lceil-b\rceil\). The radius of the strip is \(M=m+g-1\). Comparing the other extrema with \(M\) bounds \(h\) by \(g+\lfloor b+c\rfloor\), and bounds the width and height of \(\mu\), when nonempty, by \(g-K\) and \(g-J\). Every later strip of signs \((+,+),(-,+),(+,-),(-,-)\) has length at most
\[
 g,\quad g-K,\quad g-J,\quad g+\lfloor b+c\rfloor-1,
\]
respectively. Its two shifts from the current rows add to at most \(0,K,J,K+J\) in those four cases. Thus its length plus its two shifts is at most \(g\), using \(\lfloor b+c\rfloor-\lfloor b\rfloor-\lfloor c\rfloor\leq1\).

Consider two positive tail requirements at different events, one at each endpoint. If the first comes from the left, its event \(j\) is a strip. Write \(k\) for the event of the right requirement. By \eqref{fac:ordering} at the right and \eqref{fac:triangle}, the right requirement is at most the right row of \(j\) plus its shift from the current event. The sum of the two requirements is therefore at most the length of the strip \(j\) plus its two shifts, and hence at most \(g\). Exchanging endpoints gives the same conclusion when the first requirement comes from the right. When both requirements come from one strip, the same length bound applies directly.

If both positive requirements come from one string of size \(k'\) with selected colors \((s,t)\), every intervening strip has signs \((-s,-t)\). Let \(p\) be their number and \(M'=(k'-1)/2<M\) the radius of the later string. Its selected capacity is the clipping to \([0,k']\) of the floor of
\[
 M'+1-\frac{tb+sc}{2}+\frac{s+t}{2}-p .
\]
This follows by applying the strip updates to the two weights. The untruncated floors in the four sign cases are bounded respectively by
\[
 g-p,\quad g-K-p,\quad g-J-p,\quad
 g+\lfloor b+c\rfloor-1-p .
\]
The selected capacity is positive, so clipping can only decrease the floor. Adding the shifts \(K\) or \(J\) for each opposite color gives again a bound of \(g\).

It remains to pair a tail requirement at one endpoint with the standalone requirement at the other. We prove that each retained right requirement \(B\) satisfies \(B\leq g-\max(0,K)\). Swapping endpoints proves the left version. Suppose its source is a strip. If its right sign is \(+\), the preceding strips all have right sign \(-\). Let \(p,q\) count their \((-,-),(+,-)\) signs. The left weight there is \(c-1+p-q\) and the shift on the right is zero. If its right sign is \(-\), let \(p,q\) count the preceding \((+,+),(-,+)\) strips. The left weight there is \(c-1-p+q\) and its right shift is \(J\). In these two cases, the retained positive right row forces its companion left row to be at least the ceiling of minus its left sign times the left weight there. Indeed a ceiling at least the full strip length would force the right row to vanish. Combining this companion bound with the length bounds gives the following two bounds in each case:
\[
\begin{array}{c|cc}
\text{source signs}&\multicolumn{2}{c}{\text{upper bounds for }B}\\ \hline
(+,+)&g-p&g-K-1-q\\
(-,+)&g-K-q&g-p\\
(+,-)&g-q&g-K-1-p\\
(-,-)&g-K-p&g-q
\end{array}
\]
For the first two rows the source lengths are at most \(g-p\) and \(g-K-q\), respectively. For the third and fourth they are at most \(g-J-q\) and \(h-1-p\). In the fourth row use \(h-1+K+J\leq g\). These bounds give the claimed inequality in every sign case.

Suppose the retained right row is from a string. For a right upper row let \(p,q\) count the preceding \((-,-),(+,-)\) strips. The two centers there are \(m-1+p,d+q\). Its length is at most both \(C(k',m-1+p)\) and \(C(k',d+q)\). The radius inequality \(M'<M\) gives upper bounds \(g-p,g-K-q\) for the untruncated floors. For a right lower row let \(p,q\) count the preceding \((+,+),(-,+)\) strips. The centers there are \(m-1-p,d-q\). Its length is at most both \(C(k',-m+1+p)\) and \(C(k',-d+q)\), whose untruncated floors are at most \(g+\lfloor b+c\rfloor-1-p,g-J-q\). These capacities are positive. Adding the shift \(J\) in the lower case gives bounds \(g-K-p,g-q\). Thus every retained right requirement is at most \(g-\max(0,K)\).

Finally the two standalone bounds sum to at most \(g\). If both \(K,J>0\), then \(h\geq1\) implies \(\lfloor b+c\rfloor\geq1-g\) and hence \(K+J\leq g\). If one is nonpositive, its standalone bound is zero. The pairs of standalone and tail bounds are compatible by the unary bounds just proved, and every pair of tail bounds is compatible by the two-target argument. Taking the maximum of the bounds at each endpoint thus gives two nonnegative integers with sum at most \(g\). They admit a split of the strip of length \(g\).

\paragraph{Prepending a balanced string.}
Let \(k\) be its length and use \(e,f,E,F_0\) as in \eqref{fac:packet-box}. Denote the four nonnegative integer requirements from the suffix by \(l_+,l_-,r_+,r_-\), with \(l\) and \(r\) indicating the two endpoints. On the diagonal \(x-y=e-E\), the possible upper-left values are exactly the integers in
\[
 \bigl[\max(l_+,l_-+e-E),\,\min(e-r_+,f-r_-+e-E)\bigr].
\]
Thus existence is equivalent to the four inequalities
\begin{equation}\label{fac:cuts}
 l_++r_+\leq e,\quad l_-+r_-\leq f,\quad
 l_-+r_+\leq E,\quad l_++r_-\leq F_0 .
\end{equation}
The sign changes above reduce them to \(l_++r_+\leq e\).

Assume \(0<e<k\). For a nonempty residual partition at center \(u\), the first box gives \(|u|\leq(k-1)/2\). Its upper-right and lower-left boxes bound its width and height by \(\lfloor(k+1)/2-u\rfloor\) and \(\lfloor(k+1)/2+u\rfloor\). These floors are in \([0,k]\) by the first-box bound. Empty partitions have width and height zero. Thus the bounds are \(e,f\) for \(\lambda\) and \(E,F_0\) for \(\mu\). Let \(E'\) and \(F'\) be the two unclipped floors \(\lfloor (k+1)/2-d\rfloor,\lfloor (k+1)/2+d\rfloor\). The floor difference for two arguments separated by \(c\), respectively \(b\), gives
\[
 e-E'\in\{K-1,K\},\qquad e-F'\in\{J-1,J\},\qquad E'+F'=k.
\]
In particular \(E+K-1\leq e\) when \(E>0\), \(F_0+J-1\leq e\) when \(F_0>0\), and \(f+K+J-2\leq e\). These bounds show that any later strip length plus its two shifts from the current upper rows is at most \(e\). In fact the four length bounds are \(e,E,F_0,f\), and their shift bounds are \(0,K-1,J-1,K+J-2\), respectively. For two positive requirements at distinct events, or from one strip, \eqref{fac:triangle} and the strip argument above now give total at most \(e\). If both come from the same later string, every intervening strip has both colors opposite to its two selected colors. Its corresponding signed center has increased by the number of those strips. Its size has weakly decreased, so its capacity is at most the current capacity for those signs, since \(C(k,u)\) increases in \(k\) and decreases in \(u\). Adding the shifts bounded by \(K-1,J-1\) for the opposite colors gives again a total at most \(e\).

To pair a positive requirement with zero, it suffices by endpoint exchange to bound each left requirement by \(e\). If its source has left color \(+\), let \(p,q\) count the preceding \((-,+),(-,-)\) strips. The centers at its event are \(m+q,d-p\), and the right weight is \(b-p+q\). A \((+,+)\) source has length at most \(e-q\). A \((+,-)\) source has length at most \(F_0-p\), with right companion at least \(\lceil b-p+q\rceil=1-J-p+q\) by the standalone bound and positivity of the left row. Its left row is therefore at most \(F_0+J-1-q\leq e\). A string source has left upper length at most \(C(k',m+q)\leq e\), with \(k'\leq k\). If the source has left color \(-\), let \(p,q\) count the preceding \((+,+),(+,-)\) strips. The centers are now \(m-p,d+q\) and the right weight is again \(b-p+q\). The left shift is \(K-1\). A \((-,+)\) strip has length at most \(E-q\), giving a shifted bound at most \(e\). A \((-,-)\) strip has length at most \(f-p\) and right companion at least \(1-J-p+q\), giving a shifted bound \(f+K+J-2-q\leq e\). A string has left lower length at most \(C(k',d+q)\leq E\). Its shifted bound is at most \(E+K-1\leq e\). This proves \(l_++r_+\leq e\) for \(0<e<k\).

If \(e=0\), then \(m>(k-1)/2\) and \(\lambda\) is empty. The center \(m\) stays fixed. A later row of \(\mu\) at center \(d'\), of length \(g\), satisfies \(d'+g-1\leq(k-1)/2<m\). Its left lower bound is \(\min(g,\max(0,\lceil m-d'\rceil))=g\), so its right upper row vanishes. A column of \(\mu\) similarly has vanishing left upper row. Every later string has zero upper-upper capacity. If a first positive left lower row occurs, all preceding strips are columns of \(\mu\). If there are \(q\) such columns, its center is \(d+q\). The radius bound gives length at most \(\lceil c\rceil-q\) for a strip. For a string this same bound follows from the unclipped floor of \(C(k',d+q)\), using \(k'\leq k\). Hence its requirement on the new left upper row is at most \(\lceil c\rceil+\lceil-c-1\rceil=0\). The right upper requirement also vanishes by endpoint exchange.

If \(e=k\), the simultaneous sign and color reversal of the preceding argument shows that \(\lambda\) is empty and all lower tail rows vanish. The first left upper row, if present, follows only rows of \(\mu\). If there are \(p\) such rows, a column source has length at most the initial height of \(\mu\) minus \(p\), bounded by \(F_0-p\). A string source has left upper length \(C(k',-d+p)\leq F_0\), since its right lower row is zero. Therefore \(l_+\leq F_0\). Endpoint exchange gives \(r_+\leq E\), so \(l_++r_+\leq F_0+E=k\). This finishes all four inequalities in \eqref{fac:cuts} and the proof.
\end{proof}

Starting with the empty suffix, Lemma~\ref{fac:extension} yields two endpoint bipartitions. The degree recursions show that their Schur valuations add to the root degree of the original list. The signs determine how a row or a column of a phase partition is split. For strings, the four capacities give the prescribed row totals in either phase.

\subsection{Tempered types and their finite restrictions}
\label{fac:characters}

Write the central torus character as its unitary phase times its positive real part, and choose a representative \(z=(z_1,\ldots,z_n)\) for the unitary phase up to signed permutation. Coordinates with phase \(+1\) and with phase \(-1\) give two signed-permutation factors of the stabilizer \((W_0)_z\). Within each other group of phases equivalent under inversion, choose the coordinates all to have the same phase. The stabilizer on that group is the symmetric group permuting its coordinates. These factors form a direct product, and Lusztig's reduction associates a real-central graded tempered factor to each of them \cite[Corollary~1.12]{CK}\cite[Section~2.2.1]{CiubotaruOpdam}. In the normalized units take \(q=v^{2a}\). In the presentation of \cite[Definition~1.1 and Remark~1.3]{CK} the parameters are \(q_0=-q^d\), \(q_1=q^m\), and \(q_2=q\), with \(m,d\) as in \eqref{fac:centers}. Indeed, \(-q_0q_1=q^b\) and \(q_0+q_1=q^{b/2}(q^{c/2}-q^{-c/2})\). In the logarithmic reduction of \cite[Theorem~1.10]{CK}, the middle Bernstein relation gives coefficient \(\log_q(q_2)=1\), twice the exponent of the square-root parameter in Remark~1.3. At an endpoint phase \(z_i=\pm1\), the first-order coefficient of \((-q_0q_1-1)+z_i(q_0+q_1)\) in \(\log q\) is \(b+z_i c\). The endpoint denominator uses the square of the torus coordinate, so the short graded parameter is \((b+z_i c)/2\), giving \(m\) and \(d\), respectively. These half-sum and half-difference parameters also occur in the discrete-series reduction in \cite[Section~4.2, before (4.10)]{CKK}. The type \(A\) factors at the other phases have zero real exponent in their free central direction, by the tempered inequalities. Multiplying each short reflection by \(-1\), leaving the polynomial algebra fixed, changes the sign of the short graded parameter and interchanges the two finite colors.

For the symmetric-group factors, real-central tempered type \(A\) induction uses Steinberg factors \cite[Theorem 4.5]{CK}. A Steinberg factor of size \(k\) has the exponents \(R_k\) of Section~\ref{fac:degree} and finite character the sign of \(\mathfrak S_k\). If several such factors share a unitary phase, their joint finite character is the induction of their sign characters. The same strings occur in the real-central tempered signed-permutation factors. Away from half-integer short parameter, those factors are the irreducible inductions of one discrete-series factor and a list of such strings, as in \cite[Theorem 4.7 and Corollary 4.23]{CK}. The discrete-series exponents for short parameter \(u\) are the box exponents \(u+j-i\) of a partition, up to signed permutation. This convention also applies to \(u<0\), by transposing the partition and changing the signs of the coordinates.

We describe the canonical finite type in the full-sign-twisted convention of Section~\ref{fac:degree}. For a signed-permutation factor with \(2u\notin\mathbb Z\), delete a first row or first column of the discrete-series partition at a largest absolute box exponent, or delete a balanced string of largest radius, comparing these radii in a single list. Record a deleted row in the upper partition and a deleted column in the lower partition, changing \(u\) by \(-1\) or \(+1\), respectively. A string of size \(k\) adds upper and lower rows of lengths \(C(k,u)\) and \(k-C(k,u)\), leaving \(u\) fixed. This gives the canonical label in the chamber, which occurs in the factor.

For \(u>0\) with \(4u\) odd, the real-central tempered representations and their canonical finite types are described by the Spin generalized Springer correspondence \cite[Theorems~4.12 and~4.15 and Proposition~4.19]{CK}. For a real-central tempered module the central character determines the semisimple middle element of the nilpotent's \(\mathfrak{sl}_2\)-triple \cite[Theorem~1.21]{LusztigCuspidalIII}. In the cuspidal Levi of \cite[Section~2.13(e)]{LusztigCuspidalI}, each relative coordinate acts on a two-dimensional block and its dual. In the coordinate scale of \cite[Section~4.4]{CK}, a real exponent \(r\) contributes scalar weights \(4r,-4r\) on these two spaces, in addition to their regular \(\mathfrak{sl}_2\) weights \(1,-1\). Thus the four weights contributed by \(r\) are \(\pm(4r+1),\pm(4r-1)\), in addition to the fixed cuspidal part of the ambient space. For the discrete-series box exponents this gives the odd-part construction preceding \cite[Algorithm~4.17]{CK}. For a string \(R_k\), the weights \(4r+1,4r-1\) form the sequence \(2k-1,2k-3,\ldots,1-2k\). Their negatives give the same sequence, so the string contributes two \(\mathfrak{sl}_2\) summands of dimension \(2k\). Consequently its Jordan contribution consists of two blocks of length \(2k\).

The odd-part branch of \cite[Algorithm~4.14]{CK} is the row and column rule by Claim~E there. This computation applies with even pairs present because the odd branch uses only the deleted odd part and the defect, and every even pair contributes zero to the defect. The even-pair branch at size \(2k\), with \(u=h+1/4\) or \(u=h+3/4\) for an integer \(h\geq0\), has upper part \(\lfloor k/2\rfloor-h\) or \(\lceil k/2\rceil-h-1\), respectively. Indeed the defects in the two cases are \(-h\) and \(h+1\). These are the two nearest-integer formulas for \(k/2-u\). The Jordan part \(2k\) is ordered by its radius \((k-1)/2\), since \(2k=4((k-1)/2)+2\). Every surviving cuspidal odd part is at most \(4u-2\), whereas a nonempty discrete-series remainder gives an odd part of size at least \(4u+2\). Thus at a cuspidal deletion the discrete-series remainder is empty, and the odd parts then form the current cuspidal partition, whose largest part is \(4u-2\). If a string remains, then \(2k<4u-2\) and \(u>1\). Substituting \(4u-2\) and the defect in Algorithm~4.14, the odd branch records a zero and changes \(u\) to \(u-1>(k-1)/2\). Its upper length remains zero in the clipped rule. After a sign change of \(u\) the corresponding statement uses the color exchange. This proves the rule at the geometric quarter point. The full finite characters and their canonical labels are constant on each open half-integer chamber by \cite[Corollary 4.20]{CK}. The deletion rule is constant in the chamber. A tie between absolute box exponents with opposite signs requires \(2u\in\mathbb Z\), and a tie with a string radius requires \(u\) to be a half-integer. The row and column deletions shift \(u\) by integers, and the floors in \(C(k,u)\) also change only at half-integers. Negative \(u\) follows by the short-sign twist, transposition of the discrete-series partition, and exchange of the two finite colors.

Scale the numerical labels along their ray to one with the unitary phase fixed. The finite parabolic Hecke algebras remain semisimple, so the primitive central idempotents indexed by ordinary finite types have continuous coefficients. Their ranks on the scaling family are constant. In the limit, the character is induced from \(\mathbb Z^n\rtimes (W_0)_z\), with \(\mathbb Z^n\) acting by \(z\) and \((W_0)_z\) acting by the restriction of the graded factors \cite[Corollary~2.2]{CiubotaruOpdam}\cite[(4.10) for discrete series]{CKK}. Mackey restriction of this induced character therefore computes the finite parabolic multiplicities before scaling.

For the explicit phase factor in Mackey restriction, let \(p_k\) be the vector with first \(k\) entries \(1/2\) and the rest zero. The facet subgroup \(W_k\) consists of \((p_k-wp_k,w)\) for \(w\) in the two-block signed-permutation subgroup. A coordinate sign change in the first block contributes its translation coordinate one, whereas permutations in either block have translation part zero. Thus, on \(-1\) coordinates in the first block, the restriction twists by the character \((-1)^{\text{number of sign changes}}\). It exchanges the two finite colors in the left block. On \(+1\) coordinates and on permutations inside the other phase groups there is no such factor. In particular, each distribution of the coordinates of a phase among the two blocks supplies a Mackey summand with its actual restriction multiplicities. The full sign of a facet is the determinant of its projection to \(W_0\), so the simultaneous full-sign twist used above commutes with these restriction and induction operations.

When \(b,c,b+c,b-c\notin\mathbb Z\) in normalized units, apply Lemma~\ref{fac:extension} to the two discrete-series partitions and all strings. The subsequence at each phase \(+1,-1\) is its canonical deletion order, since deletions outside that phase preserve its short parameter and partition. In each phase color the two allocated partitions add rowwise to the canonical partition. For phase \(-1\) this uses the lower-upper and upper-lower sums in \eqref{fac:packet-box}, as the first block exchanges the colors. The Littlewood--Richardson coefficient of the rowwise sum is one, by the Cartan constituent. For a string in a phase other than \(+1,-1\), let \(h\) be the number of entries allocated to one block. After the full-sign twist its \(\mathfrak S_h\) constituent is trivial. Every bipartition of \(h\) with at most one row in each color restricts to a representation containing the trivial \(\mathfrak S_h\)-type: restriction gives the induction of the trivial types of the two Young subgroup factors. Frobenius reciprocity therefore gives each of the allocated two-row pieces in the corresponding \(B_h\) induction. Combine the pieces at each endpoint by taking the sorted union of their rows in each color, a Littlewood--Richardson constituent of multiplicity one by transposing the Cartan constituent. Condition \eqref{fac:ordering} already puts those rows in partition order. This gives the required constituent on the facet whose first block size is the sum of the left row lengths. Its spectral degree is \(A_R\) by the recursions of Section~\ref{fac:degree}.

\subsection{Specialization at critical short parameters}
\label{fac:critical}

For a real-central graded signed-permutation factor of short parameter \(u>0\) with \(2u\) integral, the finite characters of the irreducible tempered representations, after the common full-sign twist, form a nonnegative unitriangular matrix indexed by the finite types. This is the generalized Springer character matrix. The identification at ratio \(u\) is given by \cite[proof of Theorem 4.12]{Kato} and \cite[Theorems 1.17 and 1.21]{LusztigCuspidalIII}. In the Springer character matrix the same-orbit block is the identity, and the other types lie on strictly larger orbits in the closure order, by \cite[Theorems 3.1 and 3.5]{Kato}. The same statement for a negative short parameter follows by the short-sign twist.

At \(u=0\) in rank \(r\geq2\), the graded algebra is the equal-parameter type \(D_r\) graded algebra crossed with the order-two outer action. In the graded Bernstein presentation the short reflection now acts on the polynomial algebra by conjugation without a correction term, and conjugating the long reflection at the end of the chain gives the second fork reflection of \(D_r\). Here \(D_2=A_1\times A_1\). For the type \(D_r\) factor use the tempered classification in the ordinary Springer series, namely the series for the torus cuspidal datum \cite[Theorems~1.17 and~1.21]{LusztigCuspidalIII}. Its character matrix has the same unitriangularity by \cite[Theorems~3.1 and~3.5]{Kato}. The outer involution preserves the orbit closure order and acts on the canonical labels by transport of Springer fibers and their local systems. Clifford theory for the order-two group transports this matrix to a unitriangular matrix of type \(B_r\). A pair of exchanged type \(D_r\) modules induces to one simple module and their canonical types induce to one simple finite type, with multiplicity one. A fixed module has two extensions. Its canonical finite type has multiplicity one on the \(D_r\) subgroup, so its isotypic space is preserved by the outside involution and affords one extension of that type. Twisting by the quotient sign interchanges the two extensions of the module and also the two extensions of its canonical type. The other types in either case come from strictly larger orbits. This gives each type \(B_r\) label once, including the labels obtained from the very-even pair of type \(D_r\). In rank one the zero-parameter graded algebra is \(\mathbb C[x]\rtimes\{\pm1\}\), with the involution sending \(x\) to \(-x\). Real-central temperedness forces the real eigenvalue of \(x\) to be zero, since the two opposite eigenvalues would otherwise violate the tempered inequalities. At zero the two simple modules have the two one-dimensional finite labels. The rank-zero assertion is the one-dimensional trivial case.

Fix a critical short parameter \(u\) and one adjacent open chamber. Index the complete lists of irreducible real-central tempered modules in the chamber and at \(u\) by their canonical finite types. In the two matrices \(U,V\), an entry is the multiplicity of the column's finite type in the row's module. These matrices are nonnegative and unitriangular in their respective label orders.

For \(u\geq0\), realize the generic graded factors on the positive phase of affine algebras with both endpoint weights equal to the varying short parameter, taking the positive chamber when \(u=0\). Fix the numerical base greater than one. The normalized affine simple generators are self-adjoint in the tempered representations, and their two possible eigenvalues stay bounded as the weights converge. Thus, for each generic label, the generator matrices in orthonormal bases converge simultaneously along a subsequence. The defining relations persist in the limit. The Bernstein elements are products of standard generators and their inverses, which also converge because the generator eigenvalues stay bounded away from zero. The tempered inequalities on eigenvalue moduli of dominant translations persist, and the limiting central character is real by continuity of the eigenvalues. The limit is unitary and splits into real-central tempered simples at \(u\). Ranks of the finite primitive central idempotents are preserved. By the scaling identification, the same finite-character identity holds on the graded side. For \(u<0\), or the negative chamber adjacent to zero, apply the short-sign twist.

Let \(T\) record the multiplicities of the critical irreducibles in these limits, with rows indexed by generic modules and columns by critical modules. Then \(U=TV\). In the label order of \(U\), the nonnegative entries of \(T\) have triangular support because \(V\) has diagonal entries one. Both \(U\) and \(V\) have determinant one, as simultaneous permutations of their rows and columns preserve the determinant. Therefore \(T\) has determinant one and each of its nonnegative integral diagonal entries is one. This shows that from either adjacent chamber the generic factor with the prescribed critical label has a limit containing that critical factor. The generic factor's central character is scalar on every central Bernstein element. The continuity of those elements therefore gives the same limiting central character on all summands. The box exponents and balanced strings of the chosen generic label have the same limits along any approach in that chamber.

\begin{proof}[Proof of Proposition~\ref{prop:facets}]
For \(b,c>0\), perturb the two phase centers independently in the region \(m>|d|\). At a critical center choose the factor with the prescribed canonical label from an adjacent chamber. At a noncritical center keep its label in its chamber. Keep all other phase factors fixed, and take \(b,c,b+c,b-c\) nonintegral along the perturbation. This includes \(b=c\), where the negative phase uses the short-parameter-zero argument. At \(c=0\) the two centers coincide at \(b/2\). If this is critical, take \((b+\epsilon/2,\epsilon)\) with small \(\epsilon>0\), putting the positive phase in the upper adjacent chamber and the negative phase in the lower one. If it is noncritical, keep both centers in the same chamber. At the target \(c=0\) the affine endpoint label is one, so the scaling and finite restriction formulas still apply.

Pass to a subsequence on which the attaining facet type and the branching choices are fixed. The branching calculation uses the same canonical finite types of the prescribed target factors and the same type \(A\) strings, so it gives that facet type in the prescribed irreducible representation. Formula \eqref{fac:symbol} is continuous in the endpoint weights, and \eqref{fac:root-degree} is continuous in the weights and exponents. The limiting equality gives the required degree after multiplication by \(a\).
\end{proof}

\section{The zero endpoint and type \texorpdfstring{$\widetilde B_n$}{B-tilde}}
\label{ab:section}

Fix $n\geq3$. Let $W^0$ be the affine Coxeter group of type
$\widetilde C_n$, with generators $s_0,\ldots,s_n$ in path
order. Let $H^0$ be its Hecke algebra with weight zero at $s_0$,
weight $b$ at $s_n$, and weight $a$ at all other generators.
This is the specialization $c=0$ of the $\widetilde C_n$ datum.
Write $W$ and $H$ for the group and algebra of type $\widetilde B_n$.
The fork generators $t_0,t_1$ are adjacent to $t_2$, followed by
the chain $t_2,\ldots,t_n$ with an edge of order four at the last
pair. The weights are $a$ at $t_0,\ldots,t_{n-1}$ and $b$ at $t_n$.
A superscript $0$ distinguishes the standard basis and the
coefficient-of-identity trace of $H^0$.

\begin{lemma}
\label{ab:crossed}
The assignments
\[
t_0=s_0s_1s_0,\qquad t_i=s_i\quad(1\leq i\leq n).
\]
embed $W$ in $W^0$ as an index-two subgroup. Let $\gamma$ be the
diagram automorphism interchanging $t_0$ and $t_1$ and fixing
$t_2,\ldots,t_n$, acting on $H$ by permuting the normalized generators.
Setting $U=N^0_{s_0}$ gives
\[
H^0=H\rtimes\langle U\rangle,\qquad
U^2=1,\qquad UhU=\gamma(h)\quad(h\in H).
\]
Under this embedding, $N_x=N_x^0$ and $N_xU=N_{xs_0}^0$ for $x\in W$.
In particular, $\tau^0|_H=\tau$ and $\tau^0(HU)=0$.
\end{lemma}

\begin{proof}
On $\mathbb R^n$ take the $\widetilde C_n$ alcove
$1/2>x_1>\cdots>x_n>0$. Its walls give $s_0$ at $x_1=1/2$,
$s_i$ at $x_i=x_{i+1}$ for $1\leq i<n$, and $s_n$ at $x_n=0$.
The $s_0$-walls are the planes $x_i\in\mathbb Z+1/2$. Removing them gives
the $\widetilde B_n$ arrangement. The union of the two adjacent
$\widetilde C_n$ alcoves across the $s_0$ wall, with the intervening
open facet included, is the $\widetilde B_n$ alcove. Its fork
walls are $x_1=x_2$ and $x_1+x_2=1$, with reflections $s_1$ and
$s_0s_1s_0$. Its reflection
group is the kernel of the character of $W^0$ that sends $s_0$ to
$-1$ and $s_1,\ldots,s_n$ to $1$. In the affine permutation
realization this character is the parity of the sum of the
translation coordinates.

In $H^0$ the relation for $U$ is $U^2=1$. Conjugation by $U$
exchanges $U N^0_{s_1}U$ and $N^0_{s_1}$ and fixes
$N^0_{s_i}$ for $2\leq i\leq n$. The order-four braid relation for $s_0,s_1$
becomes the commutation of the fork generators. The other braid
relations for the fork follow by conjugating those for $s_1$.
Conversely these relations and the action of $U$ give the
$\widetilde C_n$ relations. The quadratic relations have the
stated weights, so the maps on generators yield the crossed product.

To check the basis, expand a reduced $W$ expression by replacing
each $t_0$ by $s_0s_1s_0$. Its total weight equals the weighted
length of its element in $W^0$ because the separating positive-weight
walls are precisely the separating walls of the larger alcoves.
The Coxeter deletion process reduces this expression by braid moves
and removal of adjacent equal generators. The braid moves preserve
weight and each removal of a positive-weight generator would lower
the total weight. Hence all removals have weight zero, for which
$U^2=1$ holds in the Hecke algebra. Appending $s_0$ leaves the
weighted length unchanged because the two resulting alcoves are
adjacent across a zero-weight wall. The same argument gives
$N_xU=N^0_{xs_0}$. The trace assertions follow from these basis
identities.
\end{proof}

The common finite Weyl group $W_0$ is the group of signed permutations
on $n$ coordinates. The translation lattice of $H$ is the index-two
sublattice of the translation lattice $\mathbb Z^n$ of $H^0$ given by
\[
Q(C_n)=\left\{x\in\mathbb Z^n:\sum_{i=1}^n x_i\text{ is even}\right\}.
\]
The Bernstein elements of $H$ are those of $H^0$ indexed by this
sublattice. For a dominant lattice element the Bernstein element is
the standard basis element of its translation, so the equality follows
from Lemma~\ref{ab:crossed}. Every lattice element is a difference of
dominant ones, and the Bernstein group law extends the equality. The center of $H$ is
therefore contained in the center of $H^0$.

\begin{proposition}
\label{ab:facet}
Every irreducible tempered representation of $H$ has a constituent
of the same spectral degree on a finite standard parabolic Hecke
subalgebra. Its spectral level is \eqref{eq:root-degree} at $c=0$,
where $R=(R_1,\ldots,R_n)$ is obtained from the moduli $v^{2R_i}$
of a lift of a central torus character to the torus of $H^0$.
\end{proposition}

\begin{proof}
The two lifts differ by the character $x\mapsto(-1)^{\sum_i x_i}$
of $\mathbb Z^n$, which simultaneously changes the signs of the
torus coordinates. Thus their real exponent vectors agree. The
term for $2e_i$ in the reduced datum is $K_b(2R_i)=2K_{b/2}(R_i)$,
the sum of the two endpoint terms at $c=0$. The other terms of
\eqref{eq:root-degree} agree.

By Lemma~\ref{ab:crossed}, induction and restriction for this
crossed product preserve temperedness. Indeed, the regular
representation of $H^0$ restricts to two copies of the regular
representation of $H$, up to the automorphism $\gamma$, and is
itself induced from the regular representation of $H$. These
identifications extend induction and restriction to the reduced
$C^*$-algebras. For each irreducible tempered representation
$\rho$ of $H$ one can therefore choose an irreducible tempered
representation $\pi$ of $H^0$ above $\rho$. Its restriction is
$\rho$ if $\rho$ is $\gamma$-invariant and is
$\rho\oplus\gamma(\rho)$ otherwise. Since the center of $H$ lies in
the center of $H^0$, all constituents in the restriction have the
same central character on $H$. The finite-facet attainment statement of
Proposition~\ref{prop:facets} at the actual numerical endpoint
$v^{2c}=1$ gives a finite-facet constituent of $\pi$ of degree
$A_R$.

For $0\le k\le n$, let $F_k$ be the finite subgroup of $W^0$
obtained by deleting $s_k$. For $k=0$ it is the finite type-$B_n$
subgroup generated by $t_1,\ldots,t_n$ and lies in $W$.
For $k=1$ it is $\langle s_0\rangle\times B_{n-1}$ and its
intersection with $W$ is the standard subgroup generated by
$t_2,\ldots,t_n$, contained in either fork facet. For $k\geq2$ it is
$B_k\times B_{n-k}$, where $B_0$ means the trivial group. The
first factor acts on the first $k$ coordinates as the signed
permutation group centered at $(1/2,\ldots,1/2)$ in that block.
Its translation parity is the parity of the number of sign
changes, so its intersection with $W$ is the type-$D_k$ group
generated by $t_0,\ldots,t_{k-1}$. Thus for $k\geq2$ the
intersection $F_k\cap W$ is the standard parabolic obtained
by deleting $t_k$. Here $D_2=A_1\times A_1$ and $D_3=A_3$.
Conjugation by $U$ fixes the intersections for $k>0$ and sends
the intersection for $k=0$ to the other standard fork facet.

The inclusion at each intersection preserves the standard trace.
For $k>0$ the finite algebra of $F_k$ is a crossed product of the
intersection algebra by $\langle U\rangle$. Let $\sigma$ be a simple
type of the larger algebra and $\eta$ a simple type in its restriction.
Over a splitting field of characteristic zero, Clifford theory gives
one simple $\sigma$ above an orbit of two inequivalent types $\eta$ and
$\gamma(\eta)$, with both restriction multiplicities one. Comparing
the coefficient of the character of $\eta$ in the restricted trace
gives $s_\sigma^{-1}=s_\eta^{-1}$. For an invariant $\eta$ there are
two extensions, each of restriction multiplicity one. Their reciprocal
Schur elements sum to $s_\eta^{-1}$. They are equal because the
quotient sign interchanges the extensions and preserves the trace.
Thus $s_\sigma=2s_\eta$ in this case. The algebras agree for $k=0$,
so in every case the finite spectral degree is preserved.

Choose $\sigma$ to be an attaining constituent of $\pi$ on
$F_k$. At least one constituent of its restriction to $F_k\cap W$
occurs in the restriction of $\rho$ or of $\gamma(\rho)$. In
the latter case conjugate this constituent and the intersection
by $\gamma$. This gives a constituent on a standard finite
parabolic of $H$ in the restriction of the prescribed $\rho$.
Its spectral degree is $A_R$ in either case. For integral $a,b$,
this degree is integral by the type $B$ symbol formula for the
original constituent on $F_k$, with endpoint weights $0,b$.
\end{proof}

The $\widetilde B_n$ application of
Proposition~\ref{prop:leading} uses the induction tori and
intertwiners for the reduced datum $R_0=C_n$, $X=Q(C_n)$.
The stabilizer commutant is described by
\cite[Theorem~5.5]{DelormeOpdam}, and \cite[Proposition~6.8]{DelormeOpdam}
gives the groupoid comparison for this datum. The projected
semisimple lattice can be seen by subtracting each type-$A$
block's mean from its coordinates and retaining the tail
coordinates. Applied to $\mathbb Z^n$ this gives the product
of the type-$A$ weight lattices and the weight lattice
$\mathbb Z^\ell$ of the type-$C_\ell$ tail, where $\ell$ is
the tail size. Lifts to $\mathbb Z^n$ of a point of this product
differ by adding an integer constant to each type-$A$ block.
If a block size is odd, one such shift changes the total parity
and every point has a lift to $Q(C_n)$. If all block sizes are
even, parity is well defined on the product lattice and the
projected lattice from $Q(C_n)$ is its index-two kernel.
When there is at least one type-$A$ block, the order-two
character of this product lattice trivial on the kernel is
nontrivial on an even-sized block. On that block it is the
nontrivial quadratic twist of the Steinberg torsion label,
which acts freely on the set of such labels. The resulting
groupoid comparison is precisely that of
\cite[Proposition~6.8]{DelormeOpdam}. For the full Levi there
are no type-$A$ blocks, the unramified torus is a point, and
the stabilizer description is the discrete-series block itself.
In every case the compact model and the generalized Bernstein
weights use the actual projected lattice and the unramified
quotient of $Q(C_n)$. The normalized
relative density on each torus has a Laurent polynomial limit
as used in Proposition~\ref{prop:leading}. In fact its root
factors, after restricting to the torus, have the form
$1-\zeta v^d z^\nu$ and their conjugates, where $z^\nu$ is a
torus character, $d$ is a real exponent and $|\zeta|=1$.
Nonstationary factors have uniform normalized limits. A stationary
denominator is a product of primitive Laurent binomials. Real
analyticity of the exact density on the compact torus cancels
each such factor because the compact points of every component
of its divisor are Zariski dense
\cite[Theorem~3.25 and Proposition~3.27]{Opdam}. After cancellation
the normalized density converges uniformly. The proof of
Proposition~\ref{prop:leading}, using the finite Bernstein
expansion and the actual stabilizer action, now gives the full
equivariant Laurent polynomial range for $H$. In applying its
central cutoff construction one chooses the integral multiples
of the dual real exponents in $Q(C_n)$. This is a full-rank
lattice, so the choice is possible. Proposition~\ref{ab:facet}
gives a same-degree finite source in every unitary stabilizer
block. Hence the ordinary ideal generation and the canonical
filtration in Proposition~\ref{prop:kl-filtration} apply to $H$.

The trace used for the signed-unit argument can be computed by
the Plancherel formula of $H^0$. To see its compatibility with
the leading product of $H$, restrict all the compact families
of $H^0$ to $H$. The spectral level of every constituent is
the level of the family by Proposition~\ref{ab:facet}.
For a compact family $\pi^0_{\alpha,v,z}$ of $H^0$ write
$\mu^0_{\alpha,v}$ for its Plancherel measure on the family
torus. Lemma~\ref{ab:crossed} gives the exact identity
\[
 \tau(h)=\sum_\alpha\int
     \operatorname{Tr}(\pi^0_{\alpha,v,z}(h))\,
     d\mu^0_{\alpha,v}(z)\qquad (h\in H).
\]
After normalizing the matrices by $v^{-A_R}$ and the measures
by $v^{2A_R}$, its two-factor limit gives an isometry on the
orthonormal basis indexed by $W$. The integral spectral projections in Proposition~\ref{prop:leading}
act on each restricted fiber by the corresponding scalar cutoff.
Indeed the central Bernstein elements act on each fiber by its central
character on $H$, and the polynomial iteration defining the projections
then selects the real exponent orbit. We now identify the product under
the isometry. For fixed
$x,y\in W$ the leading product column is the constant term of
the normalized multiplication of $N_x$ on $N_y$ from
Proposition~\ref{prop:leading}. The three-factor Plancherel
formula identifies its image with the orthogonal projection of
the pointwise product onto the closed image of the isometry.
The norm of the column converges in the standard basis Hilbert
space by the operator-norm convergence of that normalized
multiplication. The four-factor Plancherel formula identifies
the limit of the squared norms with the squared norm of the
pointwise product itself. Equality of these norms places the
product in the image. For the unit, apply \(P_+(v)\) from
Proposition~\ref{prop:leading} to \(N_1\). In the restricted families
this gives \(v^{A_R}\) times the identity matrix. Its squared norm
tends to the sum over the families of the integrals of their
dimensions against the limiting measures. Pairing with each \(N_w\)
shows that the image of its constant coefficient is the orthogonal
projection of the family identities onto the closed image of the
isometry. Since the squared norms agree, this projection is the
family identity itself.

\section{The original affine Kazhdan--Lusztig filtration}\label{sec:affine-kl}

For a finite standard parabolic let \(s_\sigma(v)\) be the Schur element of its simple character \(\sigma\) for the standard trace. Thus the coefficient of that character in the trace is \(s_\sigma(v)^{-1}\). Its positive-canonical spectral degree is \(A(\sigma)=\frac12\deg_v s_\sigma(v)\). The finite spectral description in Lemma~\ref{lem:finite-spectral} identifies each finite \(a\)-level with the corresponding sum of generic matrix blocks. On a block of degree \(A(\sigma)\), convergence of its normalized matrices to zero for an element and its adjoint implies convergence to zero in any unitary model. Indeed the squared Hilbert--Schmidt norm there is the character of the product with its adjoint, computed also as the trace of the product of the two normalized balanced matrices. The required finite parabolic theorems follow from Theorem~\ref{thm:finite-b} and the equal-parameter theory \cite[\S15]{Lusztig}. Indeed the factors in \(\widetilde C_n\) are of types \(A\) and \(B\), and those in \(\widetilde B_n\) can also be of type \(D\), with equal parameters on each \(D\) factor. The product argument is Lemma~\ref{fin:products}.

Let \(\pi_{\alpha,v,z}\) have degree \(A=A_R\) and fix a finite standard parabolic \(W_I\). Every constituent \(\sigma\) of its restriction satisfies \(A(\sigma)\leq A\). To see this, finite Schur orthogonality shows that in an orthonormal basis
\[
 \sum_{w\in W_I}\|\sigma(N_w)\|_{\rm HS}^2=(\dim\sigma)^2 s_\sigma(v),
\]
where \(\|\cdot\|_{\rm HS}\) is the Hilbert--Schmidt norm. The compact matrix bound for each of the finitely many \(N_w\) gives the inequality. This applies at every unitary point and to every constituent of the induced representation because the representation is unitary and the orthogonal projections onto its constituents have norm one. The finite-facet attainment results show that every prescribed irreducible tempered component has such a finite constituent with \(A(\sigma)=A\). In particular all spectral degrees are integers. We use these witnesses to generate the whole degree-\(A\) polynomial algebra by finite cell units.

\begin{lemma}\label{lem:fullness}
In the degree-\(A\) summand of \(J_{\mathbb C}=\mathbb C\otimes_{\mathbb Z}J\), the ordinary two-sided ideals generated by the images of the asymptotic unit elements of all finite source cells of intrinsic degree \(A\) sum to the whole summand.
\end{lemma}

\begin{proof}
For a finite source cell \(\mathfrak c\) of degree \(A\) and a family of degree \(A\), its lower boundary has intrinsic degree \(>A\), by finite P4 and P11, and hence acts by zero. Its normalized leading action defines a homomorphism from its finite asymptotic algebra to \(\mathcal B_\alpha\). On restriction to the finite parabolic, a simple \(\sigma\) with \(A(\sigma)<A\) has zero leading action at degree \(A\). The finite asymptotic algebra of degree \(A\) is the sum of its two-sided cell ideals by finite P8. Each of its simple matrix blocks belongs to exactly one of those ideals, so the unit of a finite cell acts as the identity on that cell's blocks and as zero on the others. On a constituent of degree \(A\), the normalized lift of that unit (the same linear combination of \(v^{-A}C_w\)) converges to the indicated operator in norm. To see this, subtract the indicated scalar operator and apply the character formula for the squared norm to the difference. The lift is self-adjoint by finite P6, and its balanced limit is given by Lemma~\ref{lem:finite-spectral}. The unit image \(E_{\mathfrak c}(z)\) is therefore a Laurent polynomial idempotent. Its action is nonzero on an irreducible tempered component containing an attaining \(\sigma\).

At a unitary point \(z\), let \(G_z\) be the subgroup of \(G_\alpha\) fixing \(z\). The exact and limiting intertwiners determine continuous projective representations of \(G_z\) for large \(v\) including the limit. Divide each matrix by a continuous \(d_\alpha\)-th root of its determinant, with the roots chosen continuously up to the limit. The resulting cocycle has values in the finite group of \(d_\alpha\)-th roots of unity, by taking determinants in the projective multiplication law. It is constant. The normalized matrices thus represent a fixed finite central extension of \(G_z\), with isotypic projectors of constant ranks. The exact stabilizer theorem identifies its active blocks with the irreducible tempered components. The exact isotypic projectors commute with the finite parabolic central idempotents, since the intertwiners at \(z\) commute with the Hecke action. These central idempotents are rational in the parameter and continuous on the interval of large \(v\). The ranks of their products with the exact isotypic projectors are constant on this interval. A nonzero product means that the associated tempered constituent contains the corresponding finite simple. Choose an attaining simple for that constituent and use its source cell. The rank of the source unit on that isotypic space is positive in the limit: the normalized lift differs in norm by \(o(1)\) from the sum of the finite central idempotents for the simple blocks of the source cell, by the preceding norm calculation. The isotypic projector itself converges to its limiting projector. Their limiting product has positive rank, since the exact orthogonal projection products have positive constant rank. This proves coverage of every simple block of \(\operatorname{Mat}_{d_\alpha}(\mathbb C)^{G_z}\) on the unitary torus.

We extend this statement to all complex points of \(T_\alpha\). For a subgroup \(K\leq G_\alpha\), each connected component of its fixed locus is a translate of a subtorus with dense unitary points. In fact write a point as \(z_0\exp(x)\) with \(z_0\) unitary and \(x\) a real logarithmic vector. The affine monomial fixed equations separate into equations for \(z_0\) and linear equations for \(x\). Thus \(z_0\exp(tx)\) stays fixed for \(0\leq t\leq1\), and the unitary points are Zariski dense in the component. If a point has exact stabilizer \(K\), removing the other fixed loci leaves a nonempty Zariski-open set in its component and still leaves dense unitary points.

On such a component adjoin \(d_\alpha\)-th roots of the invertible Laurent functions \(\det U_g(z)\), \(g\in K\). This gives a finite torus cover, possibly disconnected. Each component has dense unitary points since the root equations are monomial and the determinant values at unitary points have modulus one. On a connected component of the cover the determinant-normalized cocycle is constant. Each finite-group isotypic projector is regular there. Its product with \(E_{\mathfrak c}\) is again an idempotent because the source image commutes with the stabilizer. Its trace is an integer-valued regular function and hence constant. A source hitting a given block at a unitary point of exact stabilizer \(K\) thus hits the same block throughout the component of the cover. This proves the required coverage at every complex point.

For each family, write \(R_\alpha=\mathbb C[T_\alpha]\) and \(Z_\alpha=R_\alpha^{G_\alpha}\). Evaluation at \(z\) maps \(\mathcal B_\alpha\) onto \(\operatorname{Mat}_{d_\alpha}(\mathbb C)^{G_z}\), by interpolation on the finite orbit of \(z\) followed by averaging. The algebra \(\mathcal B_\alpha\) is finite over \(Z_\alpha\). For the maximal ideal \(\mathfrak m\) of \(Z_\alpha\) corresponding to the orbit, averaging commutes with reduction modulo \(\mathfrak m\): the average of \(\sum_i a_i M_i\), with \(a_i\in\mathfrak m\), is \(\sum_i a_i\) times the respective averages of \(M_i\). The fiber is therefore the invariant matrix algebra over \(R_\alpha/\mathfrak mR_\alpha\). This ring is Artinian and has the orbit as its support, since invariant functions separate finite orbits by interpolation and averaging. Its quotient by its nilradical is the product of the residue fields on the orbit. Evaluation on those residue fields is equivariant. Its kernel in the fiber is nilpotent, since a product of sufficiently many matrices with entries in the nilradical is zero. Every simple fiber module therefore factors through the evaluated stabilizer algebra. If the ideal generated by the source idempotents were proper, the quotient would be a nonzero finite \(Z_\alpha\)-module. Localization at a maximal ideal in its support and Nakayama's lemma give a nonzero quotient fiber. That finite-dimensional algebra has a simple module, on which all source idempotents vanish. This contradicts the coverage. The same conclusion holds for the finite direct sum of all the families at degree \(A\), since its central family identities belong to that algebra.
\end{proof}

\begin{proposition}\label{prop:kl-filtration}
For each spectral degree \(A\), the span of \(C_w\) with \(w\in\bigcup_{B\geq A}S_B\) is an original two-sided ideal. Every family of degree below \(A\) annihilates this ideal for sufficiently large real \(v\). On the quotient of consecutive ideals, the left and right actions commute with independent parameters. Moreover \(a(w)=A\) for \(w\in S_A\), and the actual degree-\(A\) product of original basis vectors is the product of the corresponding leading algebra of Proposition~\ref{prop:leading}.
\end{proposition}

\begin{proof}
Descend through the finite list of degrees. Assume the ideal for levels \(>A\) has been constructed, with exact annihilation by all families of degrees \(\leq A\). At the largest degree this ideal is zero. In the quotient, take the positive form given by the truncated Plancherel integral over the remaining families. On any fixed finite set of original surviving \(C_w\) its Gram matrix tends to the identity, because the leading Fourier image of each such vector has support in the remaining levels. This uses the degree-zero triangular transition between leading standard and canonical vectors.

For fixed \(x,y\), on a family of degree \(B\leq A\) the product matrix has norm \(O(v^{2B})\) uniformly on the compact torus. Its squared norm integrated against the family measure is \(O(v^{4B}v^{-2B})=O(v^{2B})\). Summing gives \(O(v^{2A})\) for the squared norm of the quotient product. The product has finite original support. The Gram limit on that support forces every coefficient of this product in the quotient to have degree at most \(A\). For a surviving index \(z\), the coefficient at degree \(A\) is
\[
 [v^A]h_{x,y,z}
   =\sum_{\alpha:\,A_R=A}\int_{T_{\alpha,u}}
       {\rm Tr}\bigl(c_{\alpha,x}(\xi)c_{\alpha,y}(\xi)c_{\alpha,z}(\xi)^*\bigr)\,
                      m_{\alpha,0}(\xi)\,d\xi .
\]
Indeed one divides the original finite-coordinate expansion by \(v^A\) before taking the limit, so the Gram off-diagonal terms vanish. In the trace pairing of the product with \(C_z\) on a family of degree \(B\), the three matrices contribute at most \(v^{3B}\), the measure contributes \(v^{-2B}\), and the division by \(v^A\) leaves a factor \(v^{B-A}\). Thus the families of smaller degree have zero limit. By the coordinate cutoffs the right side can be nonzero only when \(x,y,z\in S_A\).

For \(p\) in any finite standard parabolic, its leading family matrix can be nonzero only at degree \(a_I(p)\), its intrinsic finite \(a\)-value. In the finite orthogonal decomposition of a restriction, only a constituent with \(A(\sigma)=A_R\) can contribute at degree \(A_R\). In such a constituent the finite leading matrices on \(N_p\), equivalently \(C_p\), vanish unless its degree equals \(a_I(p)\), by the finite spectral description. The corresponding leading matrix for the adjoint also vanishes, since \(a_I(p^{-1})=a_I(p)\) by finite P14. The squared-norm character formula above gives the vanishing in the compact unitary model. The total Fourier norm of \(p\) is one, so it belongs to \(S_{a_I(p)}\).

For a finite source cell of intrinsic degree \(A\), its strictly lower source cells annihilate all remaining families, by their intrinsic degree and the finite restriction bound. Their original indices therefore lie in the higher ideal. The source cell survives in the quotient, by the preceding paragraph. Lemma~\ref{lem:double-induction} gives a constant source image \(V_I\) with commuting independent actions. It annihilates the smaller families exactly. In fact the entire source cell acts by zero there, since the restriction contains only finite characters of smaller degree. A constant vector in the remaining quotient that annihilates the smaller families has no coordinates in their levels, by its leading Fourier image. It follows that \(V_I\) is contained in the constant span of \(S_A\).

The source image contains the finite cell unit and is stable under both original actions by Lemma~\ref{lem:double-induction}. Its span is constant in the parameter, so each Laurent coefficient of either action preserves it. In particular the coefficient formula shows stability under multiplication on both sides by the degree-\(A\) leading algebra. Lemma~\ref{lem:fullness} shows that the sum of these images after complexification is the whole span of \(S_A\). All columns defining these images have integer coordinates. Thus over \(\mathbb Q\) their sum is already the coordinate space, as follows by extending the quotient by this sum to \(\mathbb C\). The rational invariance implies integral coordinate invariance because the original Hecke action has integral Laurent coefficients. Independent-parameter commutation holds on the entire layer, since it holds on each summand of a spanning sum. Exact lower annihilation passes to each original \(C_w\) in that layer. This proves the induction.

For \(w\in S_A\), the quotient bound gives \(a(w)\leq A\). The degree-\(A\) coefficient formula and multiplication by the unit of that leading level show that some coefficient with output \(w\) attains degree \(A\). Thus \(a(w)=A\) and the asserted product follows.
\end{proof}

\section{The signed units}
\label{du:section}

In the trace calculation for $\widetilde C_n$ use its own
Plancherel families. For $\widetilde B_n$ use the restricted
families of $H^0$ in Section~\ref{ab:section}. Thus in this
section the family algebras used in the trace always come from
the $\widetilde C_n$ datum, with $c>0$ or $c=0$.

\subsection{Integral characteristic polynomials}

Fix one compact induction family $\pi_{v,z}$ with Levi
discrete-series representation $\delta_v$, where $z$ varies
in its unramified torus. In the $\widetilde C_n$ datum a
finite standard Levi consists of type-$A$ blocks and a
possibly empty type-$B$ tail in the finite root system.
The semisimple Hecke algebra is a product of the extended
type-$A$ algebras on the weight lattices and the nonextended
affine-$C$ tail. By \cite[Proposition~6.5]{DelormeOpdam},
the finite torus twisting group acts freely on the type-$A$
discrete series and trivially on the tail. We choose the real
Steinberg representation on each type-$A$ factor and absorb
its torsion twists into $z$. These representatives have
rational characters in the parameter. The parameter value
$v^{2c}=1$ is positive and the same Levi description applies.

We first verify rationality for the tail. Work in the field
$\mathbb Q(v^{1/e})$ for a positive integer $e$ clearing the
residual exponents. For a discrete series of the nonextended
affine-$C$ tail the residual coordinates are signed powers
of $v^{1/e}$, by the signed residual string description of
\cite[Theorem~1.1 and Section~4.2.1]{CiubotaruOpdam}.
This description applies to the discrete series surviving
at the specified weights, including $c=0$. The joint
Bernstein weights lie in the Weyl orbit of this central
character and hence also in the field. To see directly why the residual phases are signs at a specialized ray, the pole roots of a point residual coset span the full rank \cite[Theorem~2.38 and proof of Proposition~2.56]{OpdamSolleveld}. In the standard torus coordinates \(x_i\), their equations have the forms \(x_i x_j^{\pm1}=v^k\) and \(x_i=\pm v^k\) for integer exponents \(k\). For the unitary phases, regard the two-coordinate equations as edges joining equal or inverse phases. A connected component with a one-coordinate equation has all phases equal to signs. In a component without one, every phase is the phase of one chosen coordinate or its inverse. Unless a cycle identifies that phase with its inverse, one complex parameter varies freely, contradicting full rank. Thus in this component also every phase is a sign. Galois conjugation
fixes the joint weights. The ranks determining their
generalized weight multiplicities are unchanged by
conjugation. These ranks and the simplicity of the
algebraic branches persist at all sufficiently large
regular specializations, by the finite central quotient
construction in Section~\ref{sec:spectral}. The strict
Casselman inequalities therefore hold for the specialized
conjugate, so it too is a discrete series.

Every finite parabolic of the tail has split Hecke algebra
over $\mathbb Q(v^{1/e})$. In the cyclotomic presentation,
the split semisimplicity criterion
\cite[Theorem~4.2]{ChlouverakiJacon} uses quantum integers
at $v^{2a}$ and cross factors of the form $1+v^j$,
with $j\in\mathbb Z$. These factors are nonzero, including
when an endpoint weight is zero. The finite simple
multiplicities are therefore Galois invariant. For a face $f$ of the closed
fundamental alcove, denote by $m_f(\delta,\sigma)$ the
multiplicity of the finite simple $\sigma$ on restriction to
the Hecke algebra of the stabilizer of $f$. For this
nonextended datum the finite-face formula for the
Euler--Poincar\'e pairing gives
\[
\operatorname{EP}(\delta,\delta')
 =\sum_{f}(-1)^{\dim f}
   \sum_{\sigma}m_f(\delta,\sigma)m_f(\delta',\sigma)
.
\]
This is the specialization of \cite[Equations~(57)--(58)]{OpdamSolleveld}
to the nonextended datum. The sum is over all faces, including the
alcove itself.
The group of length-zero elements is trivial for this datum.
Taking $\delta'$ to be a Galois conjugate gives the
self-pairing of $\delta$, which is one. Distinct discrete
series are orthogonal
\cite[Corollary~2.34]{OpdamSolleveld}, so the conjugate has
the same character. Thus $\delta_v$ has character over
$\mathbb Q(v^{1/e})$. Enlarging $e$ will also allow the
monomial $v^{-A_R}$.

Let $P$ denote the finite Levi simple roots and $W_P$ its
finite Weyl group. In the Bernstein lattice $X$ the
unramified quotient is $X/(X\cap\mathbb RP)$, and the
projected semisimple lattice is
$X/(X\cap(\mathbb RP^\vee)^\perp)$. For $x\in X$ write
$\nu(x)$ and $\bar x$ for its respective images. A torus
monomial $z^{\nu(x)}$ means evaluation at the character
$\nu(x)$. The twisted quotient defining parabolic
induction takes the Bernstein basis element $\theta_x N_p$,
for $p\in W_P$, to
$z^{\nu(x)}\theta_{\bar x}N_p$
\cite[Proposition~4.16]{Opdam}. Put
$\mathcal O=\mathbb Z[v^{1/e},v^{-1/e}]$ for the coefficient
ring in this argument. Over $\mathcal O$ the Bernstein
presentation decomposes the ambient algebra as a right
module over the parabolic algebra, with basis $N_d$ for
the minimal representatives $d$ of $W_0/W_P$. The Bernstein
cross-relations lie in this ring because the differences
of lattice monomials in their numerators are divisible
by the corresponding root binomial.
For any fixed standard basis element $N_w$, expand
\[
N_wN_d=\sum_{d',\,x,\,p}a_{d',d,x,p}N_{d'}\theta_xN_p,
\qquad a_{d',d,x,p}\in\mathcal O .
\]
This is a finite expansion and its parabolic coefficients
give the compact induction matrix. In particular the
$(d',d)$ entry of its coefficient at $z^\nu$ is
\[
\delta_v\!\left(
  \sum_{\substack{x,p\\\nu(x)=\nu}}
        a_{d',d,x,p}\theta_{\bar x}N_p
\right).
\]
A coefficient matrix is thus the entrywise image under
$\delta_v$ of a matrix over the integral semisimple
Levi algebra.

Impose the residual central character of $\delta_v$ on this
Levi algebra. The Bernstein lattice algebra is finite over
its Weyl invariants: each of its lattice generators and
its inverse satisfy the monic polynomial given by their
Weyl orbit. The invariant elements take values in
$\mathcal O$ at the chosen signed residual monomials.
The resulting central quotient is consequently finite
over $\mathcal O$, and so is its matrix algebra. The
determinant trick makes every element of that matrix
algebra integral over $\mathcal O$. The eigenvalues of
its image under $\delta_v$ are integral as well. The
characteristic polynomial of the image belongs to
$\mathbb Q(v^{1/e})[T]$: traces of all powers are rational
by character rationality of $\delta_v$, and the Newton
identities give the coefficients. Integral closedness
puts the polynomial in $\mathcal O[T]$.

The compact Gram form is independent of $z$
\cite[Proposition~4.19]{Opdam}. Passing to the
orthonormal compact basis of Section~\ref{sec:spectral}
conjugates every torus coefficient by the same matrix.
For a finite integral Laurent polynomial
$\mathfrak d(z)$, multiplication by $\mathfrak d$ replaces the
coefficient matrices by integral linear combinations.
After the conjugation and multiplication by $v^{-A_R}$,
their characteristic polynomials still belong to
$\mathcal O[T]$. Write
\[
c_w(z)=\lim_{v\to\infty}v^{-A_R}\pi_{v,z}(N_w)
\]
in this orthonormal compact basis. The limit exists uniformly by
Proposition~\ref{prop:leading}. The fixed finite torus
support also gives coefficientwise convergence. For a
Laurent polynomial in $z$, let $[z^\nu]$ denote the
coefficient of its character monomial $z^\nu$, with
absent coefficients equal to zero. Each characteristic
polynomial coefficient has a finite limit and is a
Laurent polynomial in $v^{1/e}$ with integer
coefficients. Its limit is its integer constant term.
We obtain
\begin{equation}
\label{du:spectra}
\det\bigl(TI-[z^\nu](c_w(z)\mathfrak d(z))\bigr)\in\mathbb Z[T].
\end{equation}
For the restricted $H^0$ families, the standard basis
identification of Lemma~\ref{ab:crossed} gives the same
statement for $w\in W$ of type $\widetilde B_n$.

\subsection{The limiting measures}

We compute the stationary factors of the relative
Plancherel density. In the $\widetilde C_n$ lattice
$X=\mathbb Z^n$, let the type-$A$ blocks have sizes
$k_1,\ldots,k_r$ and let the tail have size
$n-\sum_j k_j$. The unramified quotient records the sum
of the lattice coordinates in each block. It therefore
has primitive torus coordinates $z_1,\ldots,z_r$.
The coordinates of the real Steinberg factor on a
block of size $k_j$ are $z_jv^u$, with
\[
u\in S_{k_j},\qquad
S_k=\{a(k-1-2i):0\le i<k\}.
\]
A tail coordinate is $\varepsilon v^u$ with
$\varepsilon\in\{1,-1\}$ and a fixed real exponent $u$.

Write $x_i$ for the resulting ambient coordinates.
The exact positive Plancherel product, with the Levi
roots removed, has long-root factors
\[
 \frac{|1-x_i x_j^{\pm1}|^2}
      {|1-v^{2a}x_i x_j^{\pm1}|^2},
\]
and doubled short-root factors
\[
 \frac{|1-x_i^2|^2}
      {|1-v^{b+c}x_i|^2\,|1+v^{b-c}x_i|^2},
\]
up to the overall monomial and the tail formal-degree
factor. In the long-root display each choice of sign
denotes one factor, when the corresponding root is
outside the Levi. These are the absolute-square
expressions on the tempered torus in
\cite[Theorem~3.25 and Proposition~3.27]{Opdam}. The
Weyl element that inverts the residual real part and
fixes the unitary part gives the absolute-square
expression from the product of opposite roots.
When $b=c$ the second short denominator is
$|1+x_i|^2$. At $c=0$ the two short denominators
multiply to $|1-v^{2b}x_i^2|^2$.

For a unitary monomial $Z$ set
$D_\varepsilon(Z)=|1-\varepsilon Z|^2$ for
$\varepsilon=\pm1$, and write $D_+,D_-$ for the two signs. The normalized limit of
$|1-\varepsilon v^d Z|^2$ is one when $d\ne0$
after division by $v^{2\max(d,0)}$. For $d=0$
its factor is $D_\varepsilon(Z)$. We count these
stationary factors, with denominator factors counted
negatively.

\begin{itemize}
\item Between two blocks, the ratio-root multiplicity
is $|S_k\cap S_h|-|S_k\cap(S_h-2a)|$ for block sizes
$k,h$. If their parities differ, both intersections
are empty. For equal parity and unequal sizes both
have cardinality $\min(k,h)$, and for $k=h$ the
cardinalities are $k$ and $k-1$. The sum-root
multiplicity is the same by $S_h=-S_h$. Thus the
factor for equal-size blocks $i,j$ is
$D_+(z_i/z_j)D_+(z_i z_j)$.
\item Within one block only sum roots are outside the
type-$A$ Levi. The numerator pairs whose exponents
sum to zero number $\lfloor k/2\rfloor$. The
denominator pairs whose exponents sum to $-2a$
number $\lfloor (k-1)/2\rfloor$. The doubled short
numerator adds one factor $|1-z_j^2|^2$ when $k$ is
odd. Hence the net internal numerator is
$|1-z_j^2|^2=D_+(z_j)D_-(z_j)$. The short
denominators subtract one from the positive and
negative exponents when $b+c\in S_k$ and
$b-c\in S_k$, respectively.
\item A tail coordinate $\varepsilon v^u$ contributes
only at $z_j=\varepsilon$. Counting the sum and
ratio roots gives the signed multiplicity
\[
 2\mathbf 1_{u\in S_k}
 -\mathbf 1_{u+2a\in S_k}
 -\mathbf 1_{u-2a\in S_k},
\]
where $\mathbf 1$ denotes the indicator of the
specified condition. The two numerator tests are
$u,-u\in S_k$ and the two denominator tests are
$u-2a,-u-2a\in S_k$. The displayed form uses
$S_k=-S_k$.
\end{itemize}

Thus, for each size $k$, the short factors
$D_\varepsilon(z_j)$ have a common net exponent on
its size-$k$ blocks. This exponent is nonnegative,
since a negative exponent would give a pole of the
exact density at a generic point of $z_j=\varepsilon$,
contrary to its real analyticity on the compact
tempered torus \cite[Theorem~3.25]{Opdam}.
If the exponent is positive, that divisor lies in the
zero set of the density. A short root supported on
a coordinate of block \(j\) projects to the direction of
the primitive block character \(z_j\) on the unramified
torus. The divisor \(z_j=\varepsilon\) is therefore the
connected translate of the projected root kernel through
any of its points. It is a Plancherel mirror in
\cite[Definition~4.1]{DelormeOpdam}. The relative
$c$-function has a simple pole on a mirror
\cite[Theorem~4.3(iii)]{DelormeOpdam}. This theorem
allows zero label exponents, since the labels in
\cite[\S2]{DelormeOpdam} are arbitrary positive real
numbers. Inverting the unramified character preserves
the divisor $z_j=\varepsilon$. The density is proportional
to the reciprocal of the product of the $c$-function
with its value at that inverted character. Its zero
has order two, which is the order of $D_\varepsilon$.
The exponent is therefore one. At $b=c$ the negative
test is $0\in S_k$. At $c=0$ the tests for the two
signs use the same number $b$ but the divisors
$z_j=1$ and $z_j=-1$ are distinct. The argument on
each divisor is unchanged.

On the blocks of a fixed size, take the product
\[
 \prod_{i<j}(1-z_i^{-1}z_j)(1-z_i^{-1}z_j^{-1}),
\]
where the indices are ordered within that set of
blocks. If there are only positive short factors,
multiply by $\prod_i(1-z_i^{-1})$. If there are
only negative short factors, multiply by
$\prod_i(1+z_i^{-1})$. If both occur, multiply by
$\prod_i(1-z_i^{-2})$. With neither short factor
use the displayed product alone. These are the
Weyl denominators of the corresponding types
$B$, its simultaneous sign translate, $C$ and
$D$. In the last case with one block the product
is one, and with two blocks it is the product
for $A_1\times A_1$. The Weyl denominator
identity expresses each as the alternating sum
with exponents $w\rho-\rho$, where $\rho$ is half
the sum of the positive roots. These exponents
are integral and distinct by regularity of
$\rho$ in the corresponding root system.
The sign translation also has coefficients
$\pm1$. The sets of coordinates for different
sizes are disjoint, so the product over sizes
has coefficients $\pm1$.

Let $\mathfrak d$ be this product. The normalized
limiting measure on the family is
$\kappa|\mathfrak d|^2\,dz$, where $dz$ is probability
Haar measure and $\kappa>0$ includes the finite
normalization factors and the leading tail
formal degree. If the torus is a point,
$\mathfrak d=1$ and $dz$ is the point mass. The same
measure is used on restricting a family to $H$,
by Lemma~\ref{ab:crossed}.

\subsection{The trace inequality}

\begin{lemma}
\label{du:matrix}
Let $D$ be a complex matrix with characteristic
polynomial in $\mathbb Z[T]$. For the adjoint $D^*$
with respect to any fixed positive Hermitian form,
\[
 \operatorname{Tr}(DD^*)\geq|\operatorname{Tr}D|.
\]
In the equality case $D$ is zero or an orthogonal
projection multiplied by the sign of its nonzero trace.
\end{lemma}

\begin{proof}
In an orthonormal basis Schur triangularization bounds
the squared Hilbert--Schmidt norm below by the sum of
the squared absolute eigenvalues, with equality only
for a normal matrix. Factor the monic characteristic
polynomial into monic irreducibles over $\mathbb Q$,
counting multiplicities. For a factor other than $T$,
let its roots be $\lambda_1,\ldots,\lambda_m$ and put
$S=\sum_i|\lambda_i|^2$. The absolute value of their
product is a nonzero integer by Gauss's lemma.
The arithmetic--geometric mean inequality gives
$S\geq m$, so
\[
 \left|\sum_i\lambda_i\right|\leq\sqrt{mS}\leq S.
\]
The factor $T$ contributes zero. Summing over the
factors gives the inequality. Equality makes all
roots of each nonzero factor equal and of absolute
value one, so that factor is $T-1$ or $T+1$.
Triangle equality makes their signs agree. Normality
then gives the asserted projection.
\end{proof}

\begin{lemma}
\label{du:alternant}
Let $\mathfrak d$ be a nonzero Laurent polynomial with all
nonzero coefficients in $\{1,-1\}$, and let $M(z)$ be
a matrix Laurent polynomial on the same torus.
Suppose every matrix coefficient of $M(z)\mathfrak d(z)$
has characteristic polynomial in $\mathbb Z[T]$.
For a torus-independent positive Hermitian form,
\[
 \int\operatorname{Tr}(MM^*)|\mathfrak d|^2\,dz
 \ \geq\
 \left|\int\operatorname{Tr}(M)|\mathfrak d|^2\,dz\right|.
\]
Equality makes $M$ constant, either zero or an
orthogonal projection multiplied by the sign of the
nonzero integral on the right.
\end{lemma}

\begin{proof}
Write $D_\nu=[z^\nu](M\mathfrak d)$ and
$\varepsilon_\nu=[z^\nu]\mathfrak d$.
Parseval identifies the left side with
$\sum_\nu\operatorname{Tr}(D_\nu D_\nu^*)$ and
the integral inside the absolute value with
$\sum_\nu\varepsilon_\nu\operatorname{Tr}(D_\nu)$.
Apply Lemma~\ref{du:matrix} term by term and use
the triangle inequality. In the equality case
$D_\nu=0$ whenever $\varepsilon_\nu=0$.
For any nonzero scalar entry $f$ of $M$, the
convex hull of the support of $f\mathfrak d$ is the
Minkowski sum of the convex hulls of the supports
of $f$ and $\mathfrak d$. Indeed, leading terms for
each supporting linear functional multiply
without vanishing in the Laurent polynomial
domain. This sum lies in the convex hull of the
support of $\mathfrak d$. Evaluating every linear
functional shows that $f$ has support $\{0\}$.
Hence $M$ is constant. For any \(\nu\) with
\(\varepsilon_\nu\ne0\), the coefficient is
\(D_\nu=\varepsilon_\nu M\). The equality case of
Lemma~\ref{du:matrix} then makes \(M\) zero or a signed
orthogonal projection, with sign that of \(\operatorname{Tr} M\).
The integral of \(|\mathfrak d|^2\) is positive, so the integral
on the right has the same sign.
\end{proof}

\begin{proposition}
\label{du:units}
The integral leading algebra has a finite unit which is
a sum of signed basis elements. The corresponding
signed elements are mutually orthogonal self-adjoint
idempotents. In the original orthonormal basis both
their left and their right multiplication operators
are coordinate projections.
\end{proposition}

\begin{proof}
Use the finite integral unit $e$ from
Proposition~\ref{prop:leading} and write
$e=\sum_w m_w t_w$, where $t_w$ is its leading
basis indexed by $w\in W$. Denote the positive
trace of this algebra by $\tau_J$. Its basis
satisfies $\tau_J(t_wt_y^*)=\delta_{w,y}$.
Since the unit is self-adjoint,
$\tau_J(t_w)=\langle t_w,e\rangle=m_w$.
The Plancherel realization sends each $t_w$
to the family matrices $c_w$. In the
$\widetilde B_n$ case this follows with
the restricted matrices by Section~\ref{ab:section}.
For every family Lemma~\ref{du:alternant}
applies by \eqref{du:spectra} and the computed
density. Multiplying its inequality by $\kappa$
and summing over the families yields
\[
  1=\tau_J(t_wt_w^*)\geq|\tau_J(t_w)|=|m_w|.
\]
The integers $m_w$ are consequently $0$ or $\pm1$.
For $m_w\ne0$, all the inequalities used in the
sum are equalities. Since the masses $\kappa$
are positive, the nonzero projections in the
family matrices have the common sign $m_w$.
Thus $m_wt_w$ is a self-adjoint idempotent.
These finitely many positive projections sum to the
identity. For a vector \(\xi\) in the range of one of them,
the inner product of the sum with \(\xi\) is \(\|\xi\|^2\),
which is already the contribution of that projection.
Each other term is the squared norm of the corresponding
projection of \(\xi\) and therefore vanishes. Thus the
projections are pairwise orthogonal.

The corresponding left and right multiplication
operators are orthogonal projections with
integer matrix entries. For such a projection
$P$ the diagonal entry $P_{ii}$ is the squared
norm of its $i$th column. This diagonal entry is
an integer between zero and one, and hence all
off-diagonal entries of that column vanish.
This proves the coordinate assertion.
\end{proof}

\section{The affine properties}

We finish the proof of Theorem~\ref{thm:main}. The finite case is Theorem~\ref{thm:finite-b}. Let \(W\) now be one of the two affine systems.

Proposition~\ref{prop:kl-filtration} gives P4 and P15: stability of the threshold ideals gives \(a(x)\geq a(y)\) when \(x\leq_{LR}y\), and independent-parameter commutation on each layer is P15. It gives P12 as well, since the leading matrices of an original finite parabolic element have support precisely at its intrinsic degree. A proper standard parabolic of the affine system is finite, and the full-system assertion is automatic. For \(w\in S_A\), the exact trace of \(C_w\) involves only families of degree \(B\geq A\). Each contribution is \(O(v^{-B})\) from the compact matrix bound and the measure normalization. Hence \(\deg_v\tau(C_w)\leq-A\), giving P1. Moreover
\begin{equation}\label{eq:trace-at-level}
 [v^{-A}]\tau(C_w)=\tau_J(t_w).
\end{equation}
The higher degrees make no contribution to this coefficient. For the families of degree \(A\) it is the leading trace integral. The identification of the leading product and cyclicity of the matrix trace give P7, since
\[
 \gamma_{x,y,z}=\tau_J(t_x t_y t_z).
\]
Here the right side and the left side vanish unless all three indices lie in the same spectral level.

Consider the directed left multiplication graph on the basis of a fixed level of \(J\). It has an arrow from \(t_y\) to \(t_z\) if some \(t_x t_y\) has nonzero \(t_z\)-coefficient. This relation is symmetric, since
\[
 \langle t_x t_y,t_z\rangle=\langle t_y,t_x^*t_z\rangle.
\]
Such an arrow gives an original left preorder comparison, by the degree-\(A\) coefficient formula. Conversely, every original left generator edge with both endpoints at degree \(A\) lies in this graph. In fact, by P15 the ordinary left action on the degree-\(A\) quotient commutes with the right leading multiplication, obtained by taking the coefficient of degree \(A\) in its independent right parameter. A map on the unital right regular module of this leading algebra which commutes with right multiplications is left multiplication by its value on the unit. A nonzero original coordinate in its image must thus occur in some leading product. By P4 an original left preorder path between equal-degree endpoints stays at that degree. Each edge can be reversed in the original preorder, giving P9. The right version gives P10, and the same argument for paths consisting of both types gives P11. This also identifies the connected components of the left multiplication graph with the original left cells.

If \(\gamma_{x,y,z}\ne0\), the three indices have the same degree and \(z^{-1}\leq_L y\), so P9 gives \(y\sim_L z^{-1}\). The other two relations follow by P7, proving P8. To obtain P14, choose a nonzero output in \(t_x t_x^*\), whose trace is one. Its index \(z\) is in the same left cell as \(x^{-1}\) and the same right cell as \(x\) by P9 and P10. Thus \(x^{-1}\sim_{LR}z\sim_{LR}x\).

Write the unit of \(J\) as \(\sum_w m_w t_w\). Orthonormality gives \(m_w=\tau_J(t_w)\). By \eqref{eq:trace-at-level}, \(m_w\ne0\) exactly for \(w\in\mathcal D\), and then \(m_w=n_w\). Proposition~\ref{du:units} gives \(n_d=\pm1\) for \(d\in\mathcal D\) and mutually orthogonal self-adjoint projections \(p_d=n_d t_d\). Since \(t_d^*=t_{d^{-1}}\), self-adjointness gives \(d^{-1}=d\), which is P6. The right multiplications by the \(p_d\) are coordinate projections summing to the identity. Each \(t_y\) therefore has a unique right unit \(p_d\) among them. For \(d\in\mathcal D\),
\[
 [t_d](t_x t_y)
 =\tau_J(t_x t_y t_d)
 =n_d\,\delta_{x,y^{-1}}\,
         \mathbf{1}_{\{t_y p_d=t_y\}},
\]
where \([t_d]\) denotes its basis coefficient. This proves P2, P3, and P5. Every left multiplication edge preserves the right unit: associativity gives \((t_xt_y)p_d=t_xt_y\) whenever \(t_yp_d=t_y\), and right multiplication by \(p_d\) is a coordinate projection. Also \(t_dp_d=t_d\) since \(p_d\) is idempotent. The nonzero coefficient of \(t_d\) in \(t_{y^{-1}}t_y\) connects \(t_y\) to its right-unit index \(d\). Thus its original left cell contains precisely that distinguished element, and the coefficient formula gives \(\gamma_{y^{-1},y,d}\ne0\) for each \(y\) in the cell. This proves P13.

\begingroup\small
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address:}\enspace
\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{tangqy24@mails.tsinghua.edu.cn}}\par
\endgroup
\end{document}